\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,booktabs,enumitem,microtype,xcolor}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{153957}
\definecolor{lake}{HTML}{006961}
\definecolor{clay}{HTML}{9D4428}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=ink,
            bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Robinson--Schensted insertion for affine type C with three positive parameters},
 pdfauthor={Xun Xie},pdfsubject={Kazhdan--Lusztig cells}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{algorithm}[theorem]{Algorithm}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\F}{\mathbb F}

\newcommand{\cH}{\mathcal H}

\newcommand{\cP}{\mathcal P}

\newcommand{\cT}{\mathcal T}
\newcommand{\cS}{\mathcal S}

\newcommand{\wt}{\mathcal W}
\newcommand{\bB}{\widetilde B}
\newcommand{\bC}{\widetilde C}
\newcommand{\bD}{\widetilde D}

\newcommand{\av}{\mathbf a}
\newcommand{\one}{\mathbf 1}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\pos}[1]{\bigl(#1\bigr)_+}
\newcommand{\lh}{\mathsf L}
\newcommand{\rh}{\mathsf R}

\newcommand{\rightd}{\mathsf d_R}
\newcommand{\leftd}{\mathsf d_L}
\newcommand{\body}{\operatorname{out}}
\newcommand{\RS}{\operatorname{RS}}
\newcommand{\Ev}{\operatorname{ev}}
\newcommand{\gl}{\mathrm{GL}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Tr}{\operatorname{tr}}

\newcommand{\CT}{\operatorname{CT}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\ct}{\operatorname{ct}}
\newcommand{\Sym}{\mathfrak S}

\newcommand{\rev}{\operatorname{rev}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\barb}{\mathfrak b}

\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.15em,itemsep=3pt}
\setlist[itemize]{leftmargin=1.8em,itemsep=3pt}
\allowdisplaybreaks[2]
\newcommand{\indc}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\calY}{\mathcal Y}
\newcommand{\calI}{\mathcal I}
\newcommand{\floor}[1]{\lfloor#1\rfloor}

\newcommand{\ov}[1]{\overline{#1}}

\newcommand{\up}{\uparrow}
\title[Insertion for affine type C with three parameters]{Robinson--Schensted insertion for affine type $C$\\ with three positive parameters}
\author{Xun Xie}
\address{Beijing Institute of Technology, Beijing, China}
\email{xieg7@163.com}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
We give a combinatorial test for the two-sided, right and left
Kazhdan--Lusztig cells of the affine Weyl group of type $C_n$ with
three positive parameters. Two staircase permutations in one periodic
window encode the parameters. In an open chamber a row exchange
calculation and the two middle weights at each repeated length
give an ordered triple of partitions. The two ordinary tabloids
then distinguish the individual cells on the two sides. We give
separate rules on the walls and at their intersections. At two
integral end ratios a partition can require a further subset of
its distinct parts. The distinguished involutions are obtained
by deleting two blocks from equal-parameter involutions.
The algorithms include reverse insertion with extra coordinates.
For a word of length $m$ the uniform bound after parameter location
is $O(m+n^3\log(2n))$ integer operations. No list of cells or
precomputed table depending on the rank is used. We specify the
preprint inputs to the proofs, including those for the
equal-parameter subroutines.
\end{abstract}
\maketitle
\section{Three parameters and two records}\label{sec:intro}

In rank two give the generators $s_0,s_1,s_2$ weights $2,1,2$.
The words $010$ and $212$ are interchanged by reversing the
diagram. The partition obtained at this integral pair is
$(3,3,1,1)$ for both. Nevertheless the words belong to different
two-sided cells. One must remember which of the two repeated
lengths contributes to the first of two charge equations. The
same ambiguity occurs in higher rank, where a single partition
can carry more than two labels. There is a second issue with a
single partition. Even after the two-sided label has been specified,
matchings of its rows need not distinguish all the one-sided cells.

Our aim is to make all three comparisons directly on the input
elements. Write $W=\Z^n\rtimes B_n$ for the affine Weyl group of
type $\bC_n$, where $B_n$ is the group of signed permutations
and $n\ge2$. In the alcove
$\tfrac12>X_1>\cdots>X_n>0$, $s_0$ replaces $X_1$ by $1-X_1$,
$s_i$ interchanges $X_i,X_{i+1}$ for $0<i<n$, and $s_n$ negates
$X_n$. Use positive weights
\[
 L(s_0)=c,\qquad L(s_i)=a\ (0<i<n),\qquad L(s_n)=b,
 \qquad x=b/a,\quad y=c/a .
\]
We keep the whole translation lattice. A word is in product order,
with the last letter acting first. We call a right cell a row and
a left cell a column. Rows of partitions will always be identified
by position or length.

In addition to $x,y$ we use the two shifts
\[
                    \alpha=x+y,\qquad \beta=x-y .
\]
The sign of $\beta$ will matter. Let $\mathcal A_n$ consist of
the lines
\begin{equation}\label{eq:cuts}
 \begin{aligned}
 x=i,\quad y=i&\qquad(1\le i\le n-1),\\
 \alpha=j&\qquad(1\le j\le2n-2),\\
 \beta=j&\qquad(-2n+2\le j\le2n-2).
 \end{aligned}
\end{equation}
A facet fixes all comparisons, including equalities.
The bounded construction in Section~\ref{sec:cost} chooses
one point of the facet, and also an incident triangle when a
finer record is required. It uses $O(n)$ as a bound on both
ratios, even for unbounded facets.

\begin{theorem}[Cell tests]\label{th:main}
Assume the inputs of Section~\ref{ss:inputs}. For all positive
weights the algorithms of Sections~\ref{sec:insertion}
and~\ref{sec:facets} give a triple of labels
$(\cS,\rh,\lh)$ on elements of $W$ with
\begin{align*}
 u\sim_{LR} w&\iff \cS(u)=\cS(w),\\
 u\sim_R w&\iff (\cS,\rh)(u)=(\cS,\rh)(w),\\
 u\sim_L w&\iff (\cS,\lh)(u)=(\cS,\lh)(w).
\end{align*}
Inversion interchanges the two records. Every open chamber
has one two-sided cell for each ordered triple of partitions of
total size $n$. The three partitions of $W$ into cells are
constant on each facet of \eqref{eq:cuts}. Across every open
piece of each indicated wall the adjacent chambers give
different partitions for each of the three relations.
There are $(3n-2)(3n-1)$ open chambers in the positive quadrant.
\end{theorem}

In an open chamber, let $\sigma=(\lambda,\mu,\nu)$ be the
ordered triple. The extra data in the correspondence are
particularly simple. Put
\[
 \calY_k=\{(z_1,\ldots,z_k)\in\Z^k:z_1\ge\cdots\ge z_k\ge0\},
 \qquad \calY_0=\{()\}.
\]
Write $m_l(\nu)$ for the number of parts of length $l$.

\begin{theorem}[Insertion and inverse]\label{th:rs}
For a chosen open triangle there are finite sets $\calI_\sigma$
of ordinary tabloids with a membership test on one tabloid.
Insertion gives a bijection
\begin{equation}\label{eq:rs}
 W\ \longleftrightarrow\
 \coprod_{|\lambda|+|\mu|+|\nu|=n}
    \calI_\sigma\times\calI_\sigma
                   \times\prod_l\calY_{m_l(\nu)} .
\end{equation}
The records are $Q,P$, in that order. Thus every row and
column of a common two-sided cell meet. Their intersection
is a singleton for $\nu=\varnothing$ and infinite otherwise.
On any facet the algorithm specifies the map from either
fine record to its actual cell. Together with the extra
coordinates of Section~\ref{sec:cost} it has a polynomial
inverse and an image test, also for independently supplied data.
\end{theorem}

\begin{theorem}[Uniform cost]\label{th:cost}
Let $m$ be the length of an input word, which need not be reduced,
or zero for affine coordinates. After locating the parameters,
each cell test and full insertion have cost
\[
      O\bigl(m+(n+(j+1)^2)(n+j+1)\log(2n)\bigr)
\]
in integer operations, where $j$ is the larger integer part
of the two selected end ratios. This includes construction
of all auxiliary tableaux. The inverse to affine coordinates
has the same bound with $m=0$. In particular the uniform bound is
$O(m+n^3\log(2n))$, and for bounded ratios it is
$O(m+n^2\log(2n))$. The bit cost, including parameter location,
is polynomial for binary rational input.
\end{theorem}

\subsection{What changes on a wall}
For computation, continue all four families of integral lines
past the limits in \eqref{eq:cuts}. A unit square in $(x,y)$ is cut
by both diagonals. Equivalently, in the $(\alpha,\beta)$ plane
we cut a unit square along the diagonal joining the corners whose
two coordinates have equal parity. Each triangle has one vertex
$O$ at which both $x,y$ are strict half-integers, and two at which
they are integers. We call these the ordinary and the signed
vertices, respectively. A strict half-integer belongs to
$\Z+\tfrac12$.

The window at $O$ contains a staircase permutation at each mirror.
The parameter inside the triangle decides in which direction to
read each group of equal rows. Only equality of the two middle
weights can change the decision at even multiplicity.
The following list describes the further operations on a boundary.
\begin{itemize}
\item If neither end is integral, a shift wall can release a pair
of marks as one free row. The ordinary tabloids are unchanged.
At $O$ the rule applies to both shifts.
\item If just one end is integral, single beads of a charged union
can change rows. One mixed inverse insertion per end puts the
residual word in a finite parabolic column. There one normalizes
a domino tableau by moving through open cycles.
\item If both ends are integral, one adds two finite permutations,
passes to equal parameters and deletes the added coordinates
from the two distinguished involutions. Deletion is performed on
affine maps. The new rank has a different coordinate scale.
\end{itemize}
In particular there is no enumeration of all neighbouring
cells, even at a point where eight triangles meet.

\subsection{Earlier work and inputs}\label{ss:inputs}
Guilhot determined the rank-two partitions \cite{Guilhot}.
For balanced representations and the asymptotic Plancherel
formula in this rank see Guilhot and Parkinson \cite{GP}.
Zhang \cite[Theorem~1.1]{ZY} describes right cells in the
row starting with a finite end longest element in arbitrary rank.
In that paper the letters for the two end weights are interchanged.
The present tests take arbitrary elements, including elements
with large binary translation coordinates.

We use the following results, with the indicated preprint
statements taken as hypotheses throughout.
\begin{itemize}
\item We use Lusztig's properties P1--P15 \cite{Lus} for positive
integral weights and the compact leading matrices in
\cite[Theorem~1]{TB}, \cite[Theorem~1.1 and \S3]{TA}.
The compact induction inputs are specified in
Section~\ref{sec:heights}. We use weak specialization
\cite[Theorem~4.3]{ZS} and the passage from chamber constancy
to faces \cite[Theorem~5.13]{ZA}. We do not assume that the
incident cells generate the wall cells.
\item For ordinary affine insertion we use Shi \cite{Shi},
Chmutov, Pylyavskyy and Yudovina \cite{CPY}, Kim and
Pylyavskyy \cite{KP} and the evacuation formulas
\cite{CFKLY,YZE}. We use the ordinary separated-row and
cost results of \cite[Theorem~33.3, Proposition~5.2]{X}.
The finite signed inputs are the domino theorem
\cite[Theorem~1.1 and Proposition~3.1]{TD}, the wall description
\cite[\S2.6 and Theorem~4.9]{ZF}, the finite embedding
\cite[Theorem~3.3]{BGIL} and the cycle description of
Pietraho \cite{Piet,PietR}.
\item The signed equal-parameter algorithm of \cite{X}, version~5,
is used for the actual distinguished involutions at a positive
integral pair and its cost. The deletion theorem below proves
why its answer can be restricted to the original coordinates.
Appendix~\ref{sec:unit} specifies the operation. The proofs of
the chamber rule and of the two-sided tests do not use the
signed cell classification or the geometric multiplication
theorem of that manuscript.
\end{itemize}

The comparison with one marked end in affine type $B$
\cite{XB} motivates the present one. We give the two-block
argument here, including the comparison in the centre, the
test for a middle pair, and the transport of individual finite
rows. An important difference is that the translation lattice
has no parity restriction. At an integer pair the additional
subset in the two-sided label has a different origin, namely
the simultaneous constraints at the two ends.

Sections~\ref{sec:heights}--\ref{sec:transfer} compare the
spectral lists and prove the deletion theorem.
Sections~\ref{sec:image}--\ref{sec:separation} give the
ordinary weights and separate the ends. In
Section~\ref{sec:calibration} we determine their signs using
finite tableaux. We prove the wall tests in
Sections~\ref{sec:ends}--\ref{sec:vertices}. Section~\ref{ss:count}
gives a polynomial-time count of the two-sided cells on each
facet. Section~\ref{sec:cost} gives the inverse and bounds.
Appendices~\ref{sec:unit} and~\ref{sec:growth} describe the
two insertion subroutines.
\section{Insertion between two staircases}\label{sec:insertion}

\subsection{The window}
In an open triangle let
\[
 R=\lfloor x\rfloor,\quad T=\lfloor y\rfloor,\qquad
 U=R+T+1,\quad V=R-T .
\]
Thus $O=(R+1/2,T+1/2)$ has shifts $(U,V)$. The two nonzero
differences $\alpha-U,\beta-V$ specify the triangle in this
square. We may keep $V$ negative. On interchanging the ends,
the second diagram in a profile is transposed. This is the
effect of negating all its contents. The group automorphism
is conjugation by
\[
                   J(X)_i=1/2-X_{n+1-i},
\]
or $s_i\mapsto s_{n-i}$ on words.

Write $\delta_j=(j,j-1,\ldots,1)$, with $\delta_0=\varnothing$.
For a list of lengths $L$, let $\pi(L)$ reverse successive
intervals of those lengths. Write $|L|$ for their sum. Put
\[
          d=|\delta_R|,\qquad h=|\delta_T|,\qquad N=2n+d+h.
\]
For $w(X)_i=t_i+\sgn(u_i)X_{|u_i|}$ the scaled point is
\begin{equation}\label{eq:point}
             b_i=(2n+1)t_i+\sgn(u_i)(n+1-|u_i|).
\end{equation}
It is the image of $(n,\ldots,1)/(2n+1)$ multiplied by $2n+1$.
Starting with $(n,\ldots,1)$, read a word from the right,
using $s_0:b_1\mapsto 2n+1-b_1$ and the indicated swaps and
last sign change. To recover $w$, choose the remainder of
$b_i$ in $[-n,n]$. Its sign and absolute value give $u_i$,
and the quotient gives $t_i$.

For $0<|i|\le n$ set
\[
       f((2n+1)q+i)=Nq+n+i+\ind{i<0}+d\ind{i>0}.
\]
Use ordinary affine insertion on the period
\begin{equation}\label{eq:window}
\begin{split}
\widehat w_{R,T}=\big(& f(-b_1),\ldots,f(-b_n),\
                       n+\pi(1,2,\ldots,R),\\
                     & f(b_n),\ldots,f(b_1),\
                       2n+d+\pi(T,T-1,\ldots,1)\big).
\end{split}
\end{equation}
An integer added to a permutation is added to every value.
The displayed order of the two staircases is part of the
convention. Both blocks may be empty. This window reverses
group multiplication on the original coordinates. The inverse
window is the window of $w^{-1}$, since each block permutation
is an involution.

Write $\RS(\widehat w_{R,T})=(P,Q,\gamma)$ in the general
linear convention of \cite[Theorem~7.2]{KP},
\cite[Theorem~4.2]{X}. Here $P$ is the insertion tabloid,
$Q$ the recording tabloid. A tabloid is a list of disjoint
sets partitioning $[1,N]$, written increasingly in each row.
The row lengths form a partition $\tau$, the same for both
tabloids. The order of equal rows is kept. The weight $\gamma$
is the dominant weight after removal of the offset, weakly
decreasing within each group of equal length. Appendix~\ref{sec:growth} gives the ordinary routine in
this convention, including the inverse. The two
staircases specify the inserted permutations and the cores at
the finite ends. They impose no requirement that $\tau$ have
either of those cores.

\subsection{Reading one bit per length}\label{ss:energy}
To exchange consecutive rows $A,B$, sort their union. Read an
opening parenthesis at a letter of $A$ and a closing parenthesis
at a letter of $B$. Cancel matched parentheses. If $u$ closing
and then $v$ opening parentheses remain, replace these by $v$
closing and then $u$ opening parentheses at the same positions.
Matched letters keep their rows. This involution exchanges the
lengths. Its reading is $k=\min(u,v)$, also at a tie.

For a tabloid $D$, reverse its row list and replace $j$ by
$N+1-j$ in every row. Start a counter at zero on each row.
Exchange the first row down to the last, then the new first
row down to the penultimate place, and continue in this order,
including exchanges of equal lengths. At each step replace the
two counters by
\[
                  (b,c)\longmapsto(c+k,b-k).
\]
Call the final tabloid $\Ev D$ and the negatives of the final
counters $\kappa_i(D)$. For a length $l$ of multiplicity
$M=M_l>0$ in $\tau$ put $i=1+\#\{j:\tau_j>l\}$.
Use only the first row of the group in
\begin{equation}\label{eq:energybit}
 d_l(D)=\#\{j\in(\Ev D)_i:j\le h\}-\kappa_i(D),\qquad
 a_l^\up(D)=\ind{i-1+l+d_l(D)+R\ {\rm even}}.
\end{equation}
In particular the threshold is $h=T(T+1)/2$, the number
of letters in the final block.

Exactly one of $U,V$ is congruent to $l-1$ modulo two. Call
it $S$ and use $s'=\alpha$ or $\beta$, respectively.
When $M$ is even and $s'<S$, set $a_l(D)=1-a_l^\up(D)$.
In every other case set $a_l(D)=a_l^\up(D)$.

\subsection{Two rows of beads}
For any partition $\rho$ put $D_\rho=\{\rho_i-i:i\ge1\}$
after padding by zeros. We will recover
$D_\lambda$ at shift $U$ and $D_\mu$ at shift $V$.
At an arbitrary integral shift $S$ and length
$l>0$ with $l-1\equiv S\bmod 2$, the marks of a diagram
$\rho$ are defined by
\begin{equation}\label{eq:marks}
   j=\frac{l-1-S}{2},\quad j'=-1-S-j,\qquad
   p_l=\ind{j\in D_\rho},\quad q_l=\ind{j'\notin D_\rho}.
\end{equation}
In other words $q_l$ records a vacancy. At a length of the
other parity the diagram contributes no marks. With prescribed
marks the charge condition is
\begin{equation}\label{eq:charge}
 \sum_l(p_l-q_l)=
 \begin{cases}
 S/2 & S\text{ even},\\
 (S+1)/2-z & S\text{ odd},
 \end{cases}
\end{equation}
where $z\in\{0,1\}$ is the occupancy at the fixed site
$-(S+1)/2$. This follows by comparison with the empty bead
row $\Z_{<0}$. Conversely the condition gives equally many
nonnegative beads and negative holes. In decreasing order the
occupied sites $b_i'$ give the parts $b_i'+i$. We use these
formulas also at negative shifts. Indeed $D_{\rho^t}$ consists
of the positions $-1-i$ for $i\notin D_\rho$, so negating the
shift and transposing interchanges the two marks.

\begin{algorithm}[The middle entries]\label{alg:middle}
For every distinct length in $\tau$ use the bits in
Section~\ref{ss:energy}. Write the group of weights as
$\gamma_1,\ldots,\gamma_M$ locally, put $k=\lfloor M/2\rfloor$
and define
\[
                    \xi_i=(\gamma_i-\gamma_{M+1-i})/2
                         \quad(1\le i\le k).
\]
\begin{enumerate}
\item For odd $M$ set $p_l=a_l(Q)$ and $q_l=1-p_l$.
\item For $M=2k>0$ set
\[
                 p_l=q_l=a_l(Q)\ind{\gamma_k=\gamma_{k+1}} .
\]
We call the equality of the middle entries \emph{contact}.
An absent length has both marks zero.
\item Put $e_l=p_l+q_l$, $k_l=(M-e_l)/2$ and set
\begin{equation}\label{eq:read}
 m_l(\nu)=k_l,\qquad
 \eta_{l,i}=\xi_i-\ind{e_l=0}\frac{a_l(Q)+a_l(P)}2
                                \quad(1\le i\le k_l).
\end{equation}
\item Recover the two diagrams from \eqref{eq:marks} and
\eqref{eq:charge}, using $S=U$ for $\lambda$ and $S=V$ for
$\mu$. Output the profile $\sigma=(\lambda,\mu,\nu)$, the
ordinary records $Q,P$ and the tuples $\eta_l$.
\end{enumerate}
For the two-sided comparison alone one can omit the energy
sweep on $P$ and the computation of $\eta$.
\end{algorithm}

\begin{theorem}[Single-window rule]\label{th:one}
Algorithm~\ref{alg:middle} gives the correspondence
\eqref{eq:rs}. In particular $\cS=\sigma$, $\rh=Q$, $\lh=P$
on the triangle. At an odd multiplicity or at contact the
two end bits agree. All $k_l$ and $\eta_{l,i}$ are
nonnegative integers.
\end{theorem}

\subsection{The inverse on a triangle}\label{ss:inverse}
Given $\sigma$ of total size $n$, compute the marks at $U,V$
and set
\begin{equation}\label{eq:multO}
                 M_l=2m_l(\nu)+p_l+q_l .
\end{equation}
These are the multiplicities of $\tau$. A tabloid $D$ belongs
to $\calI_\sigma$ if it has this shape and passes the following
tests.
\begin{enumerate}
\item $\RS^{-1}(D,D,0)$ has form \eqref{eq:window}. Check both
added blocks and the paired outside values, using their periodic
residues to invert $f$.
\item At odd multiplicity require $a_l(D)=p_l$. At a double
mark $p_l=q_l=1$ require $a_l(D)=1$.
\end{enumerate}
Each test uses just this tabloid. No condition at a positive
even multiplicity without marks is imposed by the second test.
Given $Q,P$ passing the tests and $\eta_l\in\calY_{k_l}$, put
\begin{equation}\label{eq:invert}
 \begin{aligned}
 B_l&=\eta_l+\ind{e_l=0}\frac{a_l(Q)+a_l(P)}2\,\one,\\
 \gamma_l&=\frac{d_l(Q)-d_l(P)}2\,\one+
                    (B_l,0^{e_l},-\rev B_l).
 \end{aligned}
\end{equation}
Here $\one$ is the vector of ones of the indicated length.
Return the unpadding of $\RS^{-1}(P,Q,\gamma)$.
The empty window in rank zero has a single empty record.
If there are added letters in rank zero, use their permutation
with no original letters.
\section{On a boundary}\label{sec:facets}

Throughout this section select one incident triangle.
The following instructions apply to the auxiliary subdivision
as well. They are to be used at the bounded representative
of the given facet. The same representative and side choices
must be used for both inputs of a comparison.

\subsection{Integral shifts with nonintegral ends}\label{ss:shift}
Suppose $x,y\notin\Z$ and at least one of $\alpha,\beta$ is
integral. Choose an incident triangle, for instance by adding
$(2\varepsilon,\varepsilon)$ to $(x,y)$ for infinitesimal
$\varepsilon>0$. At an integral shift its value is the corresponding
$S$ at $O$. Call the lengths $l-1\equiv S\bmod2$ affected.
At $O$ both shifts are integral and all lengths are affected.

\begin{algorithm}[Releasing pairs]\label{alg:release}
Use Algorithm~\ref{alg:middle}. For every affected length
with $p_l=q_l=1$ move the bead at $j$ to $j'$ in
\eqref{eq:marks} and adjoin a part $l$ to $\nu$.
Use the resulting profile $\sigma^\circ$ as the two-sided
label and keep $Q,P$ as the records.
\end{algorithm}

The bead moves are disjoint. Each one decreases the size
of its diagram by $j-j'=l$. One may simply use zero marks
at all affected even multiplicities in the first reading.
At $O$ the individual records alone determine the two-sided
label, since the shape and all odd orientations are visible
in either one.

\subsection{One integral end}\label{ss:endalgorithm}
By diagram reversal put the integral end at $y=d_0>0$.
Write $R=\lfloor x\rfloor$ and $s=R-d_0$, allowing $s<0$.
Take the triangle just \emph{below} this end wall, with
$T=d_0-1$. Its ordinary vertex has shifts $R+d_0,s+1$.
Use its reading $\sigma=(\lambda,\mu,\nu)$.
The two-sided label is
\begin{equation}\label{eq:union}
               (D,\nu),\qquad D=(D_\lambda+d_0)\sqcup D_\mu .
\end{equation}
Here $+$ translates the first bead row and $\sqcup$ keeps
multiplicities. If $2p+d_0$ sites have multiplicity one, the
assignment of the fine profile selects $p$ of them for the
second row. It puts all doubles in both rows. Such choices
give exactly the possible pairs by the charges.

We describe the right record, writing $D$ only for the
charged union from now on in this subsection. The left
record uses $P$ in place of $Q$.

\paragraph{Removing the free rows.}
Write $\nu=(\nu_1,\ldots,\nu_f)$ and delete two copies of
each part from $\tau$ to give $\tau^0$.
Record the consecutive exchanges sorting
\begin{equation}\label{eq:undo}
                 (\nu_1,\ldots,\nu_f,\tau^0,\nu_f,\ldots,\nu_1)
\end{equation}
stably by decreasing length, inserting each successive row
from the left. Undo these exchanges on $Q$. Put $K=2n+d+1$
where $d=|\delta_R|$ as in \eqref{eq:window}.
The outer rows are $A_1,\ldots,A_f$ above and
$\bar A_f,\ldots,\bar A_1$ below, with $\bar A=K-A$.
They avoid both added blocks. Save the ordered signed sets
\begin{equation}\label{eq:arms}
    g_i=\{-j:j\in A_i,\ j\le n\}\sqcup\{K-j:j\in A_i,\ j>n\}.
\end{equation}
Standardize the remaining letters in increasing order to obtain
$Q^0$. The residual rank is $k=n-|\nu|$. If it is zero,
return $g$ alone. Otherwise keep both original staircase ranks.

\paragraph{Reference shapes.}
At a site $i\in\Z$ put
\begin{equation}\label{eq:slots}
 l_i=|2i+s+3/2|-1/2,\qquad
 m_i=\begin{cases}
       D(i)&2i+s+1\ge0,\\
       2-D(i)&2i+s+1<0 .
      \end{cases}
\end{equation}
Read the sites with $m_i>0$ in decreasing order of $l_i$.
At a single let $H=+$ if $i\in D_\lambda+d_0$ and $H=-$
otherwise. Let $t$ count all singles still to be read, including
the current site if single. Construct shapes $A$ at the
integral-weight end and $B$ at the other end. For
$u=1,\ldots,m_i$ append respectively
\begin{equation}\label{eq:AB}
        t-\ind{m_i=1,\ H=+}\ \text{ to } A,\qquad
                        l_i+2-t-u\ \text{ to } B .
\end{equation}
Keep zeros during the construction. On the row $j$ of $A$
at each single site mark the square $(j,t)$, which may be
addable. The cores of $A,B$ are $\delta_{d_0-1},\delta_R$.
The two signed ranks
\[
       k_0=(|A|-h)/2,\qquad k_1=(|B|-d)/2
\]
sum to $k$. Omit $s_{k_0}$ in rank $k$ to obtain the finite
parabolic $W_I$ on these two blocks. A zero rank contributes
the trivial group.

\paragraph{A finite reference for an arbitrary core.}\label{ss:reference}
Use the coordinate lists $1/2-X_1,\ldots,1/2-X_{k_0}$ and
$X_k,\ldots,X_{k_0+1}$, each numbered from its mirror.
On a list of $e$ positions write $v=(v_1,\ldots,v_e)$
for the signed permutation in these coordinates. Use the
finite window
\begin{equation}\label{eq:finitewindow}
             (-v_e,\ldots,-v_1,\pi(L),v_1,\ldots,v_e)
\end{equation}
with the central alphabet strictly between the negative
and positive letters. For the first factor choose
$L=(T,\ldots,1)$, for the second $L=(1,\ldots,R)$.
Standardize before finite RSK. This is the order one obtains
by cutting \eqref{eq:window} between the two finite factors.

For each of $A,B$ remove rim dominoes to its core, choosing
the topmost available row at each step. On the core take the
finite recording tableau of $\pi(L)$. Restore the dominoes in
reverse order. Starting a hole at the inner square, reverse-slide
the larger north or west neighbour until the hole reaches the
northwest corner. Insert a new minimum there and a new maximum
at the outer square. Standardize at the end. Take this tableau
on both sides of finite inverse RSK and undo
\eqref{eq:finitewindow}. The two involutions give $z_*\in W_I$.
Let $U_*$ be the ordinary recording tabloid of
$\widehat{z_*}_{R,T}$ in rank $k$.

\begin{algorithm}[A record at one integral end]\label{alg:oneend}
With the data above and $k>0$, form the ordinary inverse
\begin{equation}\label{eq:mix}
    \widehat z_{R,T}=
    \RS^{-1}\left(U_*,Q^0,
       \left(\frac{d_l(Q^0)-d_l(U_*)}2\one\right)_l\right).
\end{equation}
Unpad and factor $z=t_0 u$ with $u\in W_I$ and $t_0$
shortest in $zW_I$. Keep $t_0$. Take the two finite recording
tableaux of $u$ using \eqref{eq:finitewindow}. Keep the
one on $B$, denoted by $T_1$. Convert the other to a domino
tableau of rank $d_0-1$. Repeatedly remove the greatest letter
and slide out the least letter, moving the smaller east or
south neighbour. The two removed positions carry the last
domino. Stop at the prescribed core. Normalize the noncore
open cycles as below, obtaining $D_0$. The requested record is
\[
                             (g,t_0,D_0,T_1).
\]
\end{algorithm}

For the factorization apply $z^{-1}$ to
$(k,\ldots,1)/(2k+1)$. In the first block sort distances from
$1/2$ increasingly, making the coordinates less than $1/2$.
In the second sort absolute values decreasingly and make them
positive. The parabolic operation used is $u$, since it takes
the point to the positive chamber of $W_I$. Thus $t_0=zu^{-1}$.

For the normalization take each positive fixed square $(i,j)$,
meaning $i+j\equiv d_0\bmod2$, and let $v$ be its domino label.
Write $E$ for the domino tableau, extending it by zero on the
core and at nonpositive indices and by $+\infty$ at other
missing positions. Join the following two possible partners
by an edge of label $v$ according to the rule
\[
 \begin{cases}
  (i-1,j)&v<E(i-1,j+1),\\
  (i,j+1)&\text{otherwise},
 \end{cases}
 \qquad
 \begin{cases}
  (i,j-1)&v<E(i+1,j-1),\\
  (i+1,j)&\text{otherwise}.
 \end{cases}
\]
An open path joining two marked sites is a noncore open cycle.
Exactly one endpoint is occupied. Make the earlier endpoint
in the order \eqref{eq:slots} occupied. When a change is needed
switch every label on the path to the other partner
simultaneously. Retain the core paths and all closed cycles.
In particular two tableaux having the same pairing can still
give different records.

\subsection{Two integral ends}\label{ss:signed}
For this reading reverse the diagram first if necessary to put
$x=B\ge C=y>0$. Write $U=B+C$, $V=B-C$ in this subsection.
Take the triangle incident along $(B+2\varepsilon,C+\varepsilon)$.
Use Algorithm~\ref{alg:middle} there. Recompute \eqref{eq:marks}
at the \emph{vertex} shifts $U,V$, writing the marks of $\mu$
with primes. A length $l$ is active if $l-1\equiv U\bmod2$.
Both colours now contribute at this parity.

\begin{algorithm}[Partition and subset]\label{alg:subset}
Use the partition $\Lambda$ with multiplicities
\begin{equation}\label{eq:vertex}
              m_l(\Lambda)=2m_l(\nu)+p_l+q_l+p'_l+q'_l .
\end{equation}
Let $o$ be the number of distinct active lengths of odd
multiplicity, $e$ the number of distinct active lengths
of positive even multiplicity. Set
\begin{equation}\label{eq:capacities}
 o_j=o+\ind{U\ {\rm odd},\ o\not\equiv j\bmod 2},\qquad
 r=(B-o_B)_+/2,\qquad s=(C-o_C)_+/2 .
\end{equation}
If $e>r+s$ return $\Lambda$. If $e=r+s$ return $\Lambda$
together with the subset of the $e$ lengths given by
\begin{equation}\label{eq:subset}
       \mathcal E=\{l:p_l-q_l+p'_l-q'_l=2\}.
\end{equation}
\end{algorithm}

\begin{theorem}[Range at a vertex]\label{th:vertex}
The partitions in Algorithm~\ref{alg:subset} are exactly the
partitions of
$2n+\lfloor U^2/4\rfloor+\lfloor V^2/4\rfloor$
in which inactive lengths have even multiplicity and $e\ge r+s$.
If $e=r+s$, all $\binom er$ subsets of size $r$ occur, each
naming a different two-sided cell. At $B=C=1$ this gives
the partitions of $2n+1$ with even parts of even multiplicity
and no additional choice.
\end{theorem}

Here is a different operation for the two individual records.
For $j\ge0$ set
\[
             L_j=(j-1,j-3,\ldots)_{>0},\qquad
             d_j^*=|L_j|=\lfloor j^2/4\rfloor .
\]
Put $M=n+d_C^*+d_B^*$. In rank $M$ place the original affine
map on the middle $n$ coordinates. Put the permutations
$\pi(\rev L_C)$ before it and $\pi(L_B)$ after it, with zero
translation on both added intervals. Denote this map by
\begin{equation}\label{eq:signed}
          w^+=\pi(\rev L_C)\oplus w\oplus\pi(L_B).
\end{equation}
The end weights in this rank are $C\bmod2$ and $B\bmod2$,
with interior weight one. Delete any zero generators by
the following right corrections. Here $s_0,s_M$ are in
the enlarged group.
\begin{enumerate}
\item With two odd ends take $y(w)=w^+$ in type $\bC_M$.
\item With one odd end arrange that the zero end is on the left,
applying $J$ in rank $M$ if needed. For an odd translation
sum multiply on the right by $s_0$. Use type $\bB_M$ and
undo $J$ on the returned involution if used.
\item With two even ends first make the translation sum even by
the same right correction. If the number of negative signs is
then odd, multiply on the right by $s_M$. Use type $\bD_M$.
\end{enumerate}
In the last two cases $y(w)$ denotes the corrected pure element.
Write $d^+(w)$ for its equal-parameter right distinguished
involution in the coordinates of \eqref{eq:signed}, thus undoing
any diagram reversal. Write $\body_{C,B}$ for restriction to
the middle $n$ coordinates with reindexing.

\begin{theorem}[Two-block deletion]\label{th:deletion}
The two enlarged involutions preserve the three coordinate
blocks. In the original group the distinguished involutions
in the right and left cells of $w$ are respectively
\begin{equation}\label{eq:delete}
          \boxed{\quad
          \rightd(w)=\body_{C,B}d^+(w),\qquad
          \leftd(w)=\body_{C,B}d^+(w^{-1}).
          \quad}
\end{equation}
They serve as the two records. At every even positive end
the added permutation fixes the outermost coordinate there,
so that the correction commutes with the lift. One may thus
use the two ends of the same corrected insertion.
\end{theorem}

In particular one does not have to identify the action on
each added block. At the first mirror even a translation by
one can belong to the finite factor. Restrict the affine map
itself, then recompute \eqref{eq:point} if desired. All these
maps and the preceding end operations are on the input word,
with a bounded number of calls to insertion in auxiliary groups.
\section{Examples}\label{sec:examples}

\subsection{The four readings on one side of equality}
Consider the element $2321012323$ in rank three. It acts by
\[
                (X_1,X_2,X_3)\longmapsto(X_1,-1-X_2,-X_3).
\]
Near $(1,1)$ the direction from that point determines the
triangle. Here are the four possibilities with $x>y$.
In the inequalities only points near $(1,1)$ are meant. See Figure~\ref{fig:star}.
A slash separates rows.
\[
\begin{array}{@{}lcccl@{}}
\toprule
\text{region}&(R,T)&P=Q&(\lambda,\mu,\nu)&\eta\\
\midrule
 \mathrm{I}:\ y<x<1 &(0,0)&126/3/4/5 &(\varnothing,(1,1),(1))&(1)\\
 \mathrm{II}:\ y<1<x,\ \alpha<2 &(1,0)&127/3/4/5/6&((1,1),\varnothing,(1))&(1)\\
 \mathrm{III}:\ y<1<x,\ \alpha>2 &(1,0)&127/3/4/5/6&((1),\varnothing,(1,1))&(1,0)\\
 \mathrm{IV}:\ 1<y<x &(1,1)&1278/3/4/5/6&((1),\varnothing,(1,1))&(1,0)\\
\bottomrule
\end{array}
\]
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.9cm,y=2.9cm,font=\small]
 \coordinate (o) at (1,1);
 \coordinate (p) at (1,0);
 \coordinate (q) at (2,1);
 \coordinate (a) at (.5,.5);
 \coordinate (b) at (1.5,.5);
 \coordinate (c) at (1.5,1.5);
 \fill[ink!7] (0,1)--(.5,.5)--(1,1)--(1.5,1.5)--(1,2)--cycle;
 \fill[lake!9] (a)--(o)--(p)--cycle;
 \fill[lake!19] (p)--(o)--(b)--cycle;
 \fill[clay!21] (b)--(o)--(q)--cycle;
 \fill[clay!10] (c)--(o)--(q)--cycle;
 \draw[->,black!55] (0,0)--(2.23,0) node[right]{$x$};
 \draw[->,black!55] (0,0)--(0,2.23) node[above]{$y$};
 \draw[black!30] (0,1)--(1,2)--(2,1)--(1,0)--cycle;
 \draw[black!30] (0,1)--(o)--(1,2) (.5,1.5)--(o);
 \draw[ink,thick] (a)--(c) (o)--(p) (o)--(q) (o)--(b);
 \draw[ink] (a)--(p)--(q)--(c);
 \foreach \u in {a,b,c,o,p,q}{\fill[ink] (\u) circle (1.8pt);}
 \node[left] at (a) {$2n$};
 \node[below right] at (b) {$2n+1$};
 \node[above right] at (c) {$2n+2$};
 \node[above left] at (o) {$\bC_n$};
 \node[below] at (p) {$\bB_n$};
 \node[right] at (q) {$\bB_{n+1}$};
 \node at (.82,.52) {I};
 \node at (1.16,.52) {II};
 \node at (1.5,.83) {III};
 \node at (1.5,1.17) {IV};
 \node[black!60,rotate=45] at (.52,1.35) {reverse the diagram};
\end{tikzpicture}
\caption{The eight triangles at equality, drawn in the original
coordinates. Numbers at the ordinary vertices are periods.
The two shaded triangles II and III share one ordinary window.}
\label{fig:star}
\end{figure}

The middle two readings use precisely the same window
$(1,13,5,4,3,-5,7)$. The four rows of length one carry
$(1,0,0,-1)$. Their first index is $2$, and $d_1(Q)=0$,
so $a_1^\up(Q)=0$. Since the relevant shift is the sum,
the bit is one below $\alpha=2$ and zero above it. There is
contact. Consequently the lower reading has a double mark,
and the upper one has an extra free row. On the shift wall
the two readings agree after Algorithm~\ref{alg:release}.
At $(1,1)$ all four give the partition $(3,1,1,1,1)$.

The middle weights can matter even when both tabloids are
fixed. In the second triangle take $3$ and $3210123$.
Both have $P=Q=12367/4/5$ and bit one at length one. The
weights there are $(0,0)$ and $(1,-1)$ respectively.
Their profiles are $((2,1),\varnothing,\varnothing)$ and
$((2),\varnothing,(1))$. The first two-sided cell is finite
and the second is infinite.

\subsection{Which end has changed?}
Let $n=2$, $x=3/2$, $y=1$. At the first mirror the words
$0$ and $01$ act in finite coordinates by $(-1,2)$ and
$(-2,1)$ in signed permutation notation. Below the wall
their finite windows in \eqref{eq:finitewindow} standardize
to $1324$ and $2413$. The recording tableaux are
$124/3$ and $12/34$. Their shapes $(3,1)$ and $(2,2)$ give
different chamber labels.

In the common union the single sites in order are $1,0,-1$.
Here $s=0$, their lengths in \eqref{eq:slots} are $3,1,0$,
and the second row selects the first or the second site.
The other block has shape $(1)$ and rank zero. Both shortest
prefixes are trivial. The two recording tableaux yield the
first two domino tableaux in Figure~\ref{fig:dom}. The
insertion tableau of the second word is $13/24$, giving the
last domino tableau. The two words therefore have the same
right cell and different left cells at the wall.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.64cm,y=.64cm,
  tile/.style={draw=ink,line width=.65pt,rounded corners=1.3pt},
  every node/.style={font=\small}]
\foreach \s/\name in {0/{Q(0)},6/{Q(01)},12/{P(01)}}{
 \begin{scope}[shift={(\s,0)}]
 \node[ink] at (1.5,0.56) {$\name$};
 \foreach \i/\j in {3/1,2/2,1/3}{
    \draw[ink!40,densely dashed] (\i-1,1-\j) rectangle (\i,-\j);
 }
 \ifnum\s=12
   \draw[tile,fill=lake!11] (0,0) rectangle (2,-1);
   \draw[tile,fill=clay!13] (0,-1) rectangle (2,-2);
   \node at (1,-.5) {$1$};\node at (1,-1.5) {$2$};
   \draw[thick,clay] (1.5,-1.5) to[bend left=38] (.5,-2.5);
   \fill[clay] (1.5,-1.5) circle(2pt) (.5,-2.5) circle(2pt);
 \else
   \draw[tile,fill=lake!11] (0,0) rectangle (1,-2);
   \node at (.5,-1) {$1$};
   \ifnum\s=0
    \draw[tile,fill=clay!13] (1,0) rectangle (3,-1);
    \node at (1.8,-.5) {$2$};
   \else
    \draw[tile,fill=clay!13] (1,0) rectangle (2,-2);
    \node at (1.5,-.75) {$2$};
   \fi
   \draw[thick,clay] (2.5,-.5) to[bend left=38] (1.5,-1.5);
   \fill[clay] (2.5,-.5) circle(2pt) (1.5,-1.5) circle(2pt);
 \fi
 \end{scope}
}
\draw[<->,lake,thick] (3.5,-1.2)--(5.5,-1.2);
\end{tikzpicture}
\caption{The three boundary sites of a rank-zero domino
tableau. The two recordings differ by one open path.
The last tableau pairs a different pair of sites.}
\label{fig:dom}
\end{figure}

\subsection{A subset even in rank two}
Return to $(B,C)=(2,2)$ in rank two. Only $\beta=0$ of
the genuine walls in \eqref{eq:cuts} passes through this point.
We retain the auxiliary vertex to exhibit the subset test.
Use the incident triangle with $R=T=2$ and increasing shifts
from $(4,0)$. Its ordinary
vertex has shifts $(5,0)$. For $010$ the first finite factor
is $(-2,-1)$, whose rank-two finite window standardizes to
$6743512$. Its shape is $(2,2,2,1)$, and the other factor
has shape $(2,1)$. For $212$ the roles of the two shapes
are exchanged. The ordinary shape is $(4,3,2,1)$ in both
cases. In descending order of length the bits at these
single rows are $(1,1,1,0)$ and $(1,0,1,1)$, respectively.
Thus the two profiles have $\lambda=\nu=\varnothing$ and
$\mu=(2)$ or $(1,1)$. At the vertex the marks from the
first diagram are the two high marks at lengths $3,1$.
Those from the second are high at one of these lengths
and low at the other. Hence $\Lambda=(3,3,1,1)$,
$o=0$, $e=2$ and $r=s=1$. Formula~\eqref{eq:subset}
gives $\{3\}$ for $010$ and $\{1\}$ for $212$.

\subsection{Both corrections can be necessary}
Still at $(2,2)$ in rank two, consider $02$. Its affine map
is $(1-X_1,-X_2)$. In rank four, \eqref{eq:signed} gives
$(X_1,1-X_2,-X_3,X_4)$. Both right corrections are needed,
first to make the translation sum even and then to restore
the sign parity. The corrected map is
\[
           (1-X_1,1-X_2,-X_3,-X_4).
\]
It is the product of the four commuting outer simple
reflections in $\bD_4$. As the longest element of this
parabolic it is itself distinguished. Its first coordinate
has translation one. Deletion gives back $02$, again a
finite parabolic longest element. This illustrates why no
zero-translation requirement is imposed on the block at
the half-integer mirror.
\section{Heights and projected products}\label{sec:heights}

We give the algebraic facts used in the proof. The same height
can occur in several representations. We shall keep all of them
when testing a coordinate.

\subsection{Leading matrices}
Work on a rational ray, rescaling to integral weights. Take
$N_w$ in the normalized standard basis, with
\[
 N_i^2=1+(v^{L_i}-v^{-L_i})N_i,\qquad
 C_i=N_i+v^{-L_i}\quad(L_i>0).
\]
The canonical basis has strictly negative lower terms. At a zero
node take $C_i=N_i$. For the
auxiliary groups with an end of weight zero, move all zero letters
to the right. The positive reflections obtained by conjugation
generate the affine group of type $B$ with one zero end and type
$D$ with two. Deleting the zero mirrors from a reduced gallery
gives a reduced gallery for that group. The Hecke algebra is the
crossed product by the end involution or the two end involutions
\cite[\S6.6]{TA}. Bar invariance and triangularity give the
corresponding description of the canonical basis. In particular
a right cell in the extension is a right cell of the positive
group times the zero subgroup on the right. Use the opposite
order for a left cell. We need these extensions for the signed
lift of Section~\ref{ss:signed}. The ranks there are at least
three for one zero end and at least four for two.

Let $J$ have basis $t_w$, involution $t_w^*=t_{w^{-1}}$ and product
given by the coefficient in degree $\av(z)$ at $C_z$ in $C_xC_y$.
The letter $J$ for the ring will be distinguished from the reversal
of Section~\ref{sec:insertion} by its argument. We use the consequences of P1--P15 in \cite[Chapters 14 and 18]{Lus}.
The signed units $p_i=n_i t_{d_i}$, $n_i=\pm1$, at distinguished
involutions are mutually orthogonal. Left multiplication by $p_i$
keeps just the symbols of row $i$. Right multiplication keeps
the corresponding column. The trace on $J$ gives
$\langle t_x,t_y\rangle=\Tr_J(t_xt_y^*)=\ind{x=y}$.
These descriptions apply to the crossed products, with the units
of the pure group. By P4, P9 and P10, a two-sided cell is a connected
component for the relation generated by rows and columns.
Indeed a returning path has constant $\av$ and each of its steps
is a one-sided equivalence.

\subsection{Heights and the actual compact lists}
For a length $l$ and a partition $\rho$ write
\[
 \wt(l)=(l-1,l-3,\ldots,1-l),\qquad
 \wt(\rho)=\bigsqcup_{l\in\rho}\wt(l).
\]
A weight list of a partition recovers $m_l$ by subtracting
the multiplicity at $l+1$ from that at $l-1$.
For a box in row $i$ and column $j$ put $\ct=j-i$.
If $b_j$ counts the boxes of content $j$, taking the difference
of adjacent diagonal lengths gives
\begin{equation}\label{eq:bead}
            b_j-b_{j+1}=\ind{j\in D_\rho}-\ind{j<0}.
\end{equation}
First take $x\ge y$ and write $S_+=\alpha$, $S_-=\beta$.
For a triple $\sigma=(\lambda,\mu,\nu)$ of total size $n$ the compact
inducing list in the Bernstein torus is
\begin{equation}\label{eq:list}
 \bigl\{\epsilon v^{a(S_\epsilon+2\ct(\square))}:
       \square\in\rho_\epsilon,\ \epsilon=\pm1\bigr\}
   \ \sqcup\
 \bigsqcup_{i=1}^{\ell(\nu)}
      \bigl\{z_i v^{aj}:j\in\wt(\nu_i)\bigr\},
 \qquad \rho_+=\lambda,\quad\rho_-=\mu ,
\end{equation}
with independent $|z_i|=1$. We use $\epsilon$ both for the sign
and for its index. The \emph{height} $H$ is the decreasing list
of absolute exponents divided by $a$. Its spectral degree is
\begin{equation}\label{eq:energy}
 \frac{A(H)}a=
 \frac12\sum_{i,\epsilon}\pos{S_\epsilon-H_i}
 +\sum_{i<j}\bigl(g(H_i-H_j)+g(H_i+H_j)\bigr),
 \qquad g(t)=\pos{1-|t|/2}.
\end{equation}

We spell out the list at singular parameters, since deleting a
vanishing discrete series in the wrong place would change the
wall argument. For an integral shift use the marks
of \eqref{eq:marks} on its diagram. We denote them also by
$p_l^\epsilon,q_l^\epsilon$ when specifying the sign.
Both entries equal to one will be called a double mark for this
sign. For the full signed lattice the actual compact families
up to association are the lists \eqref{eq:list} with \emph{no}
double mark for either sign. For nonintegral shifts there is
no restriction at that sign.

Here are the input and calculation. Use the signed root datum with
lattice $\Z^n$ in \cite[Theorem~1.1 and \S4.2.1]{CO}. In their
notation $v_0=v^c$, $v_1=v^a$, $v_2=v^b$ and $m_\pm=S_\pm/2$.
Use $(\mu,\lambda^t)$ in the residual point following (22) there
and invert the positive coordinates. A signed discrete series
occurs for each pair whose generic formal degree survives.
The dependence is continuous wherever this degree does not vanish.
The other Levi factors are general linear sign strings with the
full twist parameter. This gives \eqref{eq:list} by parabolic
induction, as in \cite[Theorem~4.43]{Opdam}. The possible permutation
and inversion of equal strings are already taken into account.
The degree calculation is \cite[(3.2)--(3.3), \S6.6]{TA} in these
coordinates. In fact each pair root gives one of the tents in
\eqref{eq:energy}, and the two factors on the axis have thresholds
$b+c,b-c$. An omitted residual factor has degree zero.

For the survival test use the primed product of \cite[(40)]{OS}
and \cite[(21)--(22)]{CO}. Before the specialization omit the
identically zero factors. Up to the monomial prefactor and harmless
signs the axis and pair factors at a coordinate $T$ and a pair
argument $Z=T_i/T_j,T_iT_j$ are
\[
 \prod_{\delta=\pm1}
 \frac{1-T^{2\delta}}
      {(1-v^{-aS_+}T^\delta)(1+v^{-aS_-}T^\delta)},
 \qquad
 \prod_{\delta=\pm1}\frac{1-Z^\delta}{1-v^{-2a}Z^\delta}.
\]
Fix a sign and put $b_i=\#\{\square:\ct(\square)=i\}$ in its diagram.
At $S\in\Z_{\ge0}$ the new zero order is
\[
 2\ind{2\mid S}b_{-\lfloor S/2\rfloor}-b_{-S}
 +\sum_{\square<\square'}
 \bigl(2\ind{S+i+i'=0}-\ind{|S+i+i'|=1}\bigr)
\]
with $i,i'$ the two contents and the sum over unordered distinct
boxes. Opposite signs give no zeros. This equals the number of
double marks. Indeed set $a_i=b_i-b_{i+1}$ and
$T_0=\sum_{i+j=-S-1}a_i a_j$. Doubling the displayed expression,
including the correction for equal boxes, gives
\[
 b_{-\lfloor S/2\rfloor}+b_{-\lceil S/2\rceil}-2b_{-S}-T_0 .
\]
On the other hand sum $2(a_i+\ind{i<0})(-a_j)$ over $i>j$,
$i+j=-S-1$. This counts the marks by \eqref{eq:bead}. The part
with $i<0$ telescopes and at a fixed point $a_i^2=-a_i$,
giving the same formula. This also works at $S=0$. Moving the
bead at $j$ of a double mark to $j'$ removes contents $j'+1,\ldots,j$.
Replacing them by one free string of length $l$ preserves the
height. Thus every limiting height is represented on the wall.

The formulas apply as well for $x<y$, using signed $\beta$,
transposing $\mu$ upon interchange and taking $|\beta|$ in
the second axis term of \eqref{eq:energy}. Indeed the linear
part $w_0'$ of $J$ in the coordinate definition is negative reversal. For dominant $\xi$,
length additivity gives
$N_{t_{w_0'\xi}}=N_{w_0'}N_{t_\xi}N_{w_0'}^{-1}$.
The change of Bernstein chamber therefore preserves orbit
sums. Inverting the coordinates of the negative phase replaces
$(\mu,\beta)$ by $(\mu^t,-\beta)$.

\begin{lemma}[Rows at integral shifts]\label{lem:rows}
For integral values $U,V$ of $\alpha,\beta$, let $H$ be
the height of a profile obtained by evaluating its box and
string levels there, possibly before releasing double marks.
Then
\begin{equation}\label{eq:aug}
        H\sqcup(-H)\sqcup\wt(L_{|U|}\sqcup L_{|V|})
                                      =\wt(\Lambda)
\end{equation}
for a partition with multiplicities
$2m_l(\nu)+\sum_\epsilon(p_l^\epsilon+q_l^\epsilon)$.
This includes ordinary vertices with $\Lambda=\tau$ as
soon as the ordinary shape comparison is proved.
\end{lemma}
\begin{proof}
Consider $S\ge0$ and one diagram. By \eqref{eq:bead}
its contribution to the difference at $l-1,l+1$ in the
doubled list, when $l-1\equiv S\bmod2$, is
\[
  b_j-b_{j+1}+b_{j'+1}-b_{j'}
             =p_l+q_l-\ind{j<0}.
\]
The deficit is supplied by $L_S$. Other lengths get zero
from this diagram. The calculation counts both copies of zero.
For negative $S$ use transposition. Every string contributes
twice. These nonnegative differences prove the assertion.
\end{proof}

\subsection{The trace weights that we need}
Write $\pi_{\sigma,v,z}$ for the full induction with compact
coset bases, and $d\mu_{\sigma,v}$ for the Plancherel measure
with ordinary matrix trace. We use \cite[Lemmas~3.1--3.2,
Propositions~3.7--3.8]{TA}, in particular the coefficientwise limits
\begin{equation}\label{eq:f}
 f_\sigma(t_w;z)=\lim_{v\to\infty}v^{-A(H)}\pi_{\sigma,v,z}(N_w),
 \qquad
 d\mu_\sigma^0=\lim_{v\to\infty}v^{2A(H)}d\mu_{\sigma,v}.
\end{equation}
They give an isometry, with the sum over the actual lists,
\begin{equation}\label{eq:norm}
    \langle t_x,t_y\rangle=
       \sum_\sigma\int\Tr\bigl(f_\sigma(t_x;z)
                                      f_\sigma(t_y;z)^*\bigr)d\mu_\sigma^0 .
\end{equation}
The matrices are Laurent polynomials in the twists. The limiting
measures are absolutely continuous with respect to Haar measure on
the respective tori and have full support. At a zero label these
statements follow from the same compact induction and root product,
or from the finite extension as in \cite[\S\S6.6, 9]{TA}. In more
detail, the signed discrete representations admit algebraic
unitary frames on a fixed ray, by the central quotient and the
strict discrete-series weight inequalities. Induction uses a common
orthonormal coset basis independent of the twists. Each entry has
bounded Laurent support for a fixed word. The root product, after
cancellation, has a positive leading density off a finite union of
subtori, with uniform convergence on the compact torus as in
\cite[\S3.1--3.2]{TA}. The Plancherel norm one of $N_w$ excludes
any positive power in its normalized matrix on an open set. This
proves the limits and the isometry also in the extended convention.
One may use rational powers of $v$ throughout.

\begin{lemma}[Total mass]\label{lem:mass}
In \eqref{eq:norm} the mass of each individual compact
family of height $H$, including the normalizer divisor, is
\[
 \mu_H=\begin{cases}
 2^{\lfloor (B+C)/2\rfloor-d_*}&x=B,\ y=C\ \text{integers},\\
 2^{-p}&\text{exactly one integral end},\\
 1&\text{otherwise}.
 \end{cases}
\]
Here $d_*$ counts distinct active lengths in \eqref{eq:vertex},
and $p$ is as in \eqref{eq:union}, reversing the diagram if
needed. For nonintegral shifts the measure divided by this
mass is the Weyl probability measure of
$\prod_l\mathrm{Sp}_{2m_l(\nu)}$.
\end{lemma}
\begin{proof}
Use $x\ge y$ when both ends are integral.
The discrete constant in \cite[(22)]{CO} is one. When there is
no double, newly vanishing same-sign factors cancel with absolute
constant one. Their exponents all have absolute slope $2a$ in
the shift by the doubled axis and the pair sums above. Between opposite signs only
integral ends contribute powers of two. In the case \eqref{eq:union}, writing $d=d_0$ and $b_j^\rho$ for content counts,
put $a_i=b^\lambda_{i-d}$, $c_i=b^\mu_i$ with the notation of
\eqref{eq:bead}. The two opposite axis factors and the pair
differences contribute the exponent
\[
 -a_0-c_d+\sum_i(a_i-a_{i+1})(c_i-c_{i+1})=-p .
\]
Indeed with bead indicators $A_i,C_i$ of the two rows, the
differences are $A_i-\ind{i<d}$ and $C_i-\ind{i<0}$. Subtracting
the two telescoping tails leaves $-\sum_i(1-A_i)C_i$.
No pair sum is stationary since $x-y$ is nonintegral.

For two integral ends put $k_1=U/2,\ k_2=V/2$, and work on
$\Z+k_1=\Z+k_2$. Let $D_i$ be the distinct marked lengths of the
two colours. With $I_l'(j)=\ind{|j|\le(l-1)/2}$ on this lattice,
the actual signed levels divided by two, including their negatives,
have multiplicities
\[
 T_i=\sum_{l\in D_i} I_l'-R_{k_i},\qquad
 R_k(j)=\pos{k-|j|}.
\]
This is the single-colour calculation of Lemma~\ref{lem:rows}. Write $\nabla f(j)=2f(j)-f(j-1)-f(j+1)$.
The exponent of two is
\begin{equation}\label{eq:two}
 \tfrac12\langle T_1,\nabla T_2\rangle
                          -T_1(k_2)-T_2(k_1).
\end{equation}
In a sum or difference of two coordinates the numerator contributes
two at zero and the denominator subtracts one at each adjacent
level. Counting both negatives duplicates this contribution.
The last two terms are the opposite axes. Now
$\langle I_l',\nabla I_r'\rangle/2=\ind{l=r}$ and
$\langle f,\nabla R_k\rangle/2=f(j_0)-f(k)$ for even $f$, where
$j_0$ is zero or $1/2$ on the given lattice. Inserting these
identities in \eqref{eq:two} gives $|D_1\cap D_2|-|D_1|-|D_2|+\lfloor U/2\rfloor$.
Here $U=B+C,V=B-C$ and $j_0=0$ on the integral lattice,
$j_0=1/2$ on the half-integral lattice. The identities follow
by taking second differences at the endpoints and at the two
central sites.

Finally a length $l$ sign string has semisimple formal-degree
constant $1/l$ since only the $l$ length-zero words contribute
to the limiting squared norm of its matrix coefficient. In
$\Z^l/\Z\mathbf1$ the root lattice has index $l$. The $l$
scalar twists act freely on these sign extensions, cancelling
$1/l$ by \cite[Prop.~3.27, (4.96)--(4.98)]{Opdam}.
Put $I_l=\{i:\nu_i=l\}$. The relative normalizer gives $\prod_l 2^{|I_l|}|I_l|!$ in the
denominator. Between $\wt(l)$ and $\wt(r)$ the number of pairs of
sum zero minus that of sum two is $\ind{l=r}$, also for differences
by symmetry. This gives the two factors $|1-z_i/z_j|^2|1-z_i z_j|^2$ for equal lengths.
Within $\wt(l)$ the same subtraction for unordered distinct pairs
gives $\ind{l\ {\rm even}}$, hence $|1-z_i^2|^2$ for even length.
For odd length the middle coordinate supplies it.
At matching parity the interaction of a free string with one
integral colour of shift $S\ge0$, with $D$ its set of marked
lengths and $T$ its doubled multiplicity function as above, adds to the exponent of $|1-\epsilon z_i|^2$ the number
\[
 T((l-1)/2)-T((l+1)/2)-\ind{l-1\ge S}
                        =\ind{l\in D}-1
\]
by telescoping along its string, using the single-colour version
of $T_i$. All other interactions are nonstationary. Thus the
remaining signs are those for which no integral shift of
matching parity has an absent mark. With two signs the numerator is
type $C$, with one sign type $B$ up to negating variables. For $|I_l|>0$ an empty
sign set gives type $D$ with normalized integral $1/2$, also for a
single variable by direct integration. The latter occurs at
$d_*-|D_1\cup D_2|$ lengths in the two-integral-end case. This gives the claimed mass. All stationary cancellations are made first, so
the other factors converge uniformly on the compact torus.
\end{proof}

\subsection{The projection on standard vectors}
We give details of the comparisons needed below, following
\cite[\S3]{TA} and \cite[\S\S36--39]{X}. Let $\theta_\xi$ denote the
Bernstein element given by the difference of two dominant translations.
For any prescribed gap $M$ there is an integral central Laurent
expression $Q_H$ whose scalar on the compact lists is the indicator
of $H$ up to $O(v^{-M})$. In forming its factors use exponents
$R=aH$. Order the distinct real orbits by decreasing Euclidean norm.
For $R\ne0$ let $\xi_R$ be a sufficiently divisible large positive
multiple of $R$. Set
\begin{equation}\label{eq:cutoff}
    B_R=\prod_{\eta\in B_n\xi_R}(1-v^{-R\cdot\xi_R}\theta_\eta),
    \qquad Q_H=(1-B_R)\prod_{R'\ {\rm earlier}} B_{R'} .
\end{equation}
Use $B_0=0$. One aligned monomial is exactly one after normalization,
since the signs disappear with even multiples and each string has
sum of levels zero. On later orbits the normalized terms are small
by strict Cauchy--Schwarz. The earlier products vanish exactly on
their own orbits. The same construction uses ordinary permutation
orbits in the general linear case.

\begin{proposition}\label{prop:projection}
Each $w$ has a unique height $H(w)$, and $\av(w)=A(H(w))$.
With $\CT$ denoting the constant coefficient at infinity, the
following are identities in standard coordinates, read as symbols
in the last two cases, for sufficiently large gaps,
\begin{align}
 \CT(Q_HN_w)&=\ind{H(w)=H}N_w,\label{eq:indicator}\\
 \CT(v^{A(H)}Q_H)&=e_H,\qquad
 \CT(v^{-A(H)}Q_HN_xN_y)=e_H t_xt_y .\label{eq:product}
\end{align}
Here $e_H$ is the sum of the signed units at height $H$.
The leading maps in \eqref{eq:f} are star homomorphisms supported
on their own height. Each height is a union of two-sided cells.
\end{proposition}
\begin{proof}
The regular operator of $Q_H$ is close in norm to the true
spectral projection by Plancherel. It has a finite Laurent
expansion in bounded coefficient operators, since each generator
acts by a permutation plus a scalar multiple of a descent projection.
Its limit is an integral orthogonal projection and is diagonal.
Indeed the squared norm of a column equals its diagonal entry.
This gives \eqref{eq:indicator}, with each listed height attained,
and the corresponding assertion on the support of $f_\sigma$.

In the normalized matrix fields, the last two expressions in
\eqref{eq:product} have limits the identity on that height and
the matrix product there, respectively. All other fields tend
to zero on choosing the gap larger than the fixed degree bounds.
The Plancherel norm gives boundedness in the standard basis, and
the output on each fixed input has finite support independent of
$v$. Hence these limits are represented by the constant coefficients,
and \eqref{eq:norm} is injective on the resulting algebra. The
same holds in canonical coordinates since the basis change has
identity constant term and no positive powers.

For $H(w)=H$, choose a distinguished $d$ for which $[C_w]C_w C_d$
has degree $\av(w)$. Replacing $C_w$ in the first input by $Q_H C_w$
preserves this coefficient in degree $\av(w)$ by the output bound
defining $\av(w)$. Thus $\av(w)\le A(H)$. Conversely every coefficient
at $C_w$ of $(Q_H C_y)C_z$ has degree at most $\av(w)$, and the
projected matrix algebra has a unit, so some such coefficient is
nonzero in degree $A(H)$. This proves equality. In computing
$[C_w]Q_H(C_xC_y)$, higher $\av$ levels cannot return to $w$ by
P4 and lower levels have smaller degree. At the given level the
constant action is the coordinate projection already found.
This identifies the product with the original leading product.
The unit has finite support. Finally P15 makes ordinary left
and right multiplication on a degree section commute with the
opposite leading action, hence preserve the summands $e_HJ$.
A returning path stays on that degree section, proving the cell
assertion.
\end{proof}

For ordinary affine type $A$ we use the same assertion with the full
general linear lattice and the ordinary shape $\tau$. The exponent
list is $\wt(\tau)$ and its degree is $n(\tau)=\sum_i(i-1)\tau_i$.
Here is one way to pin down the partition on the ordinary
side. In the general linear Plancherel formula the compact lists
are the strings of a partition. For blocks of lengths $\tau_i$
take a translation with widely separated block levels. Apply
Lemma~\ref{lem:column} below to a height projector on the identity
column and evaluate on the sign character of each block. The
identity vector evaluates to one and all Levi standard vectors
are bounded in this evaluation. Hence \eqref{eq:indicator} puts
this translation at the height of the chosen strings.
Its ordinary shape is $\tau$ by \cite[Theorem~33.3]{X}.
The type $A$ cell theorem \cite{Shi,CPY,KP} and constancy on
cells give the assertion. For signed groups at either ordinary or signed vertices
we use the partition of Lemma~\ref{lem:rows} as a name for
the spectral height. No identification of this partition
with a geometric orbit is needed in the comparisons below.

\subsection{Constancy and refinement}\label{ss:variation}
In an open triangle, absolute box levels are nonintegral and
the two progressions have distinct residues modulo two even
up to sign. Hence the height determines the profile by
\eqref{eq:bead}. On an open integral-end segment the two
progressions combine. At $y=d_0$ the absolute value
$|2i+x-d_0|$ determines $i$ since $x$ is not integral.
Thus taking differences in the combined content multiplicities
recovers exactly the charged union \eqref{eq:union}. In both
cases the integral levels recover $\nu$ independently.

Order the ends for this argument. For a fixed label the absolute exponent levels of \eqref{eq:list} are
affine on a chamber of \eqref{eq:cuts}, in a fixed order, and
$A(H)/a$ is affine there. To check the bounds on the cuts,
a box of content $j$ uses at least $|j|+1$ boxes of its
diagram. Two distinct boxes of one diagram have sum of
absolute contents at most $2n-3$, since there is at most
one of absolute content $n-1$. An equality of two of
their signed values, allowing a change of sign and a
shift by $0$ or $\pm2$, is therefore either permanent
or requires an integer $\alpha$ or $\beta$ at most
$2n-2$. For different diagrams the sum of the absolute
contents is at most $n-2$, giving exactly the possible
bounds $n-1$ for $x$ or $y$. If a string has length $l$,
the corresponding bound on a box in another block is
$|j|\le n-l-1$, and $2|j|+l-1+2\le 2n-2$.
The axis comparisons give the same bounds by using
the content itself or its double.

The real lists remain distinct even on auxiliary lines
strictly beyond the cuts. Suppose two triples give the
same list. Cancel common contents separately in each
of the two diagrams. If any box remains, choose one with
$|j|$ minimal among the remaining boxes and write $S$
for its shift $\alpha$ or $\beta$. In the other triple
the same diagram already uses at least $|j|$ boxes,
one for each intervening content from zero. A different
content of this same colour could only cancel it by
reflection, requiring $S$ integral and $S\le2n-2$.
If the cancelling box has content $i$ of the other
colour, $|j|+|i|+1\le n$ in the other triple. Thus one
of $x,y$ is integral and at most $n-1$. Cancellation by
a string requires $S$ integral, hence $S>2n-2$, but
then the other triple has size at least
\[
                |j|+|2j+S|+1\ge S-|j|+1> n.
\]
This is impossible. The remaining strings are unique
by successive weight differences. This proof includes
intersections of auxiliary lines.

A word keeps its label throughout every such chamber.
Moreover at a vertex or edge its height is the limiting sorted
list. To see this group together all branches having the same
limiting height. Use the directions of \eqref{eq:cutoff} at the
limit. Within each $B_R$ include a factor for every possible
aligned exponent $R'(x,y)\cdot\xi_R$ of that group in place of
$R\cdot\xi_R$. Each is linear. The aligned exponent is constant
on tied coordinates of the exposing direction in the sense that
permuting those coordinates has no effect. Its monomial still
kills the free twists, by pairing opposite levels within each
string. At a zero coordinate of the direction no choice of sign
is needed. Strict gaps persist locally. For an irrational base point
approximate its direction in the rational subspace preserving
the tied values, the zeros and all linear cancellations on
the finitely many strings. Choose the multiple after this
approximation.

For the boundary assertion one needs a neighbourhood on both
sides. Use the same list of signed contents on the neighbouring
regions. When a shift changes sign, transposing its diagram and
inverting that block continues the list. A negative end weight
is transported by negating the corresponding standard generator.
The regular norm bounds for fixed numerical $v$ pass to the
boundary by continuity. In any fixed standard coefficient collect
identical affine powers first. Boundedness on an open neighbourhood
forces each remaining exponent to be nonpositive, by testing
rational points off the finitely many equality loci. Such an
exponent can vanish at an interior point only if identically zero.
This proves the grouped assertion. In particular the common
limit at a corner on an axis can be used as a height even
when the rank is small. Indeed the constant standard column
of a grouped projector agrees on all incident triangles.
For the corner calculation of Section~\ref{sec:calibration}
this is just a statement about limits from positive weights.
It needs no cell theorem at a zero weight in rank one or two.
In the interior apply the
same reasoning to both scaled expressions in \eqref{eq:product}.
Thus the height projections, original products and units are
constant on each chamber. The same argument works through a
boundary for a group with one continuing label and one linear
degree, using the grouped projector on that group alone.

Apply \cite[Theorem~5.13]{ZA} to the finite arrangement
\eqref{eq:cuts} completed by the coordinate hyperplanes and
sign images, in the original weight variables. Chamber constancy
in other orthants follows by negating the corresponding
standard generators. It follows that on each facet the three
partitions are constant, with containment in those of every
boundary facet. This is also the weak specialization direction
of \cite[Theorem~4.3]{ZS}. For avoidance of doubt about
rational rays, one may first intersect our chambers with the
finite rational arrangement of \cite[Theorem~5.13]{ZA}. Each
nonempty relative open intersection contains a rational point,
so constancy on rational parameters proves the required full
chamber assertion. The same argument then applies to facets.
In the proof of the algorithms it suffices from now on to
work with rational auxiliary triangles and their boundaries.
For lower ranks used in the argument keep the auxiliary lines
even when they are no longer necessary. Rank one with positive
ends is infinite dihedral, with $a$ a reference scale. The
same compact calculation there has just the two possible
one-box diagrams and one length-one string before specialization.
For rank zero use the trivial algebra.
\section{Two marked parabolic subgroups}\label{sec:centralizer}

The ordinary and signed lifts have a common feature. Each new
block is marked by an irreducible finite Hecke representation.
Projection onto the normalizing cosets followed by evaluation in
the marked representation becomes multiplicative in characteristic
two. We prove this explicitly, in particular for the end block
crossing the cut of a periodic window. Compare the fixed subgroup
construction in \cite{BonFold} and the one-end case in \cite{XB}.

\subsection{The groups}
For a vertex write $\cH^-$ for the affine algebra
at that vertex and $\cH^+$ for a larger algebra, with symbols
$-$ and $+$ on their Bernstein elements when necessary.
Use the following normalizations.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For a signed vertex the small weights are $(C,1,B)$.
For either end value $s=2m+e$, $e\in\{0,1\}$, add
$d_s^*=m(m+e)$ places and use weight $e$ there in $\cH^+$.
The finite parabolic $P$ is $B_{d_C^*}\times B_{d_B^*}$,
the first factor based at $1/2$ and the second at zero.
The large middle weights are one. Write $p$ for the
product of the two reversing permutations in
\eqref{eq:signed}.
\item For an ordinary vertex the small weights are
$(2T+1,2,2R+1)$. Use $N,d,h$ of \eqref{eq:window}.
The larger algebra is ordinary equal-parameter type $A$
with weight one and group $\Z^N\rtimes S_N$. Here
$P=S_h\times S_d$ on the two added intervals and $p$
is again the product of the reversing permutations.
For the argument use coordinates in decreasing order,
first the $h$ coordinates at $1/2$ and then the remaining
$N-h$ ending in the negative outside run. On these two
contiguous lists use respectively the affine maps
\[
                         u\mapsto1-\rev u,\qquad
                         z\mapsto-\rev z .
\]
Together they preserve the base alcove, including its
affine simple wall as a member of the set of walls.
Write $\iota$ for their conjugation on the group.
It preserves $P$ and acts there by its longest element.
\end{enumerate}
In each case let $\tilde w$ act as $w$ on the original
places and fix all the added positions. In the ordinary
case the original places are the two opposite outside
runs of \eqref{eq:window}. Thus $\hat w=\tilde w p$
is the word whose equal shape we use, with the convention
on multiplication in that display.

\begin{lemma}\label{lem:normal}
The minimal normalizing representatives of $P$ in the
signed case, and those fixed by $\iota$ in the ordinary
case, are precisely the $\tilde w$. They commute with
$P$. A reduced expression in the small group gives a
length-additive product of the standard lifts. Length
is additive with a factor of $P$ on either side.
\end{lemma}
\begin{proof}
In the signed case the normalizer preserves the subspace
fixed by $P$. Integral translations cannot interchange
a place at zero with one at $1/2$. The action on the
added places can be removed by $P$ itself. In the ordinary
case every nontrivial symmetric group block must map
to a whole block of the same size, with a common integral
translation. A fixed normalizer cannot interchange the
blocks since the required common translation between
their centers would be a strict half-integer. A common
translation within a block must vanish, and minimality
removes its internal permutation. A singleton place
is a fixed point of the linear reversal on the remaining
positions. If there are two such places their centers
again differ by $1/2$, so they cannot be exchanged.
The outside positions are paired, with opposite
translations. This is exactly the asserted group.

Restrict the large affine mirrors to the small alcove
space, ignoring those containing it. In the signed case
there is one mirror over a pair wall. At either end
there are $1+2d_s^*$ mirrors over an end wall of the
indicated parity. In the ordinary case there are two
over each pair wall, $1+2d$ over an integral end wall
and $1+2h$ over a strict half-integral end wall, by
taking differences of places. No other restricted
mirrors occur. Counting separating mirrors and using
the absence of inversions inside the added factors
proves ordinary Coxeter length additivity, counting
even the mirrors of weight zero. This proves the lemma.
\end{proof}

\subsection{The marking and its Schur element}
Take $E$ to be the tensor product of two finite simple
representations. For a signed end $s=2m+e$ use the
bipartition $(\delta_m,\delta_{m+e-1})$, in the Tits
convention in which the first row uses the positive Murphy
eigenvalues. For an ordinary end of staircase rank $j$ use
$\delta_j$ on $\Sym_{|\delta_j|}$. The trivial representation
is understood at size zero. For each end $p$ uses the reversing
permutation above. Reversing the order of the blocks does not
change any of the following calculations. Put $b_0=\ell(p)$
and let $s_E$ denote the Schur element for the standard trace,
$\rho_E$ a unitary realization at real $v>1$.

\begin{lemma}\label{lem:schur}
For both settings $\deg_v s_E=2b_0$. All the matrices $\rho_E(N_u)$
for $u\in P$ are $O(v^{b_0})$. The limit of
$v^{-b_0}\rho_E(C_p)$ is a nonzero projection in a compatible
limiting frame. On the signed side the order of $s_E$ at the prime
$(2)$ is the sum of the two $m$ values, strictly larger than the order of any Schur element of
a proper standard parabolic of $P$. On the ordinary side $s_E$ is a
unit at $(2,v-1)$.
\end{lemma}
\begin{proof}
All assertions are multiplicative on the two factors,
with degrees and valuations added. Work on one factor,
writing $h$ for the parity of a signed end in this proof.
The degree in the ordinary case is the usual hook formula, since
$\delta_r$ is self-transpose. All its hooks are odd, giving the unit
assertion at $v=1$. For the signed case write
$\alpha=\delta_m$, $\beta=\delta_{m+h-1}$. In the cancellation-free
Schur product \cite[Theorem~3.2]{CJ} the mixed exponents in units of
two are $h_{ij}^{\alpha,\beta}+h$ and
$h_{ij}^{\beta,\alpha}-h$, with
$h_{ij}^{\alpha,\beta}=\alpha_i-i+\beta'_j-j+1$.
They are nonnegative on the indicated diagrams. The self-hook
contribution to half the degree is
$\sum_{\rho=\alpha,\beta}(n(\rho)+n(\rho^t))$, with overall
correction $-n(\alpha\sqcup\beta)$. The mixed sum is
\[
 \sum_{\rho=\alpha,\beta}(n(\rho^t)-n(\rho))
       +2\sum_j\alpha'_j\beta'_j+h(|\alpha|-|\beta|).
\]
Using self-transposition gives $\sum_i\binom{\alpha_i+\beta_i}{2}=b_0$.

For a general signed label $(\alpha,\beta)$ at charge $h$ use the
multiset $(D_\alpha+h)\sqcup D_\beta$. If there are $2u+h$ singles,
$u+h$ are in the first row. Read the singles in decreasing order,
and let $H$ be the running excess of the first row. A zero mixed
exponent for a first-row single occurs precisely when $H\ge h$
before that step. For a second-row single the condition is $H\le h$.
For example the first equality is
$\alpha_i-i+h=j-1-\beta'_j$ with $j\le\alpha_i$,
equivalently $i-1-\beta'_j\ge h$. Thus the number of such factors
is the number of steps increasing $|H-h|$, namely $u$. Each
contributes one factor two and all other factors have order zero.
The minimal size with these singles is $u(u+h)$, by filling doubles
below $-u$ and singles from $-u$ to $u+h-1$ and subtracting the
two empty rows. Our pair attains this minimum with $u=m$.
On a proper parabolic the signed block is smaller and all
symmetric group blocks have order zero.

Finite trace orthogonality bounds the squared matrix norm of
$\rho_E(N_u)$ by $s_E$. The trivial representation of the
permutation subgroup with longest element $p$ occurs in $E$.
For the signed pair distribute $\alpha_i$ and $\beta_i$ positions
in each block and use row symmetrizers, then deform. In both cases
$C_p$ is $c_p$ times the orthogonal projection onto this space,
where
\begin{equation}\label{eq:cp}
           c_p=\sum_{y\in P_p}v^{2\ell(y)-b_0}
                     =v^{b_0}(1+O(v^{-1})),
           \qquad C_p^2=c_p C_p
\end{equation}
and $P_p$ is the indicated permutation subgroup.
The limits exist in algebraic unitary frames, or by taking the
finite leading representation. This proves the assertion.
\end{proof}

\subsection{The coefficient map}
For $Y$ in the centralizer of $\cH_P$ write its standard projection
to $\tilde w P$ as $N_{\tilde w}B_w(Y)$.
This is a bimodule projection after removing $N_{\tilde w}$,
so $B_w(Y)$ is central in $\cH_P$. Write $b_w(Y)$ for its scalar
on $E$. For integral Laurent input the scalar is integral Laurent
by the finite regular characteristic polynomial and normality.
Indeed the finite algebras are split over the rational function
field, so the central eigenvalue is in that field.

\begin{proposition}\label{prop:quot}
On the integral centralizer, taking its fixed part in the ordinary
case, the rule
\begin{equation}\label{eq:quot}
              \barb(Y)=\sum_w\overline{b_w(Y)}\,N_w^-
\end{equation}
is a surjective algebra homomorphism after reduction modulo two,
with the small weights given above. Here the bar in this formula
denotes reduction and the sum uses only the stated representatives.
\end{proposition}

\begin{proof}[Proof in the signed case]
Localize at $(2)$. For a minimal double coset representative $x$
put $K=P\cap xPx^{-1}$. It is standard parabolic in $P$.
The commuting part on $PxP$ consists of sums
\[
     \sum_{u\in P^K}N_u D N_{u^{-1}},\qquad
     D=N_x B,\quad B\in\cH_P,\quad [D,\cH_K]=0 ,
\]
where $P^K$ uses shortest representatives of $P/K$. Indeed in
$\sum_u N_u N_x B_u$ the equations of commutation at a length
increase $iu\in P^K$ give $B_{iu}=B_u N_i$. Internal steps use
$iu=uj$ with $j\in K$. This proves the formula by induction.

Multiply this expression on the right by an arbitrary centralizing
element and project to $\tilde wP$. The result after removing the
prefix has the form $\sum_{u\in P^K}N_u A N_{u^{-1}}$ with $A$
commuting with $\cH_K$. Its scalar on $E$ is
\begin{equation}\label{eq:reltrace}
              \sum_{F\in\operatorname{Irr}\cH_K}
                  \frac{s_E}{s_F^K}\Tr(A_F)
\end{equation}
where $A_F$ acts on the multiplicity space in $E|_K$.
Indeed the full average using a pair of dual standard bases on
$\cH_P$ sends $M$ to $s_E\Tr(M)\id$. On the $F$-block the inner
average for $K$ multiplies an intertwiner by $s_F^K\dim F$.
Applying this separately to the blocks proves \eqref{eq:reltrace}.
The traces are integral at $(2)$ by the finite characteristic
polynomial, since they are rational sums of integral eigenvalues.
If $K\ne P$ the scalar vanishes modulo two by Lemma~\ref{lem:schur}.
The same argument applies on the left. On a normalizing coset a
coefficient with zero reduced scalar stays in the kernel under
multiplication, by the bimodule projection. The kernel is therefore
an ideal with the standard lifts as representatives of a basis
of the quotient.

Consider a single end, writing $s=2m+h$. Use its local
order, with $d_s^*$ places between that mirror and the
nearest outside place. If there are none, the relation is
already the required one. Otherwise for the outer sign change put $T=S T' S$ where $S$ is the adjacent
standard swap and $T'$ is the sign change one place farther in.
Set $q=v-v^{-1}$, $q_h=v^h-v^{-h}$. The four-term braid gives
\[
                 T^2=S(T')^2 S+q T'ST'+q^2 T'T.
\]
The middle word is reduced and does not normalize the tail. Iterating,
the normalizing part is
\[
                1+T\left(q_h+q^2\sum_{j=1}^{d_s^*}T_j\right),
\]
where $T_j$ are the tail sign changes. In fact a term moving the
next coordinate out of its position has length increased by two
on conjugating by $S$ and cannot return to the normalizer. A term
fixing that coordinate commutes with $S$, and the sign-change
terms are exactly the ones retained in the recursion.

The $T_j$ are the Murphy operators, numbered from the mirror.
Their eigenvalues on a bipartition are $v^{h+2i}$ and $-v^{-h+2i}$
over the two lists of contents $i$ \cite{Mathas}. Modulo two the
multiset depends only on $(D_\alpha+h)\sqcup D_\beta$ by
\eqref{eq:bead}. For $E$ use the same charged union in the form
$(\varnothing,((m+h)^m))$. Summing the geometric series gives
\[
     q_h-q^2\sum_{i=1}^m\sum_{j=1}^{m+h}v^{-h+2(j-i)}
                      \equiv v^s-v^{-s}\pmod2 .
\]
This proves the quadratic relation. The other relations follow
from the standard lifts and reduced products.
\end{proof}

\begin{proof}[Proof in the ordinary case]
Work on the $E$-block in characteristic two. Over the local ring at
$(2,v-1)$ this block splits as a full matrix algebra. Indeed the
ordinary Specht lattice is free and the preimage supported on $E$
of a matrix $M$ has coefficients
$s_E^{-1}\Tr(M\rho_E(N_{y^{-1}}))$ by finite orthogonality.
These coefficients are integral over the local ring by
Lemma~\ref{lem:schur}. In a double coset the centralizer on
this block is the multiplicity space for the matrix bimodule.
Taking a matrix-unit corner realizes it as a direct summand and
commutes with specialization. The block is stable under $\iota$,
which acts by conjugation by the standard longest element on $P$.

The norms $D+\iota D$ form an ideal in the fixed subalgebra.
Two exchanged double cosets contribute only norms. For a stable
double coset the shortest representative $x$ is fixed. If
$K=P\cap xPx^{-1}\ne P$, specialize first at $v=1$ in
characteristic two. The multiplicity space there is
$\Hom_K(E,{}^x E)$, with the involution induced by the longest
permutation $w_P$ on the two arguments. This follows by restricting
the double coset bimodule to the graph of the intersection.
The element $w_P$ normalizes $K$ and is outside it. Both arguments
are modules for $K\rtimes\langle\iota\rangle$ with this action,
since $\iota x=x$. The first is projective for this group by
restriction from $P$, using the split block. For a free first
argument, the two cosets of $K$ give two copies of the second
argument exchanged by the involution on the intertwiner space.
Thus the latter is free over the group algebra of the involution.
The conclusion persists on projective summands, since that group
algebra is local. Hence $1+\iota$ has half rank. Over $\F_2(v)$
its rank can only increase from the specialization, while its
square is zero. Thus all fixed terms on these cosets are norms.

On each remaining normalizing coset the multiplicity space has
dimension one. The fixed representatives give a basis modulo norms,
and projection onto it has exactly the coefficients \eqref{eq:quot}.
An end with no inserted positions has weight one. A pair of commuting simple reflections
exchanged by $\iota$ gives weight two by squaring the product and
discarding a norm. For each remaining end separately let $r$ denote its staircase rank
and $d=|\delta_r|$. In the finite interval, using the affine junction
at the half-integer end, the lifted transposition is
$T=N_{w_{d+2}}N_{w_d}^{-1}$. Here $w_d$ reverses the intervening interval. Within the finite group on these $d+2$
places the only fixed normalizing representatives are $1,T$.
The identity coefficient of $T^2$ is one in the quotient, since
the coefficient at $y\in P$ is the standard pairing of $T$ with
$TN_y$. Thus $T^2=1+uT$ there.

To compute $u$ add two boxes to the first row of $\delta_r$, using
the empty row when $r=0$. At generic $v$ the ordinary type $A$
Hecke algebra over $\F_2(v)$ is split semisimple. By branching, $E$
occurs once. On this multiplicity line the centralizer acts by
scalars. Norms act by zero since the implementing longest element
preserves the isotypic component. The same norm argument applies
inside this finite subgroup. The full twist acts by $v^{2\sum\ct}$
by the Murphy product. The two new contents are $r,r+1$, so the
scalar of $T$ in characteristic two is $v^{2r+1}$. This gives
$u=v^{2r+1}-v^{-2r-1}$. Length additivity finishes the proof.
\end{proof}
\section{Transfer of a height and a distinguished involution}\label{sec:transfer}

\subsection{Standard columns in a face direction}
We record a calculation used for both kinds of padding and again
for removing rows. We give the argument for arbitrary weights. The direction need
not be regular, and the terminal finite representative will matter.

Take the signed or general linear group, a dominant integral
direction $\delta$, and the extended affine Levi $L$ with the
same lattice and the roots orthogonal to $\delta$.
Use shortest representatives $g,h$ for the cosets $gW_{L,0}$
of the finite Weyl group of $L$ in the full finite Weyl group.
For fixed $h$ identify
\begin{equation}\label{eq:stable}
            N_{g t_{M\delta}y h^{-1}}
                    \ \longleftrightarrow\ e_g N_y^L,\qquad y\in L.
\end{equation}
This identification is used on any fixed finite set for sufficiently
large $M$. The directions distinguish $g$, then cancellation
distinguishes $y$.

\begin{lemma}\label{lem:column}
Left multiplication by any fixed element on \eqref{eq:stable}
is, for large $M$, Bernstein induction from the regular module
of the Levi. In particular a Bernstein monomial $\Theta_\zeta$
acts on $e_1$ by $e_1\Theta_\zeta^L$, and a central orbit sum
acts on every column by the same sum in the Levi.
\end{lemma}
\begin{proof}
Let $s$ be simple, $\alpha_s$ its inward gradient, $g'$ the
representative for the finite part of $sg$, and $b=(g')^{-1}sg$.
The matrix on the right, applied to $e_g$, is
\begin{equation}\label{eq:walk}
       e_{g'}N_b^L+
       \ind{\alpha_s(g\delta)<0}(v^{L(s)}-v^{-L(s)})e_g .
\end{equation}
Here $L(s)$ denotes the weight. Indeed $g^{-1}$ and $h^{-1}$
carry the base alcove into the base Levi alcove by minimality.
The adjacent alcoves obtained by applying $(g')^{-1}$ to the
base alcove and its $s$-neighbour lie in the same Levi alcove
if $\alpha_s(g\delta)\ne0$. Thus $b$ has Levi length zero.
The descent in the large group is given by the displayed sign.
If the pairing vanishes, $g'=g$ and $b$ is a Levi simple
reflection. The descent is exactly the one in $N_b^L N_y^L$,
as $t_{M\delta}$ fixes the Levi walls. A length-zero element
of the large group gives just the first term with Levi length zero.
This proves the rule by taking $M$ large for all intermediate
columns. It also proves the relations, since the matrices can
be tested on every $e_gN_y^L$.

The matrices are right $\cH_L$-linear. To identify the identity
column take $h=1$, as the formula is independent of $h$.
For dominant $\lambda$, length additivity in
$N_{t_\lambda}N_{t_{M\delta}}=N_{t_{\lambda+M\delta}}$
gives the asserted action of $\Theta_\lambda$ on $e_1$.
Its Levi translation is invertible in that column, proving
the assertion for differences of dominant translations.
Finite Levi simple generators act there by their own standard
elements. Also $N_g e_1=e_g$, since each suffix of a reduced
word of $g$ is shortest and crosses an increasing external wall.
The Bernstein basis now identifies the induction and commuting
past $N_g$ proves the last assertion.
\end{proof}

\subsection{The two-block substitution}
Let $\mathfrak b$ denote the map \eqref{eq:quot} in either
case, on invariant elements in the ordinary case.
We work here first with the unsquared Bernstein variables
$X_i=\theta_{e_i}^+$. At an ordinary vertex invariance of
a symmetric polynomial means invariance under simultaneous
inversion. Indeed the diagram involution induces inversion
on the center. This follows from its action on translations,
or by composing the ordinary negative reversal with a
length-zero rotation. Finite changes of chamber act trivially
on the center. Write $D$ for the total number of added places.

\begin{lemma}[Substitution]\label{lem:dummy}
There is a list independent of $n$ such that on these
central polynomials $\mathfrak b$ is the following
substitution over an algebraic closure of $\F(v)$, $\F=\F_2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item In the signed case use $X_i^-=\theta^-_{e_i}$ on
the outside places and a list $a_1,\ldots,a_D$ on the
added places, well defined up to signed permutation.
The polynomial with roots $a_i^{\pm1}$ has coefficients
in $\F[v^{\pm1}]$.
\item In the ordinary case use the inverse pairs
$(X_i^-)^{1/2},(X_i^-)^{-1/2}$ on the outside places
and $a_i,a_i^{-1}$ for $1\le i\le\lfloor D/2\rfloor$,
with one extra $1$ if $D$ is odd, on the added places.
The polynomial with roots $a_i^{\pm2}$ has coefficients
in $\F[v^{\pm1}]$. The value of the indicated substitution
contains only integral powers of each $X_i^-$.
\end{enumerate}
\end{lemma}
\begin{proof}
First use just the added places. With no outside positions
the centralizer arguments of Section~\ref{sec:centralizer}
give a scalar homomorphism, since the only surviving
normalizing representative is the identity. For no added
places this is just the identity on scalars. In the signed
case symmetric functions in $X_i+X_i^{-1}$ on these
places give (i) for that homomorphism. In the ordinary
case use Laurent orbit sums in the added variables.
Exchanged sums add to a norm and vanish. The stable exponent
lists are
\[
 (b_1,\ldots,b_j,0,\ldots,0,-b_j,\ldots,-b_1),
                        \qquad b_1\ge\cdots\ge b_j>0.
\]
On evaluation at a reciprocal list, paired choices cancel
in characteristic two. A stable orbit sum becomes the
signed orbit sum of the $b_i$, padded by zeros, in
the squares of the paired variables. Thus the quotient
by norms is exactly the signed invariant ring in those
squares, by the orbit sum bases. Evaluating its elementary
generators gives (ii) for the scalar homomorphism.
Integrality follows from the coefficient rule. The case
of one place is included.

We justify why this very same scalar calculation applies
with outside letters. Choose an integral translation $L$
very deep on the outside, with strictly decreasing positive
outside coordinates in the signed case and these coordinates
followed by their negative reversals on the two ordinary
runs. Put zero on both added blocks. Its standard element
is a minimal normalizing lift, fixed by $\iota$ when required.
To compute $\mathfrak b(Z)$, multiply a central polynomial
$Z$ by $N_{t_L}$ and cancel the image of this invertible
lift at the end.

Here is the standard-coordinate calculation for that
product. Move the zero places together by a finite
permutation, preserving their order, so that
$L=gL^+$ with $L^+$ dominant and $g$ shortest modulo
the stabilizer. The Levi at $L^+$ has the large group
on the combined zero places in its own rank and individual
translations on the other places. For a fixed finite
central sum, expand its monomials in that Levi in the
Bernstein presentation. For $L^+$ sufficiently deep the
large standard expansion after multiplication by
$N_{t_{L^+}}$ is obtained by
\begin{equation}\label{eq:centraldeep}
                N_y^{\rm Levi}\longmapsto N_{t_{L^+} y}.
\end{equation}
To check this, consider
$\theta_{\lambda+L^+}$ for a monomial $\theta_\lambda$.
The convex hull of its orbit under the finite Levi stays
strictly on the positive side of every external positive
root. Use the Bernstein relation for a non-dominant
Levi simple pairing. Reflecting that weight reduces the
number of steps to dominance and the interior terms of
the root string have smaller norm. Induction first on
norm in the finite convex hull and then on the steps to
dominance expresses the monomial by dominant translations
with finite Levi generators on either side. The coefficients
are identical in the Levi and the large algebra, since
the pairing with $L^+$ vanishes on the Levi. A Levi-dominant
weight here is globally dominant. Its standard expression
and all finite Levi descent tests agree under
\eqref{eq:centraldeep}. This proves the calculation also
for the unequal signed ends.

Transport back by $N_g$ on the left and $N_g^{-1}$ on
the right. For every $y$ in this finite list,
\begin{equation}\label{eq:restore}
         N_g N_{t_{L^+}y}N_g^{-1}
                          =N_{t_L\,g y g^{-1}} .
\end{equation}
Indeed the left word increases length at every step,
and the inverse word on the right deletes a descent at
every step. The roots crossed are external since $g$
is shortest. Their signs on the left are fixed by $L^+$
and on the right by $-L^+$, up to the finite Levi
permutation and bounded translations, which cannot change
these signs. The assertion includes $y=1$, so centrality
of $Z$ gives the calculation at $L$.

Group the original symmetric polynomial by its outside
monomials. The coefficients are symmetric on the combined
added places. In the signed case projection retains only
the finite $P$ terms there. The deletions in
\eqref{eq:restore} have precisely restored the two original
blocks, so their scalar is the rank-zero scalar above.
In the ordinary case fixed representatives require opposite
outside translations with zero added translations, up to
the finite $P$ action. Nonfixed outside exponents contribute
nothing. At a fixed exponent the remaining coefficient
is invariant under simultaneous inversion. On the outside
a pair of exponents $(b,-b)$ becomes the single exponent
$b$, exactly the square-root substitution after cancelling
$N_{t_L}^-$, since $L$ is dominant on the small group.
This also follows by pairing the nonfixed monomials.
The signed case similarly gives the unmodified outside
variables. This proves the lemma.
\end{proof}

\subsection{An integral lift of the substitution}
Lift the reciprocal polynomial in either part of
Lemma~\ref{lem:dummy} coefficient by coefficient to
$\Z[v^{\pm1}]$, using coefficients zero and one on the
individual powers and keeping reciprocity. The roots
can be paired as $b_i,b_i^{-1}$. Indeed the total degree
is even and the product is one, so even the roots $1,-1$
have even multiplicity. Their degrees at infinity are
unchanged as a multiset from the original polynomial,
by the Newton polygon.

For the signed case substitute $b_i$ on the added places.
For the ordinary case substitute the square roots of the
$b_i^{\pm1}$ and the outside pairs in the lemma. Use only
polynomials in the \emph{squares} of the large variables
in this latter lift. Then the result $\mathfrak l(Z)$ is
integral, central on the small group and satisfies
\begin{equation}\label{eq:lift}
                   \ov{\mathfrak l(Z)}=\mathfrak b(Z).
\end{equation}
Indeed every signed symmetric function of the paired
variables is an integral polynomial in the coefficients
of their reciprocal polynomial, by successively comparing
coefficients of $\prod_i(1+(b_i+b_i^{-1})t+t^2)$.
No restriction to a connected component of the torus
is needed. We shall use another integral lift, of products
$F\iota(F)$, in Section~\ref{sec:lines}.

\subsection{Comparing the two lists}
Normalize the external heights by the small pair weight,
so $H^-(w)$ is the list obtained by continuous approach
to the vertex in Section~\ref{ss:variation}. In the
signed case let $K$ be the decreasing list of the $D$
nonnegative absolute degrees of the $b_i$. In the ordinary
case let $K$ contain all the degrees of the $b_i^{\pm1}$
divided by two, and an extra zero for odd $D$.
These rational lists are independent of $n$.

\begin{lemma}\label{lem:augmented}
In units of the large pair weight the list of $\hat w$ is
\[
 H^-(w)\sqcup K\quad\text{in the signed case},\qquad
 H^-(w)\sqcup(-H^-(w))\sqcup K\quad\text{in the ordinary case}.
\]
In the signed case take absolute values as in \eqref{eq:list}.
On the ordinary side take the full list with signs.
\end{lemma}
\begin{proof}

Consider the union of the actual large spectral lists
and the proposed lists in the display. In the ordinary case
the lists are self-opposite, since each ordinary string is
centred and the added roots come in reciprocal pairs, with
possible roots of height zero. Thus the orbit sums used
below are invariant under $\iota$.
\emph{All} comparisons here concern central characters
on the Plancherel support. For both groups it suffices
to match the indicators of the lists with an arbitrarily
large degree gap.

There are only finitely many lists.  The large lists are signed orbits or, in the
ordinary case, permutation orbits of full lists. For each list $R$ in the union take a sufficiently
large positive integral multiple $\xi_R$ of $R$, with
all entries divisible by four. We allow a common root
of $v$ in the coefficients. An aligned monomial has
value
\begin{equation}\label{eq:unitlift}
                  v^{R\cdot\xi_R}U(v),\qquad
                  U(v)\in 1+v^{-1}\Z[[v^{-1}]]
\end{equation}
after further multiplying the cocharacters if necessary.
On ordinary type $A$ lists, on equal signed lists and on
the small outside lists the phases cancel. Indeed each
string has zero sum of exponents and the signs are
removed by even powers. At zero labels the additional
phases may be treated by the same test, or by taking
limits from generic parameters.

For the added roots the aligned exponents are constant
within each height and zero at height zero. Products
over a complete positive height, after removing the
degree, are integral Laurent series units with constant
term $\pm1$. To see this take the product of the $k$
highest roots at each strict positive break. It is the
unique largest root among all $k$-fold products. Their
monic polynomial is integral Laurent by symmetry.
Scale by this largest degree. The reduction at infinity
has one nonzero simple root, equal to $1$ or $-1$ by
the leading coefficient at the Newton vertex of the
lifted polynomial. Successive coefficient comparison
at this simple root gives a series over $\Z$.
Taking ratios gives the assertion for each height.
For signed lists the inversion of negative heights just
selects these positive roots. In ordinary lists opposite
heights are paired. Doubling the chosen multiples again
if necessary proves \eqref{eq:unitlift}. Only finitely
many units occur.

Construct \eqref{eq:cutoff} for the union of lists,
ordered by decreasing norm. For each aligned unit in
\eqref{eq:unitlift} use a copy of the orbit product in
$B_R$ with the factor
\[
             1-v^{-R\cdot\xi_R}[U^{-1}]_{\le M}\,\theta_\eta ,
              \qquad \eta\in{\rm Orb}(\xi_R),
\]
where the truncation is in $v^{-1}$ through order $M$.
Use $B_0=0$. This is invariant under $\iota$ on the ordinary side by the pairing
just specified. On its own list
$B_R$ vanishes to arbitrarily high order as $M$ grows.
On later lists it is $1$ to any prescribed order by
choosing the multiples large at the outset. To arrange
both requirements first choose all multiples and then
choose $M$ larger than the sum of all possible positive
degrees of the other factors plus the required accuracy.
The latter degrees are bounded independently of $M$.
Thus $Q_R$ and $\mathfrak l(Q_R)$ approximate the
indicators of the same list to strictly negative error
on both collections, uniformly at compact phases.

Consequently the two bounded regular operators have as
constant terms the two coordinate indicators in question,
by comparison with \eqref{eq:indicator}.
Finally project $Q_R N_{\tilde w}$ to $\tilde wP$ and
write $b$ for its central scalar on $E$. By
\eqref{eq:quot} it reduces modulo two to the diagonal
coefficient of $\mathfrak l(Q_R)N_w^-$ at $w$.
Multiplying on the right by $C_p$ and projecting to this
same coset gives $b\rho_E(C_p)$ on $E$. If $e$ is the
large diagonal indicator at $\tilde w p$, this matrix is
\[
                  e\,\rho_E(N_p)+o(v^{b_0}).
\]
Indeed the correction from $N_p$ to $C_p$ is strictly
negative, the large operator is bounded with the
specified constant term, and every term projected to
$P$ satisfies Lemma~\ref{lem:schur}. Therefore
$b=e+o(1)$. Both indicators belong to $\{0,1\}$ and
their reductions coincide. They agree for every $R$,
proving the lemma.
\end{proof}

\begin{proposition}[The background]\label{prop:background}
At either kind of vertex the partition of \eqref{eq:aug} for
the small word equals the one computed on the large word.
For the ordinary lift the latter is its ordinary insertion
shape. In the signed lift it is the partition of
Lemma~\ref{lem:rows} for the large height at the new end
ratios $B\bmod2,C\bmod2$.
\end{proposition}
\begin{proof}
Pass to full lists. In the signed case let
$K^\natural=K\sqcup(-K)$, adding one zero if both
large ends have weight one. In the ordinary case put
$K^\natural=K$. For notation suppose $U\ge V\ge0$, interchanging
the two ends if necessary. The list is integral, since it occurs
as part of an integral list in Lemma~\ref{lem:augmented}.
Its size is $|(L_U\sqcup L_{|V|})|$. Indeed in the signed case
\[
 2\lfloor B^2/4\rfloor+2\lfloor C^2/4\rfloor+
                          \indc{B,C\ {\rm odd}}
       =\lfloor U^2/4\rfloor+\lfloor V^2/4\rfloor ,
\]
and in the ordinary case $(L_U\sqcup L_{|V|})=\delta_R+\delta_T$
by rowwise addition, of size $d+h$.

Fix any length $l$. We can choose the two outside diagrams
so that their combined contribution at $l-1$ minus the one
at $l+1$ is exactly $-m_l((L_U\sqcup L_{|V|}))$. For a shift $S$ with
$l\in L_S$ take a column of height $-j$, $j=(l-1-S)/2$.
It has $p_l=q_l=0$ in \eqref{eq:marks}. For every other
shift take the empty diagram. Add strings of lengths
different from $l$ if a larger outside rank is needed.
Such a real list occurs on a standard word on approach from
any incident open triangle by Section~\ref{ss:variation}. This use of arbitrary ranks needs no
additional P-properties. The nonzero diagonal standard
projection in the first paragraph of the proof of
Proposition~\ref{prop:projection} used just the compact lists
and the regular norm. The same is true of their continuation
and the list comparison in Lemma~\ref{lem:augmented}.
Since the large full list is the weight list of a partition,
\[
                  K^\natural(l-1)-K^\natural(l+1)
                                      \ \ge\ m_l((L_U\sqcup L_{|V|})).
\]
All these inequalities are equalities by the size of
$K^\natural$. This proves \eqref{eq:aug}.
 \end{proof}

In particular the ordinary multiplicities at $O$ are exactly
\eqref{eq:multO}. The same reasoning shows that the full list
in \eqref{eq:aug} on any closed triangle can be computed by
evaluating the profile of that triangle at the indicated vertex.
The two diagrams need not remain individually recognizable at
that vertex.

\begin{lemma}[Degree gap]\label{lem:gap}
Let $A^+,A^-$ be the degrees for the matched lists, including
the different pair weights. Then
\begin{equation}\label{eq:gap}
                      A^+=A^-+b_0 .
\end{equation}
\end{lemma}
\begin{proof}
Put $g(t)=(1-|t|/2)_+$. We use
\begin{equation}\label{eq:tent}
      (S-u)_+=((S\bmod2)-u)_+
                   +2\sum_{z\in\wt(L_S)}g(u-z),\qquad u\ge0.
\end{equation}
Here $S$ is a nonnegative integer. The multiplicity at $j\ge0$
in $\wt(L_S)$ is $(S-j)_+/2$ on its parity lattice.
Linear interpolation in steps of two proves the identity,
including the interval from zero to one for odd $S$.

For two signed groups apply \eqref{eq:tent} at $U,|V|$ and
subtract the formulas at
$U'=(B\bmod2)+(C\bmod2)$ and
$V'=|(B\bmod2)-(C\bmod2)|$. Their parities agree with those of
the two original shifts. The difference of the two background
lists of weights is exactly $K\sqcup(-K)$.
Hence the extra pair interactions with any outside entry $u$
in the large degree are the difference of the two axis
contributions in \eqref{eq:energy}. Outside pair interactions
agree already. The degree on the added coordinates alone is
$\ell(p)$ by P12, since $p$ is longest in a permutation
parabolic. Equivalently this applies the rank-zero substitution
to the added blocks. For clarity, no small-rank convention
for a signed affine group is needed here. When the added
rank is below four, order the ends so that $B\ge C$. For
$(B,C)=(1,1),(2,1),(2,2),(3,1),(3,2)$ the added lists are
respectively $(),(1),(2,0),(2,0),(3,1,1)$. Direct substitution
in \eqref{eq:energy} gives $0,0,0,1,1$, respectively, as required.

For the ordinary lift, on the full weight list of a
partition $\rho$ the sum of $g(u-u')$ over unordered pairs
of distinct positions is $n(\rho)=\sum(i-1)\rho_i$.
Indeed the multiplicities at zero and one in the endomorphism
module of the $\mathfrak{sl}_2$-module with these rows sum
to $\sum_{i,j}\min(\rho_i,\rho_j)$. Subtract the dimension
of the original module and divide by two. For the ordinary
background the internal contribution is
$n(\delta_R+\delta_T)=\ell(p)$, using rowwise addition.
Each pair of opposite outside entries contributes $(1-u)_+$
internally for $u\ge0$. The two shifts have opposite parity,
so \eqref{eq:tent} accounts for this term and all interactions
with the background. The remaining pairs give precisely
the pair terms of \eqref{eq:energy} at $a=2$.
\end{proof}

\subsection{Restricting distinguished involutions}
\begin{lemma}\label{lem:coset}
Suppose $Y$ centralizes $\cH_P$ and the coefficients of $YC_p$
in standard coordinates have degree at most $D$.
Then $\deg b_z(Y)\le D$. If its coefficient at degree $D$ is
nonzero, the same degree occurs in $YC_p$ at some $\tilde z u$
with $u\in P$ in the finite right cell of $p$.
In the ordinary case the coefficient of $b_z(Y)$ at that degree
is exactly $[v^D N_{\tilde z p}]YC_p$.
\end{lemma}
\begin{proof}
Remove the prefix in the coset and apply $\rho_E$.
The result is $b_z(Y)\rho_E(C_p)$. The bound follows by
Lemma~\ref{lem:schur}. Divide by $v^{D+b_0}$ and pass to the
limit. Write $T_u=\lim v^{-b_0}\rho_E(N_u)$. The limit is
\begin{equation}\label{eq:topfinite}
        [v^D]b_z(Y)\ T_p
             =\sum_{u\in P} [v^D N_{\tilde z u}]YC_p\ T_u .
\end{equation}
The matrices $T_u$ give the finite leading representation,
extended by zero on other layers. This follows from finite
Schur orthogonality and the projection to the canonical degree
section, or the finite version of Proposition~\ref{prop:projection}.
The element $p$ is the longest element of a permutation parabolic,
hence distinguished by P12 and the unchanged identity coefficient.
Its matrix is a nonzero projection. Multiply \eqref{eq:topfinite}
on the left by $T_p$. Any surviving $u$ belongs to the row of
$p$. In the ordinary case multiply also on the right by $T_p$.
The finite matrix-unit rule then leaves just $u=p$.
\end{proof}

We use the following elementary facts about a parabolic $P$.
For $t$ shortest in $tP$ the highest coset part of $C_{tu}$
is $N_t C_u$, by triangularity and bar invariance in coset
order. Hence right equivalences in $P$ lift past a fixed $t$
on the left. Moreover if $x$ lies in the ambient column of a
finite word $v$, the suffix of $x$ in $P$ belongs to the finite
column of $v$. Indeed inducing a finite left lower set gives
the left lower set consisting of all shortest prefixes times
that set, by the same triangular argument \cite{Geck}.
Use mutual reachability. Zero letters can be taken out by the
crossed product or retained in the coset bar argument.

\begin{proof}[Proof of Theorem~\ref{th:deletion}]
First work in the full signed groups. Write $\hat z=\tilde z p$
in this proof. Fix matched projectors $Q^+,Q^-$ of
Lemma~\ref{lem:augmented}, with gap large enough for all operations
below. The coefficient comparisons are integral before reduction.
Let $d$ be a distinguished index of the small height. In
Lemma~\ref{lem:coset} take $Y=Q^+$, $D=b_0-A^+=-A^-$.
Indeed $v^{A^+}Q^+$ has leading vector the large unit and
right multiplication by $v^{-b_0}C_p$ is bounded. Its limit
keeps exactly the coordinates with all right descents in $P_p$.
For a single generator this follows from the standard product.
For the longest permutation take a reduced expression, since all
lower terms vanish at this scale.

By \eqref{eq:quot} and \eqref{eq:product}, the degree $-A^-$
coefficient at $d$ of the reduced scalar is $n_d$ modulo two,
which is nonzero. The leading descent projection therefore retains a large distinguished index $\tilde d u$
where $u$ is in the row of $p$. It lies in the row of $\hat d$
by the parabolic fact above. This proves that the unique large
distinguished index of that row belongs to $\tilde d P$.

Now let $w$ be any small word in the row of $d$, and take
$Y=Q^+N_{\tilde d}N_{\tilde w}$. We have
\begin{equation}\label{eq:compareprod}
    YC_p=c_p^{-1}Q^+ N_{\tilde d}C_p N_{\tilde w} C_p .
\end{equation}
By \eqref{eq:product}, the right side has degree at most
$A^+-b_0=A^-$, and its top vector is $t_{\hat d}t_{\hat w}$,
since the corrections to each marked standard input are
strictly negative. The coefficient at $w$ in the small product
is $n_d$. Thus Lemma~\ref{lem:coset} gives a nonzero coefficient
of $t_{\hat d}t_{\hat w}$ at $\tilde w u$ with $u$ in the row of
$p$. By P8 this output lies in the row of $\hat d$, and by the
coset rule it lies in the row of $\hat w$. The preceding
paragraph identifies the large distinguished involution as an
element of $\tilde d P$. Its restriction to the original coordinates is $d$.
In the cases with zero generators multiply them out on
the right as in Section~\ref{ss:signed}. For two zero ends the
two quotient characters record the parity of the translation
and the parity of the signs after removing the left zero generator.
All corrections act on added places, since a positive even
end adds at least one place. Thus the restriction is unchanged
and gives \eqref{eq:delete}. Inversion proves the column
formula.
\end{proof}

\begin{corollary}\label{cor:apex}
At $O$ the right cells of the small group are exactly the fibres
of $Q$ in \eqref{eq:window}, and the left cells are
the fibres of $P$.
\end{corollary}
\begin{proof}
In the ordinary setting the same argument uses the last sentence
of Lemma~\ref{lem:coset}. A distinguished $d$ lifts to the actual
ordinary distinguished $\tilde d p$, and the row of $w$ lifts to
its row. Distinct distinguished elements have distinct lifts.
The ordinary cell theorem proves the assertion, with the sides
exchanged by the coordinate convention.
\end{proof}
\section{The image of the ordinary window}\label{sec:image}

We retain the full signed group $W$ in this and the next section.
Work at $O$. Use $p$ for the product of reversing permutations in group order as in
Section~\ref{sec:centralizer}. We first determine all the
ordinary weights at a fixed pair of tabloids, without prescribing
the finer profile. Each finite interval must be taken into account
even though it is fixed on all input windows.

\subsection{The finite indices}
In a left parabolic factorization $x=uz$, with $z$ shortest and
$u\in P=\Sym_h\times\Sym_d$, test whether $u$ is in the finite row of $p$.
In a right factorization test for the finite column of $p$.
Call the positions passing both tests the $p$-corner.
We use $P$ also for an insertion tabloid, with the meaning clear
from the argument. On the enlarged group the involution $\iota$
of Section~\ref{sec:centralizer} sends this corner to the one
with indices of $\iota p$. Return its two finite indices to
those of $p$ by the matrix units of the finite cell of shapes
$\delta_T,\delta_R$. Denote the resulting operation by $\Sigma$.

Here are details on the action on ordinary cells. Let $e_E$ be
the exact finite simple projection at $E$. On any parabolic coset
the limit of the finite action of $v^{-b_0} e_E N_u$ for $u$ in
that finite cell is its matrix-unit action in the finite leading
algebra. It is zero on other finite cells. This follows from the
finite trace projection as in Lemma~\ref{lem:coset}. On a given
ordinary affine shape this operator commutes with the opposite
leading multiplication, by taking limits of the commuting actions
on the projected products \eqref{eq:product}. It preserves the
shape since the shape projector is central. Thus it acts by
multiplication on its own side, by evaluating on the shape unit.
A finite row test is a diagonal projection, hence keeps whole
affine rows. A finite replacement on the left carries a retained
row to a row independent of the other end. Indeed on its diagonal
unit the result is a single symbol and multiplying by the adjoint
on the left gives the original unit. In a general linear matrix
ring over a representation ring this forces the character to be
a line. The same argument applies to columns.

In fact each such replacement preserves the normalized weight.
In a factorization the finite permutation is the relative order
of the letters on the corresponding interval, using the inverse
window on the other side. Changing just its recording tableau
is a sequence of Knuth moves confined to this interval. The same
moves are valid on the full ordinary window and preserve its
weight \cite[Proposition~5.10]{KP}. Use inversion for the dual
operation. Each finite
interval is inside the chosen period even at the second end.

\subsection{The shift of the weight}
\begin{lemma}\label{lem:actions}
With indices in $[1,N]$, and periodic extension, put
\[
 \mathcal R_b f(i)=f(i+b),\qquad
 \mathcal D_h f(i)=N+1-f(N+1-h-i).
\]
The following statements hold in the normalization of
\eqref{eq:window}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For $h=0$, $\mathcal D_0$ evacuates both tabloids.
It replaces each weight by
$-\rev\gamma_l+(\kappa_i(P)-\kappa_i(Q))\mathbf1$,
where $i$ is the first row of that length.
\item A position rotation $\mathcal R_b$ with
$0\le b\le N$ subtracts $b$ cyclically from the
entries of the recording tabloid. It adds the constant
$\#\{j\le b:j\in Q_i\}$ to the weight of length $l$,
where $i$ is as in (i). The insertion tabloid is unchanged.
\item Changing just the finite recording tableau of
the values in a contiguous interval of positions inside
$[1,N]$, keeping their insertion tableau, preserves
the ordinary weights. It changes only the recording
tabloid of the full window. The analogous statement
holds in the inverse window.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) use \cite[Thm.~3.8]{CFKLY} and
\cite[Thm.~4.11, Cor.~4.14 and 4.15]{YZE}.
The energy at the cut is computed by the exchanges of
Section~\ref{ss:energy}. For precision, in equal-row
groups the symmetrized offset is $c(P)-c(Q)$, where
$c$ starts at zero in each group and has successive
differences the local charges. In translating the
reflected stream altitudes to representation weights,
the remaining vector for each tabloid is
$\kappa(S)-c(S)-c(\Ev S)$. This is constant within
each group by the adjacent difference identity of
\cite{YZE}, hence equals $\kappa_i(S)$ at its first
row. This gives exactly the displayed signs. For (ii)
iterate \cite[Def.~5.2, Prop.~5.5]{KP}. A letter passing
the cut adds a determinant precisely when it is in
the first row of its length. For (iii) the two finite
words on the interval differ by ordinary Knuth moves
within it. Each is an ordinary affine star operation
away from the cut. Apply \cite[Prop.~5.10]{KP}.
\end{proof}

It follows that on the ordinary data the action of $\Sigma$ is
\begin{equation}\label{eq:sigmaordinary}
      (P,Q,\gamma_l)\longmapsto
        (P',Q',-\rev\gamma_l+
          (d_l(Q)-d_l(P))\one).
\end{equation}
Here $P'$ depends only on $P$, and $Q'$ only on $Q$.
Indeed on windows $\iota$ is
$f(i)\mapsto N+1-h-f(N+1-h-i)$. After negative reversal
there is a position rotation by $h$ and a value displacement
by $-h$. The latter acts dually by inversion. The two counts
of the first $h$ letters after evacuation are exactly the
corrections in \eqref{eq:energybit}. Finite replacements
preserve the weights.

\begin{lemma}\label{lem:fixed}
In the ordinary extended group the marked words $\tilde w p$
are precisely the fixed positions of $\Sigma$ in the $p$-corner.
\end{lemma}
\begin{proof}
In a fixed normalizing coset the shortest representative is a
paired outside map with zero common middle translation. The two
finite tests select just the index $p$, which is restored by
$\Sigma$. Moved double cosets have no fixed position.

Let $x$ be the fixed shortest representative of another stable
double coset and $K=P\cap xPx^{-1}\subsetneq P$.
On its finite-dimensional span take the $E$-block on both sides.
Consider the operator
\[
                Z\longmapsto N_{w_P}^{-1}\iota(Z)N_{w_P}
\]
where $w_P$ is the longest permutation in $P$. It commutes with
both finite actions, since $\iota$ acts on $P$ by conjugation by
$w_P$. It is an involution there, as the full twist acts on $E$
by one. Its trace, taken as zero on the discarded blocks, is
constant for real $v>0$, by continuity and semisimplicity.

At $v=1$ the action on the multiplicity space
$\Hom_K(E,{}^x E)$ is the action of the longest permutation
on the two arguments, as in Proposition~\ref{prop:quot}.
Its trace is zero. Indeed insert the averaging projection over
$K$. Each term contains a factor $\chi_E(w_P u)$ with $u\in K$.
The longest element normalizes $K$ and is outside it, so all
elements of $w_P K$ have even order. Such a permutation has
an even cycle. The Murnaghan--Nakayama rule starting with that
cycle gives zero, since both staircases have only odd hooks and the even cycle lies in one factor.

At infinity this trace counts fixed positions with no cancellation.
To see this, the finite operator $e_E N_{w_P}$ is bounded, being
a self-adjoint involution on the retained block. Its limit exists
by rationality on the standard basis. Within the finite matrix
block it conjugates matrix units to those obtained by applying
$\iota$ to both indices. Hence it is the corresponding permutation
matrix times one common sign. The two signs cancel in the displayed
operator. On a parabolic coset the action is the same finite
action. The limit on the selected double block is thus a
permutation of the retained positions, whose restriction to the
$p$-corner is $\Sigma$. The zero trace excludes any fixed
position. When both finite factors are trivial the fixed indices are paired directly.
\end{proof}

\begin{corollary}\label{cor:grid}
A tabloid $T$ occurs at $O$ precisely when ordinary inverse
insertion of $(T,T,0)$ can be unpadded. For two such tabloids
$P,Q$ of the same shape, the allowed ordinary weights are exactly
the dominant integral vectors satisfying, for every length,
\begin{equation}\label{eq:middle}
             \gamma_{l,j}+\gamma_{l,M_l+1-j}
                          =D_l=d_l(Q)-d_l(P).
\end{equation}
In particular a pair occurs if and only if $D_l$ is even
at the odd multiplicities. At a fixed occurring pair put
$k=\lfloor M_l/2\rfloor$ and $\xi_{l,i}=\gamma_{l,i}-D_l/2$
for $1\le i\le k$. The parameter set is the product over lengths of
\[
  \delta_l'\one+\mathcal Y_k,\qquad
  \delta_l'=\begin{cases}0,&2\mid D_l,\\1/2,&2\nmid D_l,\end{cases}
  \qquad
  \mathcal Y_k=\{y\in\Z^k:y_1\ge\cdots\ge y_k\ge0\}.
\]
\end{corollary}
\begin{proof}
The finite tests and the return of an index under $\Sigma$ depend
on that end only. Inversion exchanges the ends. Thus the ordinary
zero-weight diagonal passes exactly for occurring indices. On any
pair of them it remains to solve \eqref{eq:sigmaordinary}.
The assertions follow, including the integrality test at a middle
entry. Each diagonal has $\delta_l'=0$ at every length.
\end{proof}
\section{Which middle pairs are fixed?}\label{sec:lines}

Consider one ordinary shape $\tau$ at $O$. The same pair of
ordinary tabloids can occur with different profiles in the
open triangle. We prove that the decision at an even multiplicity
is made exactly at contact and can be read from the two diagonal
decisions. The sign of the decision will be computed in
Section~\ref{sec:calibration}. The proof uses the first two
elementary functions and a bound on the number of free variables.
It extends the method of \cite[\S\S38--43]{X} to two marked intervals.

\subsection{Leading operators with two variables}
Replace the two powers of $v$ at the ends by
\[
          v^{2T+1}t_0,\qquad v^{2R+1}t_n,\qquad
          u_+=t_nt_0,\quad u_-=t_n/t_0 .
\]
Let $\Pi$ be the diagonal standard projection of an
ordinary shape $\tau$. By a leading operator on this
shape we mean the degree-zero matrix of a central
expression multiplied by its grouped projection lift
with a sufficiently large gap. The primary degree is
in $v$, with the $u$ variables held fixed. We record
the rules of this calculation.

\begin{lemma}\label{lem:principal}
Suppose finitely many such central expressions have
bounded values on the compact lists in the group at
fixed positive $t_0,t_n$ as $v\to\infty$. Their leading
matrices have integral Laurent entries in $t_0,t_n$,
commute, and multiply according to their leading scalar
values on those lists. Equal scalar values on every
list give equal matrices. After substitution
$t_i=v^{\epsilon_i}$ on a sufficiently small generic
ray, the top calculation on any fixed finite set of
columns can be made in these leading matrices whenever
the degrees retained are sufficiently close to zero.
\end{lemma}
\begin{proof}
Use the grouped lifts in Section~\ref{ss:variation},
including the secondary powers in the aligned scalar
exponents. At fixed positive $t_i$ this gives arbitrary
primary accuracy on a compact neighborhood in those
variables. Indeed the incident formulas
\eqref{eq:list} apply on the generic sides and the
bounds extend by continuity. When the smaller signed
shift changes sign, transpose the corresponding diagram
and invert the coordinates of that sign to keep the
formula with the signed shift. The regular operator
norm is bounded by the supremum of the scalar norms.
It follows in every standard entry that positive
primary coefficients vanish identically as Laurent
polynomials in the two variables. The degree-zero
matrices are integral by the standard multiplication
rules. A difference with zero leading scalar has
strictly negative degree in every standard entry.
The same reasoning on products gives the assertion
on multiplication. More explicitly, every fixed
column and any prescribed finite number of products
have finite support independent of the parameters.
Terms of strictly negative primary degree stay below
any specified fixed multiple of
$|\epsilon_0|+|\epsilon_n|$ in absolute proximity to
zero on the negative side, upon taking the ray sufficiently
small. This proves the last assertion. When a relation
is checked column by column the ray may be shrunk for
the given column, since its primary coefficients are
unchanged.
\end{proof}

\subsection{The level polynomials}
Use the list of the $n$ small torus coordinates and
their inverses. At exponent $2j$, $j\ge0$, let $L(j)$
be the multiset of leading coefficients after removing
$v^{2j}$. At zero include both entries. For $U$ add one virtual row of phase $u_+$ at each
length of $L_U$. For $V$ use the lengths of $L_{|V|}$ with
phase $-u_-$ for $V\ge0$, $-u_-^{-1}$ for $V<0$. A row
contributes its phase once at every nonnegative level of its
weight list.
The actual levels before adding virtual rows have fixed
sizes on this orbit, by Proposition~\ref{prop:background}.
Their elementary polynomials are leading operators.
Indeed let $k$ entries lie strictly above an actual level
and $m$ on it. The elementary function of order $k$ on the
outside coordinates and their inverses, normalized by the
sum of the $k$ highest exponents, gives the product of all
higher phases. Order $k+j$ with the corresponding normalization
gives this product times the $j$th elementary function on the
level for $0\le j\le m$. Products of phases above a level have only
finitely many possible values, all signed Laurent
monomials in $t_0,t_n$ since the free phases cancel.
Their inverses are integral polynomials in them, using
the monic polynomial on these possible values, whose
constant term is a unit. Descend from the top level.
The virtual factors themselves are scalar polynomials.

At a length $l$ use $s=1,u=u_+$ if $l-1\equiv U\bmod2$,
and $s=-1,u=u_-$ otherwise. Define $Y_l$ by
\begin{equation}\label{eq:rowscalar}
 \prod_{\zeta\in Y_l}(1+z\zeta)=
       \frac{\prod_{\xi\in L(l-1)}(1+sz\xi)}
            {\prod_{\xi\in L(l+1)}(1+sz\xi)} .
\end{equation}
The quotient is computed as a power series at zero.
On each incident profile it is the polynomial for
\begin{equation}\label{eq:Y}
 Y_l=\{u:p_l=1\}\sqcup\{u^{-1}:q_l=1\}
                   \sqcup\bigsqcup_{i:\nu_i=l}
                              \{s z_i,s z_i^{-1}\}.
\end{equation}
Indeed the two signed contributions before adding
the background have differences $p_l-\ind{j<0}$ and
$q_l-\ind{j'\ge0}$, with $j,j'$ as in \eqref{eq:marks}.
After multiplying by $s$ their phases are $u,u^{-1}$.
The virtual row supplies exactly the missing factor. This proves the formula, including
the zero level. It also proves the degree $M_l$ assertion
on leading matrices. The elementary operators are
symmetric for real positive $t_0,t_n$. Their scalar
values are real on every compact list, so the adjoint
has the same leading values.

\begin{lemma}\label{lem:deform}
Work on $\Pi$, with identity denoted by $1$. For
$M=M_l>0$ odd the determinant has the form
\begin{equation}\label{eq:odd}
                \det Y_l=uP_l+u^{-1}(1-P_l)
\end{equation}
where $P_l$ is the diagonal indicator of $p_l=1$.
For every $M>0$ the first elementary operator has the form
\begin{equation}\label{eq:ABC}
                  S=e_1(Y_l)=uA+B+u^{-1}C .
\end{equation}
For odd $M$, $A=P_l$ and $C=1-P_l$.
For even $M$, $A$ and $C$ are diagonal projections
detecting removal of a pair on the side where $u$
increases and decreases respectively. In the even case
\begin{equation}\label{eq:second}
         e_2(Y_l)=uU_1+V_1+u^{-1}W_1,\qquad
                     U_1=ABA,\qquad W_1=CBC.
\end{equation}
All matrices in the coefficients are constant integral
matrices. Their assertions for different lengths hold
simultaneously.
\end{lemma}
\begin{proof}
The values in \eqref{eq:Y} have degree at most
$|\epsilon_n\pm\epsilon_0|$ in the elementary functions
on any perturbed ray. Indeed at most one pair of
opposite moving entries occurs. Hence the exponent
support of each leading matrix is in the line segment
between $u$ and $u^{-1}$, by separation with small
generic linear forms and Lemma~\ref{lem:principal}.
Its only integral points are these monomials and $1$.
For odd $M$ the determinant satisfies
$(D-u)(D-u^{-1})=0$. Its constant coefficient in $u$
vanishes. For example, at $u=1$ and $-1$ a symmetric
solution is respectively $1$ and $-1$, by squaring
$D\mp1$. The polynomial identities and symmetry
continue to these real values. The two remaining
coefficients are complementary symmetric projections.

On any perturbed ray with $u\to\infty$, $S/u$ has
limit one or zero on each fine family, according to
the occurrence of $u$. Comparing with the sum of their
central projection lifts identifies $A$ with exactly
this diagonal indicator. The same argument for $u\to0$
gives $C$, and applied to the determinant proves
\eqref{eq:odd}. This is an operator identity because
the differences have strictly negative spectral degree
after scaling. It works with either sign of the other
perturbation. Within each triangle it persists by
Section~\ref{ss:variation}.

For even $M$ put $D'=2S/u-(S/u)^2$. On profiles with a
moving pair this is $1+O(u^{-2})$ as $u\to\infty$,
and on the others $O(u^{-1})$. Thus, on all profiles,
\[
                 e_2(Y_l)/u-D'(S-u)D'=O(u^{-1}).
\]
The comparison may be made on a small rational ray as
above. The matrix of $D'$ is $A+O(u^{-1})$ and
$A(A-1)=(A-1)A=0$. Its displayed product has constant
coefficient $ABA$. This proves the first identity in
\eqref{eq:second}. Reverse the direction to obtain the
other one.
\end{proof}

There is a useful parity restriction on $B$ in \eqref{eq:ABC}.
Let $\partial w$ be the sum of its translation coordinates
modulo two and $D_\partial N_w=(-1)^{\partial w}N_w$.
Changing $t_0$ to $-t_0$ conjugates the standard action by
$D_\partial$ and negates the first standard generator.
It negates every Bernstein coordinate. The grouped lift is
unchanged up to conjugation by taking even exposing exponents.
In the level calculation the signs of the higher phase products
and their inverses cancel, and the virtual phases are also
negated. Thus $S(-u)=-D_\partial S(u)D_\partial$.
It follows that $B$ has zero diagonal. We write $A_l,B_l,C_l$
for the coefficients of $S_l=e_1(Y_l)$ and
$H_l=e_2(Y_l)$, $B_l^{(2)}=V_1$ when $l$ needs to be shown.

\subsection{Two Pieri calculations modulo two}
Put $R=\wt(\tau)$ in decreasing order and let $d_i^+$ be the
sum of its $i$ largest entries. On the ordinary side for $j\ge0$
write $k=\#\{u\in R:u>j\}$, $m=\#\{u\in R:u=j\}$. Define
\[
  E_j(u)=1+\sum_{a=1}^m
        u^a v^{-2d_k^+-aj}e_k(\Theta^{-1})e_{k+a}(\Theta),
  \qquad
  F_{l,b}=[u^b]\, E_{l-1}(u)/E_{l+1}(u).
\]
Only $b=1,2$ will be needed. On the ordinary compact list let
$Z_l$ be the variables of the strings of length $l$. Selecting
the higher entries and their opposite levels shows that $E_j$
has leading value $\prod_{l:\,j\in\wt(l)}\prod_{z\in Z_l}(1+u z)$.
Thus $F_{l,b}$ gives $e_b(Z_l)$.

\begin{lemma}\label{lem:ordinaryaction}
Localize to $\tau$ by the ordinary projector. The leading action
of $F_{l,b}\iota(F_{l,b})$ on the ordinary based ring is tensoring
by $\bigwedge^b V_l\otimes(\bigwedge^b V_l)^\vee$, with $V_l$
the defining representation of $\gl_{M_l}$. In this formula
$\iota$ acts on central symmetric polynomials by inversion.
\end{lemma}
\begin{proof}
The bounded leading operator acts by a central element since it
commutes with the two projected multiplications in
\eqref{eq:product} and can be evaluated on the unit. By
\cite[Theorem~7.2]{KP} it is a Laurent character symmetric within
each length. We check the identification of variables in precisely
that weight convention.

Take the general linear Levi of consecutive blocks of lengths
$\tau_i$ and translate them by widely separated decreasing
integers $M\delta_i$. In the identity column of
Lemma~\ref{lem:column} a central expression is the same expression
in the Levi. Its limit on every fixed Levi coordinate is bounded
by the ambient bound. The limiting Levi operator commutes with
the descent projections, the limits of $v^{-1}N_s^L$ for Levi
simple reflections. On the identity vector only length-zero
outputs can therefore occur. These are independent rotations
of the blocks. Evaluation on the sign strings sends a rotation
by one place to $(-1)^{\tau_i-1} z_i$, since translation in
the first coordinate is that rotation followed by $\tau_i-1$
finite simple steps. Positive length standard terms have negative
degree under this evaluation. The coefficients of the length-zero
outputs are consequently the monomial coefficients of
$e_b(Z_l)e_b(Z_l^{-1})$. The signs cancel between the dual factors.

By \cite[Theorem~33.3]{X}, the separated translations have fixed
ordinary tabloids with weights arbitrarily far from the walls
within each length. Every bounded rotation shifts just its
weight by the rotation number, up to a common reversal of
convention. On such weights multiplication by a fixed Laurent
character gives one displacement for each monomial with its
coefficient, by the alternating Weyl numerator. The gaps can
be chosen after the finite supports are fixed. This identifies
the desired character, unchanged on dualizing all factors.
\end{proof}

\begin{lemma}\label{lem:normlift}
At $t_0=t_n=1$, modulo two and up to adding a constant times the identity,
$S_l(1)$ is the submatrix of the ordinary action in
Lemma~\ref{lem:ordinaryaction} for $b=1$ on the marked entries.
For $H_l(1)$ use $b=2$, up to adding a linear combination of
$S_l(1)$ and the identity. The constants depend only on $l,\tau$.
\end{lemma}
\begin{proof}
On the ordinary torus take $F=F_{l,b}$ and write $F^{[2]}$
for the same expression with $v$ replaced by $v^2$ in its
coefficients. Since the alphabet of Lemma~\ref{lem:dummy}
is reciprocal, the product $F\iota(F)$ in characteristic two
is the square of the substitution into $F$. Thus it lifts to
the integral expression
\[
 F^{[2]}\big((\theta_i,\theta_i^{-1})_i,(b_j,b_j^{-1})_j,(1)\big)
\]
using the small variables and the lifted reciprocal roots
in \eqref{eq:lift}, with the final $1$ only in odd added size.

On the small height use the full augmented list, which has
levels twice those of $R$. At a break in the added list the
product of the complete higher phases is a sign, by the
Newton vertex argument of Lemma~\ref{lem:augmented}. At a given
level one obtains integral elementary functions for the added phases.
Select all strictly higher roots followed by the required number
at the level and divide by that complete higher sign. On the
outside list higher products are also signs at $u=1$. Thus
the normalization in $E_j$ works unchanged. Indeed selecting
the opposite levels in the inverse list supplies the inverse
higher product. At zero the same argument uses just the strictly
positive levels.

It follows that the small leading series for the quotient of
the two $E_j$ differs from the series of the $Y_l(1)$ only
by the sign change of the series variable and multiplication
by a fixed scalar series in $\Z[[u]]$ with constant term one.
The latter replaces the virtual phases by those of the added
roots. Taking the first two coefficients gives the claimed
constant corrections. A sufficiently accurate matched projector
kills all other heights.

To compare the actual entries use Lemma~\ref{lem:coset} with
$D=0$ and $Y=Q^+F_{l,b}\iota(F_{l,b})N_{\tilde w}$ for every
small input $w$. The large regular action preceding $N_{\tilde w}$
is bounded. The lower terms in $N_{\tilde w}C_p$ are strictly
negative, so the ordinary output coefficient at $\tilde z p$
is exactly the marked coefficient. Reduction by
\eqref{eq:quot} gives the corresponding small entry at $z$.
\end{proof}

Join two points of the product in Corollary~\ref{cor:grid}
when one of the coordinates changes by one, subject to the
inequalities. Call these steps of the corresponding length.
All the factors are connected.

\begin{corollary}\label{cor:edges}
Modulo two, on a fixed occurring pair, the following hold.
\begin{enumerate}
\item $B_l$ is the adjacency matrix for steps of length $l$.
It has no entries between different pairs modulo two.
\item At distance two in this factor $H_l(1)$ has entry one
for changes in two distinct coordinates, zero for a change of
two in one coordinate.
\item If $M_l$ is positive even, $A_l+C_l$ on the diagonal
differs by a constant from the indicator of contact.
\end{enumerate}
\end{corollary}
\begin{proof}
Use the exterior Pieri rule in Lemmas~\ref{lem:ordinaryaction}
and \ref{lem:normlift}, translating by a determinant if needed.
A nontrivial step in $V_l\otimes V_l^\vee$ must increase one
coordinate and decrease its reflected coordinate to preserve
\eqref{eq:middle}. The required addition and removal are unique.
For two steps in different coordinates there are two forced
increases and two forced decreases on disjoint sets. The first
addition is legal, since a failure of dominance cannot be
repaired by removing boxes at disjoint places. There is exactly
one such term. Increasing a single coordinate twice is impossible
in an exterior square. This proves the first two assertions.
The diagonal of the first product counts the distinct entries
of the highest weight, one possible addition per run. For even
multiplicity their number is even except at contact, by reflection.
Use the zero diagonal of $B_l$.
\end{proof}

\subsection{A bound from the number of variables}
The constant in Corollary~\ref{cor:edges}(iii) and the behaviour
at arbitrarily large multiplicities can be settled without a
classification of the unequal-parameter leading algebra.

\begin{lemma}\label{lem:sparse}
Fix an occurring diagonal pair $(T,T)$ and put
$K=\sum_l\lfloor M_l/2\rfloor$. For $K>0$, among positions with
all coordinates in $[0,R]$, only $O((1+R)^{K-1})$ can have a
double mark at any length on either of two opposite generic perturbations.
Consequently the constant in Corollary~\ref{cor:edges}(iii)
is zero.
\end{lemma}
\begin{proof}
The ordinary grid has order $R^K$ in this box. A point is reached
from zero in at most $KR$ steps. Every step occurs with nonzero
coefficient in some $B_l$ by Corollary~\ref{cor:edges}. These
operators are constant coefficients of fixed finite standard
expressions. Thus the signed words on these positions have
Coxeter length $O(1+R)$, including the occurrences of the first
generator. Indeed a fixed standard multiplier increases length by
at most the largest length in its support.

On either of two opposite sufficiently close generic perturbations each such
word with a double mark is supported by \eqref{eq:f} on families
of at most $K-1$ free variables, by \eqref{eq:multO}.
Here the multiplicity equation is used at the common limiting
shape, so the conclusion applies also on the increasing side.
For a word of length $O(1+R)$ the Laurent exponents in these
variables have absolute values $O(1+R)$, by multiplying the
finitely many generator matrices. There are finitely many families
of fixed matrix sizes for this rank. The space of all such
matrices has dimension $O((1+R)^{K-1})$. The words in question
have orthonormal images by \eqref{eq:norm}. Summing the two
bounds proves the first assertion.

Positions with a tie or a zero among their free coordinates
also number $O((1+R)^{K-1})$. Thus there is a strictly separated
point where both indicators vanish. This gives zero constant
at every even group, including on other pairs of the same
shape by Lemma~\ref{lem:normlift}. When $K=0$ there is no
even group to test.
\end{proof}

\subsection{A local calculation at two steps}
\begin{theorem}\label{th:cut}
On a diagonal $(T,T)$ and at a positive even multiplicity, exactly
one of the two directions can give a double mark. In that
direction it does so precisely at contact. At an odd multiplicity
the high mark is constant on this diagonal.
\end{theorem}
\begin{proof}
First the diagonal indicators at an even group depend only on
the corresponding coordinates. In fact choose
$t_0=1,t_n=u$ so that the two variables $u_+,u_-$ vary
together. Commutation of the first elementary operators
for $l\ne l'$ gives
\[
        [A_l,B_{l'}]=[A_{l'},B_l]
\]
at the coefficient of $u$, and similarly for $C$. The supports
of the two sides modulo two are disjoint by
Corollary~\ref{cor:edges}. Thus both vanish modulo two,
which for the diagonal bits implies constancy along every
step of the other factor. At odd multiplicity commute the
determinant with $S_{l'}(u)$, now also allowing $l'=l$.
The coefficient involving $B_{l'}$ shows that $P_l$ commutes
with every $B_{l'}$, proving the odd assertion.

Fix $M_l=2k>0$. In this factor write $A,B,C,V$ for $A_l,B_l,C_l,B_l^{(2)}$ in
\eqref{eq:ABC}--\eqref{eq:second}. Regard $A,C$ as functions
on $\mathcal Y_k$. By Lemma~\ref{lem:sparse} they are complementary
on $y_k=0$ and equal off it. Put $Y=\{A=1\}$. At distance two
between $a\in Y$ and $b\notin Y$ take the coefficient of $u$
in $[S_l(u),H_l(u)]=0$ to obtain
\[
                     [A,V]+[B,ABA]=0 .
\]
In this entry $V$ agrees modulo two with $H_l(1)$, since
$B_{ab}=0$ modulo two. The second commutator has entry
$-\sum_{z\in Y} B_{az}B_{zb}$. Hence
\begin{equation}\label{eq:paths}
 \#\{\text{two-step paths from $a$ to $b$ via $Y$}\}
 \equiv
 \begin{cases}
  1&\text{for two different coordinates},\\
  0&\text{for a single coordinate twice}
 \end{cases}\pmod2 .
\end{equation}
This also holds for $Y=\{C=1\}$.

Every elementary square has an even number of its vertices in
$Y$. Otherwise two opposite vertices of different colours would
have either zero or two intermediate vertices in $Y$. It follows
that whether an increment $y_i=j$ to $j+1$ changes colour depends
only on $i,j$. Indeed the other coordinates range over two
connected sets of partitions, bounded below by $j+1$ above the
chosen position and bounded above by $j$ below it. Each step
in these sets gives a square.

For $i<k$ keep $y_k=0$ and take two consecutive increments of
$y_i$ starting at any $j\ge0$, with enough room above. If their
endpoints have different colours for $A$, they do for $C$ too.
By \eqref{eq:paths} the unique intermediate vertex has both
values zero, contradicting complementarity. Thus the change
bit at $j$ equals that at $j+1$ for every $j$. It is constant
and it must be zero. Indeed in arbitrarily large boxes there are
adjacent points in this direction both avoiding the exceptional
set of Lemma~\ref{lem:sparse}, since the number of such edges
before exclusions has order $R^K$. This works for each $i<k$
and for both indicators. They therefore depend only on $y_k$.

If $k\ge2$, start with the last two coordinates equal to $j$
and increase both by one. There is only one path of length two.
Its intermediate vertex has the colour of the start, so
\eqref{eq:paths} forbids a change from zero to one.
At $j=0$ the two indicators are complementary. The one that
is zero stays zero, and at $j>0$ the indicators agree, so both
vanish.

If $k=1$, at $u=1$ every actual family has a free string at
this length, by the survival test after \eqref{eq:marks}.
The scalar of $S_l(1)$ is $s(z+z^{-1})$.
Its diagonal on any unit standard vector of the height is
strictly less than two. Indeed it is the integral of that
function against measures of total mass one, absolutely
continuous in $z$, by \eqref{eq:norm} and the bounded central
lift. Thus $A=C=1$ is impossible, which settles this case.
\end{proof}

\begin{corollary}\label{cor:elig}
On a mixed pair $(P,Q)$ at positive even multiplicity a double
mark occurs in one of the two directions precisely at contact.
The direction is then the one allowed on both diagonals.
At odd multiplicity the high mark agrees with its values on
both diagonals.
\end{corollary}
\begin{proof}
Take the distinguished involutions at the two ends on a sufficiently
close ray on either side. By refinement at $O$ and
Corollary~\ref{cor:apex} they belong to the two ordinary
diagonals. Their indicators on that side are those of the given
element, since they have the same finer height. For even
multiplicity Theorem~\ref{th:cut} consequently excludes simultaneous
double marks in the two directions at any entry. The congruence
from Lemma~\ref{lem:sparse} is now an equality. The same
argument gives the odd assertion.
\end{proof}

\begin{theorem}[Determinant weights]\label{th:line}
On a profile $(\lambda,\mu,\varnothing)$ in an open triangle
each length of the ordinary shape occurs at most twice and
\begin{equation}\label{eq:line}
                        2\gamma_l=(d_l(Q)-d_l(P))\one.
\end{equation}
In particular the two ordinary tabloids determine the word
on this profile.
\end{theorem}
\begin{proof}
By \eqref{eq:multO} a repeated length has multiplicity
two and carries both marks. Corollary~\ref{cor:elig} gives
equality of its two weights. Apply \eqref{eq:middle}.
\end{proof}
\section{Separating individual records}\label{sec:separation}

We now show that a fixed fine profile has just the two
ordinary records, even when some of its rows can move.
Only the ordinary type $A$ assertion about separated rows
is used in this section. In particular no description of
the based ring in type $C$ is required.

\subsection{The fine matrix}
When a height consists only of discrete representations, its
coordinate subspace is finite with dimension
$\sum_\sigma m_\sigma^2$, where $m_\sigma=\dim\pi_{\sigma,v}$
and the sum is over those representations.
Indeed the actual regular spectral projection has this rank by
Plancherel. Its distance from the constant coordinate projection
tends to zero in operator norm by \eqref{eq:indicator}.
Two orthogonal projections at distance less than one restrict
injectively to one another's images. Consequently \eqref{eq:norm}
identifies the complex height algebra with the full direct sum
of the matrix algebras.

\begin{proposition}\label{prop:fine}
On a fine profile $(\lambda,\mu,\varnothing)$ the occurring
ordinary recording tabloids label the rows without repetition.
The same set labels the columns. Every pair occurs once,
with the weight \eqref{eq:line}.
\end{proposition}
\begin{proof}
There is one matrix algebra of size $m_\sigma$. By
Lemma~\ref{lem:mass} every signed unit has rank one. They sum
to the identity, so there are $m_\sigma$ rows and every
intersection has dimension one. Distinct recording tabloids
belong to different rows by refinement at $O$ and
Corollary~\ref{cor:apex}. There are at most $m_\sigma$ such
tabloids, and the same set occurs on the other side by inversion.
By Theorem~\ref{th:line} a pair gives at most one element.
All $m_\sigma^2$ elements must therefore give distinct pairs
in a square of size at most $m_\sigma$. This proves the assertion.
\end{proof}

\subsection{Free rows in an open triangle and at an integral end}
For the second application we give the argument at the same
time on $y=d_0$, $x\notin\Z$. The stationary part of a height
means the one in signed rank $k=n-|\nu|$ obtained on removing
the strings. For now the individual stationary rows at an
integral end are just their actual cell indices. We also write $[u]=t_u$ in the following
leading calculations.

\subsection{A column at large translation}
Let $l_1,\ldots,l_f$ be the parts of $\nu$ in decreasing order
and let $k=n-|\nu|$. On these consecutive initial blocks and
the remaining signed block take the extended affine Levi with
finite part $\prod_i\Sym_{l_i}\times B_k$.
Denote by $\cP$ the shortest representatives modulo this subgroup
in $B_n$. Such a representative is specified by the images of the
first blocks as ordered signed sets without repetition of absolute
letters. Within each block use the order
$1,\ldots,n,-n,\ldots,-1$. The remaining images are positive
and increasing. Here an image $-j$ means the image of a unit
vector is $-e_j$.

Take an integral vector $\delta$ with constant strictly decreasing
positive levels on the successive blocks and zero on the last
one. In a general linear block of size $l$ use the rotation
$\omega(X)=(X_l+1,X_1,\ldots,X_{l-1})$. Set
$\omega^b=\prod_i\omega_i^{b_i}$ in this subsection, with
$b=(b_i)\in\Z^f$ an auxiliary tuple of powers. For $g,h\in\cP$
and $u$ in the last signed group consider
\begin{equation}\label{eq:deep}
              w_M=g\,t_{M\delta}\,\omega^b u\,h^{-1}.
\end{equation}
Use $h^\circ$ for $h$ with all images of the first blocks
negated and the order in each of those blocks reversed.
The inverse of \eqref{eq:deep} has the same form with
$g,h$ replaced by $h^\circ,g^\circ$, and $u$ by $u^{-1}$.

\begin{lemma}[A deep column]\label{lem:deep}
Appending these strings to the height of $u$ gives the height of
$w_M$ for all sufficiently large $M$. Fix an actual residual
compact family of that height in rank $k$, where here the residual
height means the one before appending. Use its leading map $f^0$
and the induced map $f$ with the new twists. For a fixed leading
element $B$ of the enlarged height, if $B$ acts on $[w_M]$ on
the left by a scalar $\beta_M$, then for sufficiently large $M$
\[
           f(B)\bigl(e_g\otimes f^0([u])\bigr)
                  =\beta_M e_g\otimes f^0([u]).
\]
In this statement $e_g$ is a column vector and the residual matrix
is read column by column. The assertion applies in particular to
any row or two-sided unit, for either of the present parameters.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:column} with this $\delta$.
In the standard columns with fixed $h$ make the
assignment
\begin{equation}\label{eq:assign}
    N_{g t_{M\delta}y h^{-1}}
          \longmapsto e_g\otimes v^{-A_0}\pi_{\rm Levi}(N_y^{\rm Levi}),
\end{equation}
where $y$ is in the extended Levi, $A_0$ is the degree of the
residual family and on a string
\[
        N_j\longmapsto -v^{-a},\qquad
        \theta_{e_j}\longmapsto z_i v^{a(2j-l_i-1)}
\]
in its local coordinates. Thus the rotation has scalar
$(-1)^{l_i-1}z_i$. The limiting image of \eqref{eq:deep}
is $e_g\otimes f^0([u])$ times a nonzero monomial.

If the residual family itself has general linear factors,
the same calculation applies by transitivity of induction.
Indeed the shortest representatives for nested Levi subgroups
multiply to the shortest representatives for the finer cosets,
with additive lengths. The resulting compact frames agree.
In this use the total inducing list includes both the old
and the new twists.

The assignment \eqref{eq:assign} is bounded on the finite support
in question by \eqref{eq:f} and the string character. Apply first
a height projector $Q_H$. On the inducing side its limiting scalar
is one for the appended list. On the standard side the leading
action is diagonal. For a residual family detecting $[u]$ this
forces the height assertion, and such a family exists by
\eqref{eq:norm}. For any residual family at this height apply
$v^{-A(H)}Q_H N_x$ for each symbol of $B$. Its standard action
is bounded with limit the left leading multiplication by
\eqref{eq:product}. The inducing side tends to $f([x])$.
Strict losses remain strict under \eqref{eq:assign}, proving
the assertion after cancelling the rotation monomial.
\end{proof}

\subsection{Which rows occur}
\begin{proposition}\label{prop:inflate}
Inside a triangle and also on an open integral-end segment the actual
rows with the given strings are in bijection with pairs $(g,i)$
of a signed placement and a residual row. On \eqref{eq:deep} the
indices are $(g,\rh(u))$ and $(h^\circ,\lh(u))$, using the
corresponding residual indices. Two such indices meet whenever their stationary indices
meet. They lie in the same two-sided cell precisely when their
stationary indices do.
\end{proposition}
\begin{proof}
With nonintegral shifts the free strings are fixed by the height.
Consequently the complete list of inducing families at this height
is obtained from all the residual discrete families by adjoining
just those strings. Use their induced frames, with compatible
residual frames in \eqref{eq:f}. Let $p$ be any enlarged row unit.
In Lemma~\ref{lem:deep} take $u=d_i$ for each residual unit and
take all $g$. Since the action of $p$ on a standard symbol is
zero or one, $f(p)$ is a sum of the projections
\begin{equation}\label{eq:blockunit}
                      E_{gg}\otimes f^0(p_i)
\end{equation}
in those frames. Indeed its action on their images has the same
zero-one reading at all assignments and all twists by the
standard-coordinate calculation. These projections sum to the
identity and are mutually orthogonal.

Each summand \eqref{eq:blockunit} has squared norm one in
\eqref{eq:norm}. By Lemma~\ref{lem:mass} the residual trace
weights have not changed and the added Weyl measure has total
mass one. Since $\|p\|^2=1$ exactly one summand occurs. The row
units sum to the identity, so every pair $(g,i)$ occurs once.
Now use any residual $u$ in Lemma~\ref{lem:deep}, and a family
detecting it, to obtain the stated row. Inversion gives the
column. The choices of
$g,h$ are independent, so every nonempty residual corner gives
nonempty corners between all placements. For a zero residual
corner, the two residual projections have disjoint support on
the residual discrete blocks, by the full matrix assertion
above. Hence the same is true after induction. Faithfulness
in \eqref{eq:norm} then gives the converse. Apply the connected
component description to obtain the two-sided assertion.
This includes residual rank zero with one empty index.
\end{proof}

\begin{corollary}\label{cor:records}
Within each profile on an open triangle, rows are specified
by $Q$, columns by $P$. Every pair of occurring records at
that profile occurs together. At an integral end an incident
fine record maps to the ordered list \eqref{eq:arms} and the
actual residual wall record of $Q^0$ or $P^0$, respectively.
\end{corollary}
\begin{proof}
At a fine profile choose $u$ with the desired residual row and
take a word \eqref{eq:deep}. Its outside strings in the ordinary
window are increasing periodic bijections of well-separated
positive and negative slopes. Its middle permutation is the
ordinary window of $u$ with the same two added blocks. By the
separated-row formula \cite[Theorem~33.3]{X} the recording
tabloid is obtained by sorting \eqref{eq:undo} from the actual
rows $A_i$, the residual tabloid and the reflected rows.
A positive image at coordinate $j$ has its positive slope at
$2n+d+1-j$, a negative image at $j$. This proves \eqref{eq:arms}.
The separated-row argument applies with both marked intervals since
it is an arbitrary bounded periodic permutation in that formula.

Any other element of the same fine row has the same tabloid by
refinement at $O$ and Corollary~\ref{cor:apex}. Conversely the
reversed exchanges recover both the placement and the residual
fine tabloid, hence the fine row. When the fine
row is specialized to the integral end, the same separated
representative has that placement and the residual wall
row containing its stationary row. Refinement applies both
in the original and in the residual rank. It identifies
the wall record of the given input, without having to
choose a large translation in the algorithm. In particular
the same placement works in the two adjacent triangles.
The assertion for a pair in a triangle follows from
Proposition~\ref{prop:fine} and Proposition~\ref{prop:inflate}.
\end{proof}

\subsection{Compatibility before computing the bits}
Use the \emph{actual} mark at odd multiplicity and the
increasing diagonal decision of Theorem~\ref{th:cut} at
positive even multiplicity. The increasing decision refers
to the variable $u_+$ or $u_-$ of that group. On a given
triangle complement the even decision if the shift decreases.
Call these the actual bits on an occurring tabloid. They
are defined without the energy formula.

\begin{lemma}\label{lem:eligible}
The fine profiles in which a given tabloid occurs are exactly
those with the same shape at $O$, the prescribed odd marks,
and with double marks permitted only at even groups of bit one.
The two end bits on an occurring pair agree at odd multiplicities.
At a positive even group their difference modulo two is
$d_l(Q)-d_l(P)\bmod2$.
\end{lemma}
\begin{proof}
A profile occurs at one end precisely when it occurs on its
diagonal, by Corollary~\ref{cor:records}. On that diagonal all
the coordinate sets in Corollary~\ref{cor:grid} are integral.
The bottom coordinate can independently be zero or strictly
positive in each positive even group. Theorem~\ref{th:cut}
and Corollary~\ref{cor:elig} give the claimed incidence and
the assertion at odd groups.

If the bits differ at an even group there can be no contact
by Corollary~\ref{cor:elig}, so the residue in
Corollary~\ref{cor:grid} is half-integral. If they agree,
choose the direction giving bit one on both diagonals. On
the two diagonals prescribe a double at this length and no
other doubles. The odd choices agree, including in this
direction, so the resulting profiles coincide. The two ends
occur together on this profile by Corollary~\ref{cor:records}.
This gives contact and proves that the residue is integral.
The argument applies at $V=0$ as well, since the two
perturbations are in the positive cone and use the same
ordinary window.
\end{proof}
\section{Calibrating the two directions}\label{sec:calibration}

The preceding comparison determines the allowed changes on
a pair of records, up to the choice of the increasing direction.
We now determine that choice. A difficulty with two nonempty
staircases is to identify a finite product at a signed corner.
We do this by moving backwards along the line of fixed
difference $x-y$. The argument works with the partitions
of Lemma~\ref{lem:rows} alone.

\subsection{Finite records and a change of cut}
For a finite signed group use the positive sign ratio $z$. The Tits
convention for a bipartition is the one in
Lemma~\ref{lem:schur}. Our insertion labels are
obtained by tensoring with the full sign character. Thus the Tits
pair $(\beta^t,\alpha^t)$ has insertion label $(\alpha,\beta)$.
This convention assigns the column to the finite longest permutation
in ordinary insertion. For $r<z<r+1$ the finite ordinary shape $B$
in \eqref{eq:finitewindow} has
\begin{equation}\label{eq:runner}
             D_B=(2D_\alpha+r+1)\sqcup(2D_\beta-r).
\end{equation}
In particular it has core $\delta_r$. The two tableaux in
\eqref{eq:finitewindow} distinguish the finite rows and columns and
every pair of the corresponding domino tableaux occurs. These are
the finite type $B$ theorem \cite[Theorem~1.1, Proposition~2.1]{TD}
and the conversion \cite[Theorem~3.3]{BGIL}. For the character and
quotient conventions see \cite[\S\S2.4--2.7]{ZF}. Formula
\eqref{eq:runner} follows by starting at $\delta_r$ and moving
one bead by two at a domino addition. A new box of content $i$
on the two runners moves a bead to $2i+r+1$ or $2i-r$.
In coordinate convention the input is the inverse signed
permutation, so the recording tableau gives the right cell.

We give a detail about realizing the reference tableaux of
Section~\ref{ss:reference}. In the finite window the first and last
single deletions separately give the same shape. Indeed negative
reversal exchanges them, and the two orders of the reversed
core blocks are related by Knuth and dual Knuth moves inside
an interval of consecutive positions and values. These moves
preserve shape on either larger word. The end of the slide
deleting the smallest recording label is consequently the
corner of the largest label. Deleting the largest first makes
the slide stop one step earlier. The two lost boxes form a
domino, and the tableau left over is the recording tableau on
the intervening interval. This gives an injection from possible
recording tableaux to domino chains starting at the prescribed
core tableau. Apply the same argument to the inverse for the
insertion tableaux. The sum of the squares of the chain counts
over shapes is $2^e e!$ in signed rank $e$, by the two-runner
bijection with standard bitableaux. The ordinary pairs already
account for $2^e e!$ different words. Hence every pair of chains
is realized, with the reverse slides stated there.

For an integer weight ratio $b'=2m+h'$ with $h'\in\{0,1\}$
the finite family of a word of incident shape $\rho$ determines,
and is determined by, the decreasing sequence
\begin{equation}\label{eq:floor}
        E_i(b',\rho)=\floor{\frac{\rho_i-i+h'}2}
                          \quad(i=1,2,\ldots).
\end{equation}
Indeed the family is the charged multiset
$(D_\alpha+b')\sqcup D_\beta$ in the convention of
\eqref{eq:runner}. Applying the floor to the two runners at
$r=b'-1$ or $r=b'$ gives this same multiset shifted by $-m$.
For the symbol convention see \cite[\S3.3]{TD},
\cite[\S\S2.4, 2.6 and 4]{ZF}. We explain also why the sequence
is the same for a fixed word at the two incident ranks.
By \cite[Theorem~3.1]{PietR} the shape changes by boundary
moves at variable squares of the old rank. At such a square
$(i,j)$ the integers $j-i-1$ and $j-i$ have the same floor
in \eqref{eq:floor}, since $j-i+h'$ is odd. This includes
the positions in the new core. For $b'=0$ only the incident
rank zero is needed and the formula simply defines a sequence.

For precision, at $b'>0$ the two-sided assertion here also
follows from the finite wall theorem
\cite[Theorem~1.1 and Proposition~3.1]{TD}. All lower-rank
shapes in one finite two-sided cell have the same sequence
by the boundary calculation. Conversely the single floor
classes of a fixed sequence admit all distributions with the
required charges. They are connected by exchanges of two
consecutive unlike assignments. Each exchange is realized
by an open path in a suitable tableau, as in
Lemma~\ref{lem:rim} below. Indeed the single classes are
the variable boundary squares, the double classes fill
both positions, and the number of occupied single sites
is half the excess of their total number over $b'$ by
the two runner charges. After pairing the two in question,
successively cancel adjacent unlike sites to complete the
matching. This proves the assertion since a lower-rank
shape itself is a fine two-sided cell. The argument for
Lemma~\ref{lem:rim} uses only the boundary squares and
the two runners, independently of this assertion.

Decompose $n=a_0+b_0'$ and take a finite signed
permutation at each end on $a_0,b_0'$ coordinates
respectively, with the first block at zero. Use
involutions. With the two added permutations in \eqref{eq:finitewindow}
the resulting ordinary permutation at a cut between
the blocks is a finite direct sum of shapes
$\rho,\kappa$ of sizes $2a_0+d,2b_0'+h$ respectively.
In this subsection $\kappa$ without an argument denotes
a partition. Write $\tau=\rho+\kappa$ for their rowwise
sum. Let $Q$ be the recording tabloid at the original
cut of \eqref{eq:window}.

\begin{lemma}\label{lem:reference}
The lifted involution is the ordinary entry $(Q,Q,0)$.
For every $l$ with first index $i$ in $\tau$,
\begin{equation}\label{eq:reference}
                            d_l(Q)\equiv\kappa_i\pmod2 .
\end{equation}
\end{lemma}
\begin{proof}
At the cut between the two blocks the ordinary
correspondence on finite permutations is the finite
Robinson--Schensted correspondence with weight zero.
One can see the weight assertion also from the
idempotency of the diagonal entry in the finite
symmetric group, which persists in the ordinary affine
layer by parabolic compatibility. Moving the cut by
conjugation with a rotation preserves weight zero
on a diagonal by Lemma~\ref{lem:actions}. A finite
direct sum concatenates the rows of its two recording
tableaux. In particular if $\tau_i=\tau_{i+1}$ then
$\rho_i=\rho_{i+1}$ and $\kappa_i=\kappa_{i+1}$.

We detail the contribution of the starting cut.
Set $b=b_0'$. Rotating the positions by $b$ moves
the cut to the beginning of the block of shape $\rho$,
and changes the parameter of position reflection
from $h$ to $h+2b=|\kappa|$. The row table there,
$Q^\circ$, is the finite direct sum recording tableau,
since the simultaneous value shift to make the word
finite has no effect on this table. To see the change
of the determinant line, keep a fixed insertion table
$F$ of shape $\tau$. Use $\mathcal D_h$ followed by
the two finite recording replacements on the positions.
The action on recording tables fixes $Q$ by
Lemma~\ref{lem:fixed}, independently of the chosen
insertion table. On weights it is negative reversal
plus $d_l(Q)+\kappa_i(F)$ by Lemma~\ref{lem:actions}.
Under the change of cut the two replacements are
transported into the corresponding intervals, which
remain inside a period. Since
\[
            \mathcal D_{h+2b}\mathcal R_b
                           =\mathcal R_b\mathcal D_h ,
\]
the shift computed with $Q^\circ,h+2b$ differs from
the old one by twice the determinant change of the
position rotation. Here the term of the fixed
insertion table cancels. Thus the parity is unchanged.

At this new cut $\kappa_i(Q^\circ)=0$, since the
recording tableau is standard. Indeed the local
prefix inequalities for a standard tableau give
no crossings for the exchanges on the reversed
complementary rows, or one can apply (i) to a
finite permutation and a row-superstandard insertion
table. The initial $|\kappa|$ entries of $\Ev Q^\circ$
form a subtableau of shape $\kappa$. This follows by
reversing and complementing the finite direct sum,
which puts the second block first. The correction
in (ii) with $b=|\kappa|$ now counts exactly
$\kappa_i$ letters. This proves \eqref{eq:reference}.
\end{proof}

In particular a finite product has ordinary shape $\rho+\kappa$
at $O$ and contact in every positive even group. These
last two assertions also hold for a product of arbitrary
finite words in the two factors. Indeed the rotation in
Lemma~\ref{lem:actions} changes weights only by constants
within each group.

\subsection{A calculation using the two opposite corners}
Let $\rho,\kappa$ be the two finite shapes at $O$ in the
preceding order, $\tau=\rho+\kappa$. If $l$ starts at row
$i$ set
\begin{equation}\label{eq:predict}
                 s_l=(-1)^{i-1+R+\rho_i}.
\end{equation}
We claim that $s_l=1$ exactly for increasing bit one.
First use these signs as a prescription, without assuming
the claim. At an odd multiplicity take $p_l-q_l=s_l$.
At an even multiplicity use a double in the increasing
direction for $s_l=1$, in the decreasing direction for
$s_l=-1$, with no marks on the opposite side.

\begin{lemma}\label{lem:checker}
The prescription obeys \eqref{eq:charge} and gives profiles
of size $n$. Conversely, given any occurring ordinary shape,
any choices of odd signs satisfying the two charges and any
even signs can be realized in \eqref{eq:predict} by two such
finite involutions.
\end{lemma}
\begin{proof}
Let $H=\ell(\tau)\bmod 2$ and
$\Omega_S=\sum_{l-1\equiv S,\ M_l\ {\rm odd}}s_l$,
for $S=U,V$ with congruence modulo two. The checkerboard
difference $\chi(\rho)=\sum_{\rho_j\ {\rm odd}}(-1)^{j-1}$
determines the core. It is unchanged under domino removal
and $\chi(\delta_t)=(-1)^{t+1}\lceil t/2\rceil$.
Both $\rho,\kappa$ are constant on each group. Thus
\[
 \begin{aligned}
 2\chi(\rho)&=H-(-1)^R(\Omega_U+\Omega_V),\\
 2\chi(\kappa)&=H-(-1)^T(\Omega_U-\Omega_V).
 \end{aligned}
\]
Consequently the sum and difference are respectively
the members of $\{R,R+1\}$ and $\{T,T+1\}$ having parity
$H$. With $U=R+T+1,V=R-T$ these are exactly the two
charge equations, since the fixed occupancy on the odd
shift is then determined by $H$. This calculation also
works for negative $V$. The size follows by counting the
letters in \eqref{eq:aug} with multiplicities \eqref{eq:multO}.

Conversely, start at length zero with part zero. Visit the
distinct lengths increasingly. Increase the part of $\rho$
by one if its required parity changes, otherwise keep it.
Then $\kappa_i=l-\rho_i$ also increases weakly in this order.
The same equations give the two required cores. The signed
ranks after removing these cores sum to $n$. The finite
construction realizes both shapes by involutions.
\end{proof}

\begin{lemma}[A finite product at a corner]\label{lem:corner}
Let $B,C$ be nonnegative integers at a corner of the square
centred at $O$. For a fixed word in the product of the two
finite factors, form
\begin{equation}\label{eq:Z}
 Z_j=\tau_j+\tfrac12(-1)^{j-1}
       \big((-1)^{B+1+\rho_j}+(-1)^{C+1+\kappa_j}\big).
\end{equation}
Sort the integers $Z_j-j$ in decreasing order and add the
index back. Use the infinite zero tail, or enough complete
pairs of it, and discard zeros. The result is the partition
of the limiting height at this corner in \eqref{eq:aug}.
In particular \eqref{eq:predict} gives the actual signs.
\end{lemma}
\begin{proof}
We refer to the result of the sorting prescription as the
proposed partition. It is independent of the choice of the
incident square for the same finite word. In fact
\[
 Z_j=2 E_j(B,\rho)+2 E_j(C,\kappa)+
                      2j+1-(B\bmod2)-(C\bmod2).
\]
Both sequences on the right are independent of that choice by
\eqref{eq:floor}. We will use this identity to compare consecutive
squares, always keeping fixed the two finite factors of the word.

First check that \eqref{eq:Z} computes the effect of the
\emph{prescribed} signs. From $O$ to the corner just one
shift $S$ moves by a unit. A high mark there changes the
length $l$ to $l+1$ under an increase and to $l-1$ under a
decrease. A low mark does the reverse. This follows by keeping
the occupied and vacant sites fixed in \eqref{eq:marks}.
A row moving to zero disappears. At an odd shift the fixed
site supplies an extra row of length one under an increase
if occupied, and under a decrease if vacant. The other
parity of lengths does not move.

Exactly the groups with $l-1\equiv S\bmod2$ have nonzero
correction in \eqref{eq:Z}. Within a group the correction
alternates, starting with $s_l$ for an increase of the shift,
and $-s_l$ for a decrease. At a strict drop no inversion of
the shifted sequence is possible. At a drop of one just
one group changes. Within a tie the shifted sorting replaces
each successive $l-1,l+1$ by $l,l$. Thus for odd multiplicity
one change survives and for even multiplicity either both
changes or neither survive, as prescribed. For the zero
tail there can be a change only if $S$ is odd. The first
unused row starts with correction $(-1)^{\ell(\tau)+R}$
for an increase. This is $+1$ precisely when the fixed
site is occupied by the parity calculation in
Lemma~\ref{lem:checker}. A decrease reverses it. This proves
the comparison including the tail.

For the actual partitions, consider the two corners reached
by increasing and decreasing $U$ at fixed $V$. Write them as
$L^+,L^-$ and put
\[
                  F_l(D)=2\#\{j:D_j>l\}+m_l(D).
\]
For $l-1\equiv U\bmod2$ we have
\begin{align}
 F_l(L^+)+F_l(L^-)&=2F_l(\tau),\label{eq:oppositeF}\\
 m_l(L^+)+m_l(L^-)&=2M_l-2\ind{M_l>0}.\label{eq:oppositeM}
\end{align}
Indeed the other moving lengths differ from $l$ by at least
two and cannot affect $F_l$. At an odd group the single moves
in opposite directions on the two sides. At a positive even
group there is contact, so a double moves on exactly one
side by Corollary~\ref{cor:elig}. Here the actual corner is
obtained by evaluating the fine profile at the vertex,
by Section~\ref{ss:variation} and Lemma~\ref{lem:rows}.
These two identities also hold for the proposed partitions,
by the preceding sorting calculation.

Given $L^+$, the identities recover $L^-$ uniquely. They
supply the multiplicities and the numbers of strictly longer
rows at every tested length, including missing lengths.
By subtraction we recover the intervening multiplicities.
If length one is not tested its multiplicity is fixed
by the total size. The same recovery works in the other
direction.

To start, keep $V$ fixed and take $U$ sufficiently large.
For every diagram of size at most $n$ the low position
$(-1-U-l)/2$ lies strictly below $-n$, so all corresponding
$q_l$ vanish. All odd groups of this parity have a high
mark and no positive even group of this parity can have
contact, since a double on either side would require a
vacancy. The same holds for the proposed signs by
Lemma~\ref{lem:checker}. The occupancy at a fixed position
is also forced. The two answers therefore agree at these
corners. Now decrease $R,T$ together one step at a time,
so that $U$ decreases by two. At each step the known lower
corner of the preceding square is the upper one of the new
square. Independence of the proposal, continuity of actual
heights and \eqref{eq:oppositeF}--\eqref{eq:oppositeM}
prove agreement down to the first square. Every nonnegative
integer corner is the lower corner of a square of this kind,
with its own fixed difference. This proves the formula
at all four corners of the original square.

Finally the signs themselves are read from those partitions.
For either shift, an odd group gives
$F_l(L^+)-F_l(\tau)=s_l$ with $L^+$ now the increasing
corner of that shift. An even group has increasing bit one
exactly when $m_l(L^+)=M_l-2$. This proves the last assertion.
\end{proof}

\subsection{All ordinary records}
\begin{proof}[Proof of Theorem~\ref{th:one} and the triangle bijection]
Take an occurring $Q$. Prescribe its actual odd choices and
arbitrary increasing even decisions. Lemma~\ref{lem:checker}
provides a finite reference $P$ with those signs. They are the
actual signs of $P$ by Lemma~\ref{lem:corner}. They also give
\eqref{eq:energybit} there, since $d_l(P)\equiv\kappa_i$
by \eqref{eq:reference}, and $l+\kappa_i\equiv\rho_i$ for
the two finite shapes.

Both $Q$ and $P$ admit the profile with these odd choices
and no doubles at any even multiplicity, by
Lemma~\ref{lem:eligible}. Hence they occur together by
Corollary~\ref{cor:records}. At odd multiplicity their $d_l$
have equal parity by \eqref{eq:middle}. At even multiplicity
the parity difference is exactly the difference of the actual
bits by Lemma~\ref{lem:eligible}, whether or not both have been
complemented. This proves \eqref{eq:energybit} on $Q$.

At an odd group \eqref{eq:middle} leaves a central zero after
centring. At a double remove the two central zeros. The upper
halves remaining in these two cases are arbitrary elements of
$\calY_{k_l}$. At even multiplicity with no marks and two zero
bits the upper half can end in zero. With different bits it is
half-integral, with smallest possible entry $1/2$. With two
one bits it is integral and has smallest possible entry one,
since contact would force a double. This gives precisely
\eqref{eq:read} and \eqref{eq:invert}, and
Corollary~\ref{cor:grid} gives independence over lengths.

Every ordered triple occurs, by the nonzero projection of
Proposition~\ref{prop:projection} (or by the finite reference
and adjoining free rows). A height is a union of two-sided
cells. All its rows and columns meet by Corollary~\ref{cor:records},
so it is just one such cell. This proves \eqref{eq:rs} with the
individual tests of Section~\ref{ss:inverse}.
\end{proof}

\begin{remark}
The backwards comparison also gives an alternative way to
recover integer partitions using ordinary windows only.
For an arbitrary element, in \eqref{eq:oppositeM} subtract
two precisely at odd multiplicity or at a positive even
multiplicity with contact. The proof uses the same marks
without assuming a finite product. At fixed $V$ one can
start with $U>2n$ and $U>|V|$, where every low position
is filled, and descend to recover the two corner data.
This observation explains the role of the finite reference
in the proof. It avoids a sequence of insertions on the
original element.
\end{remark}
\section{One integral end and the two finite factors}\label{sec:ends}

Use the lower triangle of Section~\ref{ss:endalgorithm}.
The proof works both when $x>d_0$ and when $x<d_0$.
For now take $\nu=\varnothing$. Call a row in the triangle
fine, and a row on the wall coarse. In residual rank zero
there is one row, so assume the rank positive.

\subsection{The chosen parabolic}
\begin{lemma}\label{lem:referenceend}
For a given assignment, the finite product of cells of shapes
$A,B$ in \eqref{eq:AB} belongs to its prescribed affine
profile. Over all assignments at fixed $D$, their union is
one finite two-sided cell $\Phi$ on the wall. The ranks
$k_0,k_1$ and the shape $B$ are independent of the assignment.
\end{lemma}
\begin{proof}
Call a site high if $2i+s+1\ge0$ and low otherwise.
The numbers $l_i$ run once each through the nonnegative
integers. The high ones have parity $s+1$, the low ones
parity $s$. There are $2\lceil s/2\rceil+d_0$ more high
positions than low, counting multiplicities. This follows by
summing the two charge differences of $D$ from empty rows
at the cut $-\lceil s/2\rceil$. Count rows from $j=1$,
including zeros at the end. Their number has parity $d_0$.
For the first row at a new site $j+t\equiv d_0+1\bmod 2$.

The lists in \eqref{eq:AB} are nonnegative partitions. At a
single there are at least $t-1$ smaller site numbers available,
and at a double at least $t$. At the next site the number
decreases by at least one, while $t$ decreases just at a
single. This proves the inequalities including the second
part at a double. At either position over $i$,
\begin{equation}\label{eq:endpar}
               (-1)^{j-1+B_j+R}=(-1)^{l_i+s+1}.
\end{equation}
For $A$ the sign $(-1)^{j-1+A_j+d_0-1}$ is $-H$ at a
single, reading $H$ numerically. The two signs at a double
cancel for $A$. Since the excess of $+$ over $-$ on singles
is $d_0$, the checkerboard counts give
$\chi(A)=\chi(\delta_{d_0-1})$,
$\chi(B)=\chi(\delta_R)$, using
$2\chi(D')=(d_0\bmod 2)+\sum_j(-1)^{j+D'_j}$
for a diagram padded to this row count.

At the ordinary vertex of the lower triangle a high position
uses a bead and a low position a vacancy. Substitution in
\eqref{eq:marks}, with shifts $R+d_0,s+1$, gives length
$l_i+\ind{H=-}$ at a single, and $l_i+1,l_i$ at a double.
A possible final zero has no row. This gives exactly $A+B$
rowwise. In particular the size identity proves $k_0+k_1=k$.
The size of $A$ is fixed since the number of minus signs
is fixed.

Now consider the finite product itself. It has this ordinary
shape and contact at every positive even multiplicity.
By \eqref{eq:endpar} and Lemma~\ref{lem:corner}, its actual
increasing signs are positive at high positions and negative
at low positions, using the first row of each length.
For a singleton this is the required high or low mark.
A repeated length $l$ comes first from the site of number $l$
and then from that of number $l-1$, so it comes from opposite
kinds of positions. The first is high for $l-1\equiv R+d_0$
and low for the other parity. The first shift increases and
the second decreases on passing from $O$ into this triangle.
We obtain a double mark in either case, on exactly the
required diagram. This proves the claim about the profile.

In the sequence \eqref{eq:floor} for $A$ at $d_0$ the two
possible entries of $A_j-j$ at a single are $t-1-j,t-j$.
They give the same floor since $t-j+d_0$ is odd. At a double
the two consecutive entries also give a common floor.
Successive sites have strictly decreasing floors. The padded
tail beyond the last site contributes only doubles and does
not meet a preceding floor. Thus the family has exactly
$2p+d_0$ singles and all assignments of these sites have
been used. With the other end unchanged this proves the
last claim.
\end{proof}

\subsection{Individual rows of the finite family}
In the first factor use the rank $d_0-1$ domino tableaux.
The boundary sites of the noncore open cycles are precisely
the paired sites among the marked positions $(j,t)$ in
\eqref{eq:AB}. In fact $j+t$ has parity $d_0-1$ and both
choices at a single give an addable or removable site there.
A corner at a double and the first extra row beyond the tail
have the other parity. The remaining $d_0$ sites are accounted
for by the core cycles, including empty next-core positions.
Use the boundary description of \cite[\S2, in particular
Definition~2.11]{Piet}. The noncore paths of
Algorithm~\ref{alg:oneend} form a noncrossing matching with
$p$ pairs and $d_0$ unpaired sites. No pair encloses an unpaired
site. Indeed, for $p>0$ the marked squares satisfy
$j+t\ge 2p+d_0+1$, so all lie beyond the next core. Their row
parities alternate since each intervening double contributes
two rows. For $p=0$ there are no noncore paths.

A matching admits an assignment when the latter selects
exactly one site on each pair and no unpaired site.
The selected sites are precisely the occupied ones in the
lower-rank convention. The following realization argument,
in the spirit of \cite[Proposition~2.13]{Piet}, keeps track
of this condition on the shape.

\begin{lemma}\label{lem:rim}
For each such matching and each assignment it admits there
is a standard domino tableau on the prescribed $A$ with
this matching.
\end{lemma}
\begin{proof}
We can first select the earlier site in every pair. The
other choices are then obtained by moving through disjoint
noncore cycles. For a variable boundary square $(i,j)$ let
$b=j-i$. In the floor classes of \eqref{eq:floor} the pair
of positions is $b-1,b$. A removable square gives a bead
just at $b$, an addable one just at $b-1$. Conversely any
single class has one of these boundaries, by the bead
criterion for adding or deleting a box.

Choose an innermost pair. Its endpoints are consecutive
among the single classes, since it encloses no unpaired
site. Write $b>b'$ for their boundary contents. Slide the
bead at $b$ to $b'$. This empties the upper class and fills
the lower. It removes a rim strip of even size $b-b'$,
preserving the core. All other marked squares stay in the
same places, since no intervening class is single. In more
detail, if the endpoints are $(i,j),(i',j')$ the strip
starts at $(i,j)$, runs left and down along the rim to
$(i'-1,j')$, and the next square down is the vacant
$(i',j')$. This follows by sorting the new bead list:
each intermediate row takes the next row length minus one.

Append the vacant endpoint to this path. Its interior
variable squares are straight. A turn from down to left
there would be another variable removable corner. A turn
from left to down would give a variable addable corner
one step southeast, again strictly between the two
contents. Both contradict adjacency. Tile the strip by
pairing successive squares, starting at the occupied end.
Label these dominoes above all labels in the smaller diagram,
in increasing tableau order. Such an order exists because
comparisons along the strip give an oriented path on the
dominoes, and the smaller diagram is a partition.

At a fixed square of the strip, entry from above puts the
northeast test square outside the shape, while entry from
the right puts it in the smaller diagram or outside the
positive quadrant. Similarly an exit to the left puts
the southeast test square outside the shape, and an exit
down puts it in the smaller diagram or outside the quadrant.
These statements follow from straightness at the intervening
variable squares and the two endpoint conditions. Thus the
two partner tests of Algorithm~\ref{alg:oneend} give precisely
the preceding and following squares. Old tests are unchanged
since newly supplied neighbours have larger labels. This
restores exactly the desired path. Induct on the number of
pairs, terminating with any domino chain to the prescribed
core when there are none.
\end{proof}

Changing the partner of every label
on a noncore open path reverses the two occupancy choices.
These paths can be changed independently. By the finite
wall theorem \cite[Proposition~3.1 and (3.15)]{TD},
\cite[\S2.6, (H2)]{ZF},
a finite row $G$ is consequently given by $(D_0,T_1)$.
For each admitted assignment this row contains one fine
finite row, and there are no others. Denote this set of
$2^p$ assignments by $\cT_G$. The same rule holds on the
opposite side. By finite insertion
\begin{equation}\label{eq:finitecount}
                 \dim p_G L p_F=|\cT_G\cap\cT_F|,
\end{equation}
where $L$ is the based algebra of $\Phi$ and the opposite
column to $F$ is used. Here and below a dimension is taken
after extension to $\C$.

Every assignment occurs in at least one matching. Repeatedly
remove adjacent opposite signs until only the excess remains.
Two distributions differing by exchange of adjacent unlike
signs are accommodated in one matching by removing that pair
first. Since all such exchanges connect the subsets, the
graph of the finite indices with nonempty corners is connected.
The finite simple blocks are indexed by the assignments,
and each has trace weight $2^{-p}$. Indeed the leading Schur
coefficient in the variable factor is $2^p$, by the same
mixed-hook calculation as in Lemma~\ref{lem:schur}, with
charge $d_0$ in place of $h$. In the nonintegral factor it
is one.

\subsection{Full finite corners at the integral end}
Take a coarse label $(D,\varnothing)$. Let $K$ be its leading
algebra and $L$ the finite leading algebra of $\Phi$ in
Lemma~\ref{lem:referenceend}. Write $p_G$ for a finite row unit.
It is an ambient row unit by P12, since the identity coefficient
of its canonical element is unchanged. Restriction of canonical
products gives a based inclusion $L\subset K$. This inclusion
need not send the full finite unit to the full ambient unit.

\begin{lemma}\label{lem:full}
Every simple matrix block of $K_\C$ contains the image of exactly
one simple block of $L_\C$, with multiplicity one on its support.
In particular
\[
                  p_G K p_F=p_G L p_F
                    \qquad(G,F\text{ finite indices}).
\]
\end{lemma}
\begin{proof}
Both algebras have $\binom{2p+d_0}{p}$ simple blocks. For $K$ these
are the discrete assignments by \eqref{eq:list} and
\eqref{eq:norm}. For $L$ the first factor has these assignments
by \eqref{eq:floor}, and the second has one simple
block. In both algebras the trace on a rank-one projection in
any block is $2^{-p}$. Since the inclusion preserves the trace,
a finite simple block can act on only one ambient block and
there with multiplicity one.

We verify that every ambient block is reached. Follow its
discrete datum into the open triangle, keeping $x$ fixed and
moving $y$ a small distance below $d_0$. Both signed shifts remain
nonintegral. The generic formal degree of this discrete family
does not vanish at $y=d_0$, so the representation is continuous
there by \cite[Theorem~1.1(d)--(g)]{CO}. At fixed numerical $v>1$
the finite Tits multiplicities in its restriction to $W_I$ are
locally constant, by the continuous finite simple projections.
This applies at the endpoint too. The multiplicities are also
constant along the ray by the same argument.

In the triangle choose a finite distinguished element of
the cell with the prescribed assignment of
Lemma~\ref{lem:referenceend}. It belongs to the ambient profile,
hence acts nontrivially in its leading representation.
The finite simple of this shape must occur in the ordinary
restriction. To justify this inference, every occurring finite
simple has degree at most the ambient degree, by the bounds
\eqref{eq:f} on its finitely many standard matrices and attainment
of the finite Schur degree. On scaling by the ambient degree,
the leading finite action is the sum of its equal-degree
constituents with their restriction multiplicities. This can be
seen by taking a convergent subsequence of unitary changes of
basis on the finite restriction. In particular a nonzero action
on the indicated finite unit requires that constituent.

On returning to $y=d_0$ this Tits label belongs to $\Phi$, by
\eqref{eq:floor}. Its degree is the ambient degree there by P12
and Lemma~\ref{lem:referenceend}. The same leading restriction
argument shows that $L$ acts nontrivially on the desired ambient
block. This proves surjectivity on blocks and hence the bijection.
Inside each block the action on the finite support is the full
matrix algebra. The asserted equalities follow over $\C$,
and integrally since all corners are spanned by subsets of the
original basis.
\end{proof}

\subsection{Transport and uniqueness}
For a word $v$ write $[v]$ for its leading basis symbol in the
following argument. For $t$ shortest modulo $W_I$, $tu$ in
the fixed height and $z\in\Phi$, we have
\begin{equation}\label{eq:coset}
 [tu][z]=\sum_{u'\in\Phi}
       \bigl[[u']\bigr]\bigl([u][z]\bigr)_L\,[tu'] .
\end{equation}
The double brackets mean coefficient extraction, and the right
side is zero for $u\notin\Phi$. Every term on the right with
nonzero coefficient belongs to the height. This is the coset
comparison of \cite[Proposition~52.1]{X}. Indeed take the
orthogonal finite family projector $P_\Phi$. Right multiplication
by $v^{-A(H)}P_\Phi N_z$ is bounded on the full standard basis
and has the indicated finite leading action in every coset.
It commutes with the ambient height projector on the left.
Also $P_\Phi N_z=N_z+o(1)$ on its finite span and the two degrees
agree by P12. Projecting the product on the left and using
\eqref{eq:product} proves \eqref{eq:coset}.

\begin{proposition}\label{prop:residual}
The coarse rows are parametrized without repetition by
\[
  (t,G),\qquad t\in W^I,\quad G\text{ a finite row of }\Phi,\qquad
                 t d_G\text{ has label }(D,\varnothing).
\]
The test may use any finite element of row $G$ in place of $d_G$.
Each such row contains exactly one fine row for each
assignment in $\cT_G$ and none for the others. The graph of the coarse indices with nonempty corners is connected.
\end{proposition}
\begin{proof}
We give the transport argument of \cite[Proposition~52.2]{X}
to make the uniqueness of the prefix explicit. For an ambient
row $i$ take a simple block on which $p_i$ is nonzero.
Lemma~\ref{lem:full} gives a finite column $F$ meeting the
same block. Choose $[x]\in p_i K p_F$ and write $x=tu$.
By \eqref{eq:coset}, $u\in\Phi$ has column $F$. Write $G$ for
its row. The coefficient of $[d_G]$ in $[u][u]^*$ is $n_G$.
Thus $U_i=n_G[td_G]$ belongs to $p_i K p_G$, by the same coset
formula. For every basis vector $b$ of $p_G L p_G$,
\[
       \langle U_i^*U_i,b\rangle
       =\langle U_i,U_i b\rangle
       =\langle p_G,p_G b\rangle .
\]
Here \eqref{eq:coset} identifies $U_i b$ with the corresponding
prefixed vector. Lemma~\ref{lem:full} gives $U_i^*U_i=p_G$.
The projection $U_i U_i^*$ has squared norm one and inner
product one with $p_i$, so it equals $p_i$.
Multiplication by these partial isometries identifies
$p_i K p_j$ isometrically and integrally with the finite
corner $p_G L p_{G'}$. In particular the identification is a
signed basis bijection.

Conversely any successful $t d_G$ gives such a partial isometry
by the same proof. Formula \eqref{eq:coset} with finite words
of row $G$, and then with their adjoints, shows that success is
independent of the chosen word. If two choices $U,U'$ give the
same row then $U^*U'$ is a signed basis vector of the full finite
corner between their two finite indices. Since $U'=U(U^*U')$,
\eqref{eq:coset} forces the same prefix and the same finite row.
This proves uniqueness. Each index is connected to its finite index $G$.
The finite graph is connected by the preceding subsection.
Thus the whole height is one coarse two-sided cell.

It remains to identify the individual fine rows in $i$. Suppose
a fine row of assignment $A'$ occurs in it. Use
Proposition~\ref{prop:fine} to meet the fine column of the finite
reference $z$ for $A'$. Its unique element is exactly
\eqref{eq:mix} by Theorem~\ref{th:line}. The finite suffix
lies in the fine column of $z$ by parabolic restriction. At $y=d_0$
it lies in $\Phi$, and the prefix and finite row are exactly
$(t,G)$ by the preceding paragraphs. Thus $A'\in\cT_G$.
For this assignment there is only one possible finite suffix,
since within $G$ there is one such fine row and the fine column
has been prescribed. This proves that there is at most one fine
row of each of the $2^p$ possible assignments.

If $c_i(A')$ is the number of these fine rows, inversion gives
the same number of fine columns in the opposite column. By
Proposition~\ref{prop:fine} the size of the coarse diagonal is
$\sum_{A'}c_i(A')^2$. By transport to the finite diagonal it is
$2^p$. All the allowed assignments therefore occur. This proves
the proposition and the asserted reading in residual rank.
\end{proof}

\begin{corollary}\label{cor:oneend}
Algorithm~\ref{alg:oneend} gives the actual records and
\eqref{eq:union} is the two-sided label. For two such records
in one cell let $M,N$ be their matchings. If the two matchings
admit no common assignment the intersection is empty.
Otherwise the intersection is a disjoint union of $2^c$
copies of $\prod_l\calY_{m_l(\nu)}$, where $c$ counts the
circles in $M\cup N$, doubling each common edge.
\end{corollary}
\begin{proof}
Use Proposition~\ref{prop:inflate} and Corollary~\ref{cor:records}
to restore the placements. The stationary assertion of
Proposition~\ref{prop:residual} applies independently at
both ends. A common assignment must alternate along each
edge and be unselected at unpaired sites. Thus each path
has at most one choice, including isolated sites, and each
circle has two. Equation~\eqref{eq:rs} gives the assertion.
\end{proof}
\section{Shift walls and integral vertices}\label{sec:vertices}

\subsection{Releasing a double mark}
Suppose first that just one shift is integral and neither
end is integral. Its open segment in the auxiliary subdivision
has an ordinary vertex $O$ in its closure. The two adjacent
triangles have the same $O$. Their readings therefore have the
same $P,Q,\gamma$. On the affected lengths the positive even
bits are complemented on crossing, and every odd orientation
stays fixed. The other diagram retains all its marks. An
unaffected length can therefore be treated by the original
triangle rule. When $\beta=0$ keep the signed second shift
throughout.

\begin{proposition}\label{prop:shift}
Algorithm~\ref{alg:release} gives exactly the two-sided,
right and left cell tests on an open shift segment and
at an ordinary vertex.
\end{proposition}
\begin{proof}
In the open segment the nonintegral levels of the height
recover the other diagram including its contents. At $O$
there is no other diagram to recover this way. In both cases
the height at $O$ gives the shape and each actual row on
the face is contained in one ordinary row at $O$ by
refinement. Thus its ordinary record $Q$ is fixed. It
determines the odd orientations, hence together with the
height data the entire released profile. To see the last
assertion at a segment, the unaffected diagram gives all
unaffected marks and \eqref{eq:multO} recovers the remaining
free multiplicities. At an affected length the release
sets every even pair of marks to zero. The left argument
uses $P$ and gives the same profile. Since rows and columns
generate two-sided cells, different released profiles cannot
be joined.

Conversely, keep a particular ordinary record and a released
profile. Any compatible double marks in one incident triangle
can be prescribed on the diagonal of that record. Choose
the last centred coordinate zero at just these affected
lengths and strictly positive at all other affected even
lengths. This is allowed by Corollary~\ref{cor:grid} and
Theorem~\ref{th:one}. Keep the unaffected choices, also
possible on the diagonal. In the opposite direction none
of the affected pairs is marked. For an ordinary vertex
reverse both directions at once. This joins each prescribed
fine row to the row without those doubles in the opposite
triangle by an actual common element. The rows with no such
doubles on the two sides meet by the same construction.
Containment in the face proves the assertion on individual
records. The column proof is identical. The released
profile itself is a profile in a triangle, where every pair
of its records occurs. All these words therefore belong to
one two-sided cell.
\end{proof}

This proof only uses refinement, both from a triangle to a
segment and from a segment to $O$. There is a direct inverse
on these faces. At an affected length of even multiplicity
$2k$ retain the entire centred upper half $\xi_l$ of
Corollary~\ref{cor:grid}, including a possible final zero.
Its range is $\delta'_l\one+\calY_k$. At all other lengths
keep \eqref{eq:invert}. This recovers the original word with
no choice of a release subset.

\subsection{The two charges at an integral pair}
\begin{proof}[Proof of Theorem~\ref{th:vertex}]
Fix an enlarged partition $\Lambda$. By
Lemma~\ref{lem:rows} and Proposition~\ref{prop:projection}
different partitions are separated by height.
At every active length put
\[
 u_l=p_l-q_l,\qquad v_l=p'_l-q'_l,\qquad
 A_l=u_l+v_l,\qquad B_l=u_l-v_l .
\]
Releasing a double in either colour changes neither number.
We call a profile reduced at the vertex when it has no
double mark in either colour. At odd multiplicity $A_l,B_l$
are independent signs. At positive even multiplicity the
possibilities are
\[
                       (0,0),\quad(\pm2,0),\quad(0,\pm2).
\]
If $U$ is odd, the two fixed-site occupancies $z,z'$
supply $u_0=z-1/2,v_0=z'-1/2$. Exactly one of $A_0,B_0$
is a sign and the other is zero. By \eqref{eq:charge}
we must have
\begin{equation}\label{eq:charges}
                  \sum_l A_l=B,\qquad \sum_l B_l=C .
\end{equation}
Thus the extra sign, when present, is placed as required
by parity in \eqref{eq:capacities}. For even $U$ the
parity already follows from the prescribed size since
then all active lengths are odd.

Conversely the two sums reconstruct a unique reduced profile
for each choice of these pairs. Take the single specified
mark for a nonzero difference, no mark for zero, and fill
the remaining places by free pairs. The two rows have charge
zero after undoing the shifts. Formula~\eqref{eq:aug} gives
the required total size. Every such profile occurs on an
incident triangle. There are $o_B,o_C$ unit signs and $e$
shared positions for the two sums. The first sum needs at
least $r$ shared positions, the second at least $s$ others.
The condition $e\ge r+s$ suffices by putting $+2$ at just
these positions and completing the two sums with unit signs.

We next describe moves which are valid in a vertex cell.
The copies of the same profile in any two incident triangles
lie in one such cell. Indeed across a shift segment they
have the same release and across an integral end the same
charged union. Both face relations refine the vertex relation.
At either shift segment we may release or restore its doubles.
This permits reduction of both colours and free passage
between the rays, even when $V=0$.

At $y=C$ the end move keeps the entire list $A_l$ and
allows any admissible change in the $B_l$.
At the two reflected sites of a length, the charged union
records the sums $p_l+p'_l$ and $q_l+q'_l$ of high occupancies
and low vacancies. For odd multiplicity on a reduced list
they are determined by $A_l$. At $A_l=\pm2$ they are forced.
For $A_l=0$ at positive even multiplicity make both sums
one, restoring a double in one colour if both differences
vanish. There is a free pair for this restoration. This
makes the number of remaining free parts the same on both
sides of the proposed move. At a fixed site the total
occupancy is $1+A_0$. Thus \eqref{eq:union} applies.
Diagram reversal transposes the second partition, interchanging
its marks and complementing its fixed bit. The move at $x=B$
therefore allows arbitrary changes of the $A_l$ with the
$B_l$ fixed.

One can first reduce the support of the first sum on the
shared positions to $r$ within its old support, then that
of the second sum to $s$. At minimum all used positions
contribute $+2$. With one spare position the two disjoint
supports can be moved to any other such supports by moving
one entry at a time into a vacancy. With the supports fixed
the unit signs can be rearranged subject to the sums.
This proves connectivity for $e>r+s$ and gives an upper
bound $\binom er$ in case of equality.

For the opposite bound we need only $r,s>0$ and $e=r+s$.
All unit signs are then positive and
\[
             o+e=\lfloor U/2\rfloor .
\]
There is precisely one reduced profile per allocation, and
each is an actual compact family. By Lemma~\ref{lem:mass}
each family has total leading mass one. For any row unit
$p_i$, the Laurent matrices $f_L(p_i)$ are orthogonal
projections on the compact tori, with constant ranks by
connectedness. Hence
\[
              1=\|p_i\|^2=\sum_L\rk f_L(p_i),
\]
where $L$ ranges over these profiles. Thus a row unit is
supported on just one list, with rank one. Every list is
hit, since $e_H$ acts by the identity on it. Units supported
on different lists have zero corner by faithfulness in
\eqref{eq:norm}. Consequently there are at least as many
components as lists. Equality with the upper bound proves
both separation and the subset rule \eqref{eq:subset}.
The two one-sided records at this vertex have already
been identified by Theorem~\ref{th:deletion}.
\end{proof}

\subsection{Every open wall is necessary}\label{ss:sharp}
At a shift $S$ with $0\le S\le 2n-2$ use the diagram
$(1^{\lceil S/2\rceil+1})$ for that shift.
It has a double mark at length one if $S$ is even, at
length two if $S$ is odd. Indeed the vacancy is at
$-\lceil S/2\rceil-1$ and the reflected site is occupied.
Use the other diagram to fill out the size. For a negative
shift transpose. On either incident triangle take an occurring
record of this profile on its diagonal. Vary just the last
centred weight at that double, between zero and one
(with larger coordinates at least one). On this side the
two words have different profiles. On the opposite side
the bits are complemented and the two words have the same
profile and both records. These words exist by
Theorem~\ref{th:one}. This also exhibits strict coarsening
on the wall, using the construction for each of the two sides.

For a wall $y=d_0$, $1\le d_0\le n-1$, one can use just the
finite reference. We give a witness for any open segment.
Specify the union by $\mu=(d_0+1)$ and $\lambda=\varnothing$,
filling the remaining size by free parts. We will vary the
assignment within this union. It has $p=1$.
The single sites have indices $1,\ldots,d_0+2$ in the order
of \eqref{eq:slots}. Use an assignment selecting site two,
a lower-rank recording tableau pairing $1,2$, and two
insertion tableaux of the same shape pairing $1,2$ and
$2,3$, respectively. The realizations above apply.
In the opposite finite factor keep both tableaux fixed.

Under finite rank change, the new assignment is the old one
with all positions on circles of the two matchings reversed.
Indeed rank change moves through the extended cycles meeting
the new core \cite[Theorem~3.1]{PietR}. Paths, including isolated
places, change boundary occupancy, whereas circles do not.
The upper-rank convention for occupancy is opposite to the lower
one. To verify the latter directly use $T=d_0$ and replace
the single row of $A$ in \eqref{eq:AB} by
$t-\ind{H=-}$. The occupied sites now belong to the first
bead row. This is also seen from the two runners in
\eqref{eq:runner} and \eqref{eq:floor}. The profile of that
upper product is given by the new assignment. In fact the
single lengths are now $l_i+\ind{H=+}$ and the double
lengths stay $l_i+1,l_i$. Formula~\eqref{eq:endpar} is
unchanged. The first shift decreases from the new ordinary
vertex, the second increases. Thus the same first-row
calculation as in Lemma~\ref{lem:referenceend} gives all
upper marks.

With the first insertion tableau the double edge is a
circle and the selected site changes to one. With the
second there is a path and it stays two. Thus two words
in one lower row go to different upper two-sided cells.
To add free parts use the same placements on
\eqref{eq:deep}, with translations large for both chambers
and both words. This preserves the distinction by
Proposition~\ref{prop:inflate}. The two-sided partition on
the wall is strictly coarser than on either side by
\eqref{eq:union}. The other end is identical by reversal.
If one of the one-sided partitions had coincided, inversion
and the connected-component description would give the
same two-sided partition. This proves strictness for all
three relations, without enumerating a ball of words.

Finally put $m=n-1$. In $\alpha>\beta>0$ the cuts of the
two shifts alone give $(2m+1)(m+1)$ regions, by counting
the $\beta$ intervals in successive strips of $\alpha$.
The segment $x=i$ adds $i$ regions for $1\le i\le m$.
Inserting the rays $y=i$ next adds $2m+1$ per ray, since
all previous intersections there occur at the first $2m$
positive integer values of $\beta$. Doubling the sum gives
$(3n-2)(3n-1)$. This completes the proof of
Theorem~\ref{th:main}.

\subsection{Counting two-sided cells without listing them}\label{ss:count}
The labels also give a coefficient calculation. Use the bounded
representative of the parameter facet and put
$\mathcal P(q)=\prod_{i\ge1}(1-q^i)^{-1}$. The count in an
open chamber is $[q^n]\mathcal P(q)^3$.

\paragraph{Nonintegral ends.}
For a nonintegral shift set $\mathcal F_S(t)=\mathcal P(t^2)$.
For an integral shift put $a_S=|S|$ and
\[
 \mathcal F_S(t)=t^{-\lfloor a_S^2/4\rfloor}
 [z^{\lceil a_S/2\rceil}]
 (1+z)^{a_S\bmod2}
 \prod_{\substack{l>0\\ l-1\equiv a_S\bmod2}}
          \bigl(1+(z+z^{-1})t^l\bigr).
\]
The number is
\[
                  [t^{2n}]\mathcal P(t^2)
                       \mathcal F_\alpha(t)\mathcal F_\beta(t).
\]
In fact transpose at a negative shift. Every reduced profile
occurs by Theorem~\ref{th:one} and Algorithm~\ref{alg:release}.
At each affected length the three terms represent no mark,
one high bead or one low vacancy. The optional factor records
the fixed site. The $z$-condition is exactly \eqref{eq:charge},
and Lemma~\ref{lem:rows} for one diagram shows that the
remaining exponent is twice its size.

\paragraph{One integral end.}
For $y=d_0$ as before use
\[
 [q^{n+\binom{d_0}2}z^{d_0}u^{\ge d_0}]
 \ \mathcal P(q)
 \prod_{i\ge0}(1+uzq^i+z^2q^{2i})
 \prod_{i\ge1}(1+uz^{-1}q^i+z^{-2}q^{2i}).
\]
Here $[u^{\ge d_0}]$ sums the indicated coefficients. Measure
occupancy relative to two copies of the negative integers.
The two products record additions at nonnegative sites and
deletions at negative sites. The power of $z$ is total charge,
the power of $u$ counts singles, and the power of $q$ in the
products is the sum of positions counted with the signed
occupancy changes. Moving the first empty row by $d_0$ adds
$\binom{d_0}2$ to this sum. Any admissible union splits into
the required two rows, since its number of singles has the
parity of $d_0$. Conversely the split and the free partition
give a fine triple, so all these unions occur.

\paragraph{Two integral ends.}
With $N_*=2n+\lfloor U^2/4\rfloor+\lfloor V^2/4\rfloor$
as in Theorem~\ref{th:vertex}, the count is
\[
 \sum_{o,e\ge0} c_{o,e}
 [q^{N_*}u^o z^e]\ \mathcal P(q^2)
        \prod_{l\ {\rm active}}\bigl(1+u q^l+(z-1)q^{2l}\bigr),
\quad
 c_{o,e}=
 \begin{cases}
 0&e<r+s,\\
 \binom er&e=r+s,\\
 1&e>r+s .
 \end{cases}
\]
Compute $r,s$ using $o$ in \eqref{eq:capacities}.
At an active length multiply the factor in parentheses by
$(1-q^{2l})^{-1}$. This marks odd multiplicity by $u$
and strictly positive even multiplicity by $z$, proving the
formula. For example in rank two the count is nine in a
chamber, four at $(1,1)$ and seven at $(2,2)$. The last
count includes two labels over $(3,3,1,1)$.

In all three formulas the required degree is $O(n^2)$ after
the bounded choice of Section~\ref{sec:cost}. Truncation leaves
a polynomial number of factors and exponents in a fixed number
of variables. The intermediate integers have polynomial bit
length, for example by bounding the sum of absolute coefficients
by the product of those sums for the truncated factors. Ordinary
polynomial multiplication thus gives a polynomial-time count.
\section{Decorations, inverse insertion and cost}\label{sec:cost}

\subsection{Recovering a word in a prescribed intersection}
We give explicit image tests. In particular we never have to
recognize equality by enumerating all the words in an intersection.
For a triangle use Section~\ref{ss:inverse}. For an integral
shift with nonintegral ends use the centred upper halves at
the affected even lengths as in Proposition~\ref{prop:shift}.
The same diagonal tests apply to the released profile.

\begin{algorithm}[Inverse at one integral end]\label{alg:reverse}
At $y=d_0$ retain the assignment of the single sites and
one tuple $\eta_l\in\calY_{m_l(\nu)}$ per length.
Use the lower triangle and the following operations.
\begin{enumerate}
\item Restore the two bead rows by the assignment, with
doubles in both. Undo the first charge and use \eqref{eq:AB}
to reconstruct the shapes and marked sites. For each end
move through the paths of $D_0$ to the occupancy prescribed
by this assignment. Reject incompatible endpoints. Convert
the result to its ordinary tableau by restoring the
dominoes in increasing order from the core, as in
Section~\ref{ss:reference}.
\item This tableau and $T_1$ prescribe the two finite recordings
of $u$. For the insertion tableaux take the two fixed
reference tableaux of $z_*$. Apply finite inverse RSK to
each factor and undo \eqref{eq:finitewindow}. Take the
ordinary recording tabloid of $\widehat{t_0u}_{R,T}$
in residual rank. It is $Q^0$ for the right end. Use
the same procedure for the left end to obtain $P^0$.
At residual rank zero only the two core blocks remain.
\item Recover the original outer rows by \eqref{eq:arms}.
Relabel the residual letters increasingly in the complement
of the rows and their reflections. Sort the rows of
\eqref{eq:undo} by the exchanges of Section~\ref{ss:energy}.
Now use the inverse \eqref{eq:invert} for this pair.
\end{enumerate}
\end{algorithm}
In fact $t_0u$ in step (ii) is forced to lie in the finite
reference column of the corresponding fine profile. The
suffix $u$ belongs to the indicated finite column by the
parabolic argument of Section~\ref{sec:transfer}. The finite
pairing is unique by finite RSK. Proposition~\ref{prop:residual}
and Corollary~\ref{cor:records} therefore give the two
original tabloids. The remaining operations are inverse by
Theorem~\ref{th:one}.

At an integral pair $(B,C)$ there is a simple universal choice
of decoration. Keep the profile, both tabloids and $\eta$
of the specified incident triangle. The records of the vertex
itself are the two distinguished involutions, with the two-sided
label of Algorithm~\ref{alg:subset}. For independently supplied
data, test the fine data by Section~\ref{ss:inverse}, invert
and compare the actual vertex labels. This gives the following
description of the intersection with right record $i$ and
left record $j$:
\begin{equation}\label{eq:fibre}
 \coprod_{\sigma\mapsto\cS}
       f_\sigma^{-1}(i)\times f_\sigma^{-1}(j)
                   \times \prod_l\calY_{m_l(\nu)}.
\end{equation}
Here $f_\sigma(D)$ is obtained by fine inversion
at $(D,D,\eta=0)$ followed by \eqref{eq:delete} on the right.
It agrees with the actual map on every element having this
end by refinement. In particular it is independent of the
opposite tabloid. There is no requirement to construct the
coproduct or a table of $f_\sigma$ in order to test a label.

The following option avoids retaining either fine tabloid at
an integral pair.
\begin{proposition}\label{prop:compact}
In the frame of \eqref{eq:signed} retain only the absolute
doubled weights and circle bits of the corrected word $y(w)$
as in \cite[Theorem~1.6]{X}, in addition to the vertex labels.
These data admit a direct inverse with an image test.
\end{proposition}
\begin{proof}
Given the small right and left units $i,j$, compute the two
right units of $y(i),y(j)$ in the pure enlarged group,
keeping the chosen orientation of that group. By the proof of
Theorem~\ref{th:deletion}, a small right cell maps into one
enlarged right cell. The corrections commute with the lifted
elements, and their two parities are unchanged under inversion,
so $y(w^{-1})=y(w)^{-1}$. The two computed units are therefore
precisely the enlarged pair required for inversion. Use the
equal-parameter inverse, including its colour and parity
tests. Undo any reversal used for the enlarged group and
restrict to the middle block, checking that all three blocks
are preserved. The correction acts on added coordinates only.
Recompute the corrected lift of the restriction and require
the whole answer to agree. This tests the two added permutations
and the signs without choosing any additional bit. Verify
the small labels on the result. All tests are necessary and
the reconstruction proves their sufficiency.
\end{proof}

This proves Theorem~\ref{th:rs}. In all cases a single
equivalent image test is to reject failed operations and require
reinsertion of the candidate to give exactly the supplied data.
One can check rank, list sizes, shapes, charges and alphabets
before doing any insertions. Inverse insertion returns affine
coordinates. A reduced expression for them can be much longer
than their binary representation.

\subsection{Keeping the auxiliary ranks bounded}
The lines used to draw triangles are infinite in number but
only \eqref{eq:cuts} is needed for location. Here is one
deterministic procedure for rational input, which also
specifies all choices for a comparison.

First order the ends, undoing any reversal after computing
the answer. Use $y'=\min(y,n)$ and $\beta'=\min(\beta,2n-1)$,
$x'=y'+\beta'$. A changed comparison involving $x$ or
$\alpha$ is still beyond the last cut. Thus this point is in
the same facet. In its unit grid keep all genuine equalities
and avoid any other auxiliary lines whenever the facet has
positive dimension. More explicitly, if the facet is open,
take the barycentre of an incident auxiliary triangle within it.
If it lies on a single line take the midpoint of a contained
segment between consecutive auxiliary vertices whose closure
contains the point. At an actual vertex retain the vertex.
Break all ties lexicographically in $(x,y)$. For bounded
input ratios these operations change the larger one by at
most a bounded amount after the initial clipping. All selected
ratios are at most $3n+1$ and have denominators dividing twelve.
A chamber of the actual arrangement thus always uses the
fine algorithm alone. A facet of smaller dimension uses the
applicable rule of Section~\ref{sec:facets}, even if at a
vertex one of the lines is auxiliary. For computations at
specified integral pairs such as those of Section~\ref{sec:examples},
one may retain the original pair whenever it is already bounded
by $3n+1$. In this case use the rule for an auxiliary vertex
even if fewer than two genuine walls pass through the point.
This convention preserves the uniform bound.

There is also a version using signs alone. Search the bounded
grid of triangle centres, open segment midpoints and vertices
for the first point of maximal dimension satisfying the
comparisons of \eqref{eq:cuts}. The preceding construction
proves existence. This formulation works with ordered
parameters as well. For binary rational weights the four
required comparisons with the consecutive integer ranges
can be located by binary search and cross multiplication.

\begin{corollary}[Degree at the input parameters]\label{cor:actual}
For positive rational weights the fine profile in the algorithm
also gives the exact value of $\av(w)$ at the input weights.
Use the diagram orientation in which that profile was computed.
With $x,y$ now the \emph{original} ratios in this orientation, take
\[
 H=\bigl\{|x+y+2\ct(\square)|:\square\in\lambda\bigr\}
 \sqcup\bigl\{|x-y+2\ct(\square)|:\square\in\mu\bigr\}
 \sqcup\bigl\{|t|:t\in\wt(\nu)\bigr\}.
\]
Evaluate \eqref{eq:energy} with thresholds $x+y$ and $|x-y|$.
This costs $O(n^2)$ additional operations.
\end{corollary}
\begin{proof}
The chosen triangle is in a chamber whose closure contains
the entire original facet. Indeed the strict signs on that
facet persist in the triangle, and the others become weak
inequalities in its closure. The height of a fixed word in
this chamber is given by the same triple throughout, by
Section~\ref{ss:variation}. Take the limit at the input point
and apply Proposition~\ref{prop:projection}, after clearing
denominators. For a negative difference the absolute values
implement the transposition of the second diagram.
There are $n$ entries and two axis terms per entry.
\end{proof}
For instance the words $3$ and $3210123$ of
Section~\ref{sec:examples} have normalized degrees
$5/4$ and $3/2$ at $(x,y)=(5/4,1/2)$.

\subsection{Work per operation}
\begin{proof}[Proof of Theorem~\ref{th:cost}]
Let $K=n+(j+1)^2$ and $H=n+j+1$. All ordinary periods and
signed ranks used are $O(K)$. We need a bound on the heights
of the diagrams, since an estimate quadratic in the enlarged
rank alone would give a fourth power of $n$.

In \eqref{eq:window} each outside residue is an increasing
periodic sequence. The central permutation is covered by at
most $R$ increasing periodic sequences, taking the same
position within each successive reversing block. Use $T$
at the other end. By the ordinary Greene rule the height
is at most $2n+R+T$. The same argument applies to the
doubled unpadded window of \eqref{eq:signed}. Each added
block and its reflected copy require at most $j+1$ such
sequences. The two parity corrections affect at most four
ordinary residues. Reversal interchanges the end blocks.
The height of the enlarged signed partition is $O(H)$ as well,
by counting levels zero and one in \eqref{eq:aug}.
These bounds hold in the residual calls with the original
staircases retained. They cover the two enlarged units computed
from the small ones in Proposition~\ref{prop:compact}.

Processing a word by \eqref{eq:point} costs $O(m+n)$.
Ordinary insertion and its inverse cost $O(KH\log(2K))$
by \cite[Proposition~5.2]{X}. At an integral pair use the
full signed routine of \cite[Theorem~1.7]{X}, with this same
bound since the ordinary height is $O(H)$. This includes both
the unit calculation and the optional compact inverse.
The bounds concern the complete insertion routine, which
uses the ordinary weights for contact. No separate quadratic
shape pass in the enlarged rank is needed.

All formulas on beads require only $O(H)$ consecutive sites.
For example each unshifted row differs from the negative
integers only in $[-n,n-1]$. In \eqref{eq:slots} one can
start below $-n-|s|-d_0-2$ and stop above $n+d_0+2$.
Store lengths by multiplicity until writing the rows.
In an energy sweep or a stable sort every pair of rows is
exchanged at most once. A merge is linear in the sum of
their sizes, giving $O(KH)$ operations. In the finite reference
construction both widths and heights are $O(H)$ by
\eqref{eq:slots}--\eqref{eq:AB}. Finding a rim domino by a
row scan and sliding a letter each cost $O(H)$ per domino.
Use a new minimum and maximum at each step and standardize
only once. Finite RSK and reverse bumping with binary search
cost $O(KH\log(2K))$. Paths are disjoint and the parabolic
decomposition uses two sorts. There is a bounded number of
all these calls, independent of rank, weight ratios, and
translation size. In particular the separated words and
the backward sequence of squares used in the proofs never
enter the algorithm. With $j=O(n)$ this proves both bounds.

For completeness the word-to-coordinate step uses integers
of bit length $O(\log(m+n+2))$. Padding changes period
quotients by at most a polynomial factor. Counters, shifts
and finite letters have polynomial size in the rank. The
unbounded ordinary weights, period quotients and signed
inverse routines obey the bit bounds in \cite[\S\S5,112
and Corollary~196.4]{X}. Taking differences, halving, sorting,
restricting coordinates and applying a bounded number of
these routines preserve a polynomial bit bound. A proposed
label can first be rejected if its lists exceed the stated
size limits, counting the cost of reading the input.
\end{proof}
\appendix
\section{The equal-parameter operation at two integral ends}\label{sec:unit}

We spell out the subroutine in \eqref{eq:delete}. Its
correctness and complexity are the results of
\cite[Theorems~1.5, 1.7 and Algorithms~11.1--11.3]{X}.
Only one end at a time is needed. In this appendix $F=B,C,D$
denotes the finite type of the corrected equal-parameter group,
$N$ its signed rank. Use \eqref{eq:window} in this rank with
\emph{both} staircase ranks zero. The ordinary period is $2N$.
At each length write $\Delta_l(T)=\kappa_i(T)$ at its first
row $i$, using the counters of Section~\ref{ss:energy}.

First take the ordinary data of the corrected input. Denote
by $\Lambda$ its uncoloured signed shape in \cite[Theorem~1.1]{X}.
For clarity, a length $l$ is orthogonal if $l$ is even in type
$B$ or odd in types $C,D$. Call other lengths symplectic.
To compute $\Lambda$ start with the ordinary shape. Use only
symplectic lengths of odd multiplicity or with contact. Put
$h_l$ equal to the number of strictly longer ordinary rows and
compute
\[
     c_l=[h_l+l+\Delta_l(Q)+[F=D]\text{ even}],
\]
where $Q$ is the ordinary recording tabloid and $[E]$ denotes
an indicator. At odd multiplicity increase the first row by
one if $c_l=1$, and otherwise decrease the last by one.
At even multiplicity perform both changes for $c_l=1$,
neither for $c_l=0$. Test on the original rows. Discard zero
lengths. Append a one if the original number of rows was even
in type $C$ or odd in type $D$. Use the actual input tabloid
throughout, also for very even shapes in type $D$.

\subsection{The initial involution}
Write $m_l=m_l(\Lambda)$. For an ordinary tabloid
write $M_l$ for its multiplicities and $h_l$ for the number of
rows strictly longer than $l$. In a group of length $l$ a
symmetric weight will be specified by its first $\lfloor M_l/2\rfloor$
entries. Append a middle zero if needed, then the negatives in
reverse order. Define $\operatorname{min}_\Lambda(T)$ by taking
both ordinary tabloids equal to $T$ and setting every entry of
the first half to
\[
 [l\text{ symplectic}]\,[M_l=m_l]\,
             [h_l+l+\Delta_l(T)+[F=D]\text{ even}] .
\]
Perform ordinary inverse insertion and unpad. This companion
is an involution. All intermediate maps are retained in the
full signed group, even when an intermediate sign parity would
exclude them from the pure group.

\subsection{One matching and a simultaneous change}
The following operation reads an axis $a\in\{0,1\}$ of a current
self-inverse signed map. Use the map itself for $a=1$. For $a=0$
first conjugate by $J(X)_i=1/2-X_{N+1-i}$, undoing this conjugation
on return. Set $e=[F=C\text{ or }(F=B,\ a=0)]$, $d=1-2e$. In the current ordinary
data $(T,T,\gamma)$ use
\[
                     u_l=[h_l+1+\Delta_l(T)+e\text{ even}].
\]
A slot is an integer with a sign. Produce the following slots
at length $l$.
\begin{itemize}
\item At odd multiplicity take $(l,-d)$ if $u_l=1$, and
$(l-1,d)$ otherwise.
\item At even multiplicity take both slots if $u_l=1$ and the
two middle weights agree. Otherwise take neither.
\end{itemize}
Let $p_l$ be the number taken at $l$. If the sum of the signs
is different from $e$, include one slot at zero with the sign
that makes the sum $e$. Order slots by decreasing number.
A repeated number carries opposite signs. Record the sign $H_j$
at each single slot $j$. When $e=1$ put a separate star with
sign $-1$ before the singles.

For $b_l=(M_l-p_l)/2$, undo the row exchanges of
\eqref{eq:undo} using $b_l$ pairs of length $l$. Save the
outside rows in the ordinary alphabet and keep the numbers
$\gamma_{l,i}-[p_l=0]u_l$ for $1\le i\le b_l$. Standardize the
middle tabloid $T^0$. Its middle weight is zero.
To read the matching in the middle, construct two finite shapes
$A,B$ by \eqref{eq:AB} using each slot number as $l$ and its
multiplicity as $m_i$. At a single slot $j$, subtract one
from $t$ in the part of $A$ precisely when $H_j\ne d$.
The counter $t$ counts
single slots still to be read, excluding the star. Keep the site
$(i,t)$ on the row $i$ of every single and also $(1,1)$ for
the star. Both cores here are empty.

For a periodic permutation $f$ put
$\operatorname{cut}_c(f)(i)=f(i+c)-c$. Take a centred finite
involution on each shape by the domino construction of
Section~\ref{ss:reference} with core rank zero. Take the direct sum
in the order $B,A$ and apply $\operatorname{cut}_{-|A|/2}$.
Let $U$ be its ordinary tabloid. Form the window
\[
 v=\operatorname{cut}_{|A|/2}
       \RS^{-1}\bigl(U,T^0,(\Delta(U)-\Delta(T^0))/2\bigr).
\]
In each value interval of the direct sum, list its letters $z$
by increasing $v^{-1}(z)$ and standardize, giving $b_0,a_0$
respectively. Save $f=(b_0\oplus a_0)^{-1}\circ v$.
Take the domino recording tableau $D$ of $a_0$ by the two
deletions of Algorithm~\ref{alg:oneend}. Use the path construction
after that algorithm with fixed squares $i+j\equiv e\bmod2$.
The sites give a matching of the singles and possible star.
With just one single and a star pair them directly. With no
singles the matching is empty and the change is the identity.

A request reverses both signs on an arc missing the star.
Take each requested arc once, obtaining desired signs $H'_j$.
For a domino tableau let $\operatorname{self}(D)$ be its
same-table finite involution. Let $b_*$ be the analogous
ordinary involution for the recording tableau of $b_0$. Form
\[
     z(D)=\operatorname{cut}_{-|A|/2}
                  \big((b_*\oplus\operatorname{self}(D))\circ f\big).
\]
Compute its slot signs $H_j^0$. Move through exactly the paths
whose endpoints change from $H_j^0$ to $H'_j$. Take the ordinary
recording tabloid of $z(D')$ for the changed tableau $D'$.
Restore the outside rows by the forward exchanges and use this
same new tabloid at both ends. In each weight group restore the
saved first $b_l$ entries by adding $[p_l'=0]u_l'$ with the
\emph{new} middle multiplicities and bits. Fill the middle with
zeros, complete by antisymmetry, invert and undo the change of
axis. The intermediate comparison with $z(D)$ retains the
orientation contributed by $f$.

\subsection{The order of the changes}
Number just the orthogonal rows of $\Lambda$ by $1,\ldots,R$,
distinguishing equal rows. Let $s_l,t_l$ be the first and last
indices of a group. Put $\beta=\{l\text{ orthogonal}:m_l
\text{ odd}\}$. Start at $\operatorname{min}_\Lambda(T)$.
If $R=0$ return this map immediately.
\begin{enumerate}
\item Read axes $1,0$ in this order. For each orthogonal even
multiplicity with $M_l=m_l$ in the unreflected window, request
the arc $l,l-1$ if these slots are single and paired to each
other on this axis. Execute the changes simultaneously and
replace a changed result by the minimum companion of its new
tabloid before continuing.
\item Read axes $0,1$ in this order. For each orthogonal odd
multiplicity $m_l\ge3$ there is one single among $l,l-1$.
Request its arc when its sign differs from
$(-1)^{\#\{j\in\beta:j>l\}+[F=B,\ a=1]}$.
Execute each axis before reading the next. At the end take
the minimum companion again, with ordinary tabloid $V$.
\end{enumerate}

Read both matchings at this stage. An even group is exposed on
an axis if $l,l-1$ are singles there with different partners
outside the pair. Otherwise, if neither axis exposes it, it is
internal. Choose $J_l=0$ for a singleton, $J_l=1+\Delta_l(V)+[F=C]+s_l
\bmod2$ for $m_l\ge3$, and the exposing axis for an exposed
double. Use $J_l=0$ for an internal double. On axis $1-J_l+k
\bmod2$ put the arc $(s_l+k,s_l+k+1)$ for $0\le k<m_l-1$.
Make the remaining attachments as follows.
\begin{itemize}
\item In an odd group attach the single on $J_l$ to $s_l$ and
the one on the other axis to $t_l$.
\item In an exposed even group attach $l,l-1$ to $s_l,t_l$
on $J_l$. In an internal even group join $s_l,t_l$ there.
\item In type $B$ attach the star on axis zero to index $0$,
and the extra zero slot on axis $R\bmod2$ to index $R+1$.
In type $C$ attach the two stars to $0$ on axis zero and
$R+1$ on axis one. In type $D$ there are no auxiliary places.
\end{itemize}
The partners of the attached slots join their row indices.
These arcs between attachments will be called external.

Finally read axes $0,1$ successively, recomputing the slots
after each change. For row $i$ of length $l_i$ let
\[
 N_i(a)=\lfloor i/2\rfloor+(1-e)[i\text{ odd}]
             +\sum_{\substack{l<l_i\\l\ {\rm symplectic}}}m_l/2
                  \pmod2 .
\]
Omit the sum for $R+1$. On an external arc $(i,j)$ let
$x_{ij}=N_i(a)+N_j(a)\bmod2$, or zero at a star.
Request the arc if the sign at a real end $i$ differs from
$(-1)^{i-1+x_{ij}}$. For every internal even group also require
\[
                  M_l=m_l-2[m_l/2\text{ odd}].
\]
If this fails at the prepared companion, request its direct pair
$l,l-1$ on $J_l$. For an internal double use the axis where
the direct pair is visible. Execute all requests on the current
axis together. The resulting signed map is the enlarged unit
by \cite[Algorithm~11.3]{X}.

This requires a bounded number of complete readings. To construct
a wide reference $B$ within the stated bound, remove pairs of
equal-height columns until the heights are distinct. Construct
the narrow involution and flank it in direct sum by decreasing
blocks of the removed heights, in opposite orders on the two
sides. This preserves central symmetry and restores the row sums
\cite[Proposition~10.3]{X}. Only diagrams made during the current
calculation are used.
\section{Computing the ordinary records}\label{sec:growth}

We give implementation details for the ordinary operation used
throughout the paper. These instructions are included to specify
the normalization, especially in the inverse and when the input
has large gaps. They use the dual growth diagram of Huang and
S.~W.~Zhang \cite{HZ}, the comparison of Y.~Zhang \cite{YZE}
and the implementation of \cite[Proposition~3.3, Theorem~4.2
and Proposition~5.2]{X}. We use those results for correctness.
There is no signed operation in this appendix.

\subsection{Two words and a corner}
Let $f(1),\ldots,f(N)$ contain one integer of each residue
modulo $N$, with $N>0$. For a word $p$ of length $N$ with
letters in $\{0,\ldots,N\}$ put
\[
 C_i(p,k)=\#\{a\le k:p_a=i,\ 1\le a\le N\}\quad (0\le k\le N,\ i>0).
\]
Extend to all integer $k$ by $C_i(p,k+N)=C_i(p,k)+C_i(p,N)$.
Write $C$ for the vector with these entries. Pad all shapes
and count vectors by zeros. Set
\[
 F_i(p,k)=C_{i+1}(p,k)-C_i(p,k),\qquad
 H_i(p)=\max_{0\le k\le N} F_i(p,k).
\]
The row word of a tabloid has letter $i$ at each position
belonging to its $i$th row. Its charge vector $c$ starts
at zero in each group of equal lengths, with
$c_{i+1}-c_i=H_i(p)$ within the group.

Use a direction $\varepsilon=1$ for insertion and $-1$ for
its inverse. At clock $s$ maintain words $p,q$ and a partition
$B$. The first word carries labels on value residues, the
second on positions read from right to left in the forward
direction. Store the offset $b=B-\varepsilon C(p,s)$.
Until a letter changes, the prospective corner at clock $u$
is $B(u)=b+\varepsilon C(p,u)$, and its intermediate partitions
are
\begin{equation}\label{eq:prospective}
                    D(k)=B(u)+\varepsilon C(q,k),\quad 0\le k\le N.
\end{equation}
For insertion start at $s=\min f-1$, with zero words and
corner. Schedule the $N$ marks
$(u,k)=(f(j),N+1-j)$.

\subsection{One pass}
Advance to the first future mark or the first $u>s$ at which,
for some $i$,
\begin{equation}\label{eq:event}
 \varepsilon F_i(p,u)>b_i-b_{i+1}
      -\max_{0\le k\le N}\varepsilon F_i(q,k).
\end{equation}
There is no tie between the two kinds of event on valid input.
This test is exactly the failure of an adjacent partition
inequality in \eqref{eq:prospective}. If there is neither
kind of event the pass is finished. At an event hold $B(u)$
fixed until the end of the following steps. Let $a$ be the
residue of $u$ represented in $[1,N]$.
\begin{enumerate}
\item At a mark both $p_a$ and $q_k$ are zero. Set $r$ to the
index of the first zero part of $D(k-1)$ and write $q_k=r$.
Without a mark start with $r=p_a$ and $k=0$.
\item For the current letter $r>0$ take $i=r-1$ forward and
$i=r$ backward. If $i=0$, stop this step. Otherwise find
the first $j>k$ with $D_i(j)<D_{i+1}(j)$, using the updated
word $q$. If there is no such $j$, stop this step. One has
$q_j=r$. In $D(j-1)$ take the interval of equal parts
containing $r$. Replace $r$ and $q_j$ by its first index
forward, its last index backward. In the backward direction
there is one exception. If $D_r(j-1)=0$, record $f(j)=1-u$,
set $r=q_j=0$ and stop this step. Otherwise continue with
$k=j$ and the new letter.
\item Replace $p_a$ by the final $r$, set $s=u$ and
$b=B(u)-\varepsilon C(p,u)$ with this new word $p$.
Only the offsets of the old and new letters can change.
Return to \eqref{eq:event}.
\end{enumerate}
The two cases in step (ii) are the forward and reverse local
rules at a collision, with the first addition or deletion
already made. In reverse the position word is read in its
opposite order, explaining the index $j$ in $f(j)=1-u$.

\subsection{Reading the output and starting the inverse}
After the forward pass let $t=\lceil s/N\rceil$ and advance
to $tN$ without a change. The two words have common content
$\tau$, a partition. Form their tabloids $P,T$ and put
$\zeta=(t-1)\tau-B(tN)$ on the positive rows.
In the convention of Section~\ref{sec:insertion} the answer is
\[
  (P,Q,\gamma),\qquad Q=\Ev T,\qquad
  \gamma=\rev_\tau\bigl(\zeta-\kappa(T)-c(P)+c(Q)\bigr),
\]
where $\rev_\tau$ reverses within each group. In particular
the negative counters in Section~\ref{ss:energy} are used
before this last reversal.

Conversely set $T=\Ev Q$ and solve this equation for $\zeta$.
Take $p,q$ to be the row words of $P,T$ and let
\[
 t=1+\max_{\tau_i>\tau_{i+1}}
 \left\lceil\frac{\zeta_i-\zeta_{i+1}+H_i(p)+H_i(q)}
                        {\tau_i-\tau_{i+1}}\right\rceil .
\]
Use zero entries after the last row. Initialize the reverse
pass by reversing both words, with no scheduled marks,
\[
      \varepsilon=-1,\qquad s=-(t+1)N,\qquad B=(t+1)\tau-\zeta .
\]
The output consists of the recovered $N$ marks. The final
corner and the two final words vanish.

\subsection{Skipping complete periods}
For each gap keep a tree on each word with letter contributions
$\varepsilon([p_a=i+1]-[p_a=i])$ or the analogous ones for
$q$. Store the sum, the maximum prefix sum including zero,
and the number of nonzero contributions. These give both
letter counts. For two consecutive nodes the maximum on their
union is the larger of the first maximum and the first sum
plus the second maximum. Thus a first failure is found by
descending the tree. In \eqref{eq:event} first try the rest
of the current period. The maximum in each subsequent
complete period changes by the same total sum. One integer
division locates the first possible such period, or excludes
all of them when the drift is nonpositive. Maintain the next
failure for each gap in a priority queue. A changed letter
affects at most four gaps.

Let $h$ be the height of $\tau$. The birth heights are
bounded by $h$, and each value label after birth moves
only upwards, by \cite[Lemma~5.1]{X}. The sum of the lengths
of these moves is at most $N(h-1)$. The reverse pass undoes
the same moves. One may scan to the first zero at a mark and
cross an interval of equal parts one row at a time, using
a count query per row. This gives $O(Nh\log(2N))$ integer
operations, including the conversions of the two tabloids.
It is important in \eqref{eq:event} to jump in the clock,
since even the first two marks can be arbitrarily far apart.
\section*{Methodology}
OpenAI Codex with GPT-6 was used to develop and examine
arguments, to work with earlier drafts, to search the literature,
and to write and revise the manuscript and its accompanying
materials. The examples illustrate the rules and are not used
to establish the general results. The new proofs have not
undergone independent human verification.

\end{document}